\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage{tikz}
\definecolor{navy}{RGB}{34,65,111}
\definecolor{teal}{RGB}{0,107,95}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={The computational complexity of stability for polynomial and analytic differential equations in four or more dimensions},pdfauthor={Jun Liu},
 pdfkeywords={Lyapunov stability, global asymptotic stability, polynomial and analytic differential equations, decidability, arithmetical hierarchy}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\LS}{\mathrm{LS}}
\newcommand{\LAS}{\mathrm{LAS}}
\newcommand{\GAS}{\mathrm{GAS}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\setlist[enumerate]{topsep=4pt,itemsep=3pt,leftmargin=2.1em}
\setlist[itemize]{topsep=4pt,itemsep=3pt,leftmargin=1.6em}
\allowdisplaybreaks[1]

\title{The computational complexity of stability for\\
polynomial and analytic differential equations\\
in four or more dimensions}
\author{Jun Liu}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
In every fixed dimension $n\ge4$, Lyapunov stability of an equilibrium
is $\Pi^0_3$-complete, local asymptotic stability is $\Sigma^0_3$-complete,
and global asymptotic stability is $\Pi^0_2$-complete. These bounds
hold for rational polynomial fields at each sufficiently large fixed
degree and for entire fields given by programs for exact rational
Taylor coefficients and effective tails.
All three classifications hold even when zero is the
only equilibrium and every solution exists and stays bounded
for all forward time.

For each $K>1$ a single four-dimensional polynomial family realizes
both attraction bounds with a unique equilibrium and
$|x(t)|\le K|x(0)|$ for all $t\ge0$. At $K=1$ both problems are
decidable for polynomial lists. For entire Taylor programs
with zero as the unique equilibrium, the two problems are
$\Sigma^0_1$-complete and $\Pi^0_2$-complete, respectively.

In sufficiently large fixed dimensions all three classifications
hold for polynomials of every fixed degree at least two
with zero as the only equilibrium. Both
attraction bounds then hold even without nonconstant periodic
orbits.

For homogeneous polynomial fields in each fixed dimension
$n\ge4$, Lyapunov stability is $\Sigma^0_2$-complete at every
sufficiently high fixed degree. At sufficiently high
odd degrees local and global
asymptotic stability coincide and are $\Sigma^0_1$-complete.
In sufficiently large fixed dimensions the Lyapunov stability
result holds at every fixed degree at least three.
For odd degrees both Lyapunov stability classifications
persist at an isolated equilibrium. At every positive even degree
an isolated equilibrium is unstable.

We have formalized the proofs of all these results in Lean~4.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose every solution satisfies $|x(t)|\le 2|x(0)|$ for all $t\ge0$
and zero is the only equilibrium. Which is harder to decide,
convergence to zero from every starting point or convergence from
\emph{some} neighborhood of zero?

The local question is strictly harder, even for four polynomial
equations with rational coefficients. We can replace two by any
fixed $K>1$. At $K=1$ both questions become decidable for polynomial
lists, while the global question becomes the harder one for
analytic fields given by Taylor programs.

For $\dot x=F(x)$ with $F(0)=0$, Lyapunov stability (LS) requires
solutions starting sufficiently near zero to remain arbitrarily
close to it. Local asymptotic stability (LAS) adds convergence from
some neighborhood. Global asymptotic stability (GAS) adds convergence
from every initial point.

\begin{theorem}\label{thm:main}
In every fixed dimension $n\ge4$, rational polynomial lists
and entire Taylor programs give the same exact complexities.
\[
 \begin{array}{c@{\qquad}c@{\qquad}c}
  \LS & \LAS & \GAS\\[2pt]
  \Pi^0_3\text{-complete} & \Sigma^0_3\text{-complete}
                          & \Pi^0_2\text{-complete}
 \end{array}
\]
For polynomials the bounds hold at every fixed exact degree $d\ge d_0$
for some $d_0$ independent of $n$. For Taylor programs they hold
even if we exclude polynomials.
In both models we can require zero to be the only
equilibrium, all solutions to exist for all forward time and
$\bigcup_{t\ge0}\Phi_t(B)$ to be bounded for every bounded set $B$.
\end{theorem}

We measure complexity in the arithmetical hierarchy. A $\Sigma^0_k$
test uses $k$ alternating blocks of integer quantifiers starting with
an existential block. A $\Pi^0_k$ test starts with a universal block.
Completeness means that every problem in the class reduces to the
given test by a computable many-one reduction. \Cref{sec:tests} gives
the formal definitions and the general upper bounds.

The three upper bounds in \cref{thm:main} hold for effective
$C^1$ fields in every finite dimension \cite[Theorem~2.1]{LiuPlane}.
We show that rational polynomials in four variables attain all
three at every sufficiently high fixed degree.

We have formalized the upper bounds and the hardness
proofs in Lean~4. These include the two reductions in
\cref{app:isolation} for LS with a unique equilibrium.
In particular, we verify how
a polynomial flow in four dimensions implements the two-stack
computation used for LAS and GAS. The
\href{https://github.com/j49liu/computational-complexity-of-stability/blob/6f94b6ba84659d70df4679f1092eb9c4ae91a8e1/THEOREMS.md}{theorem guide}
links each result to its Lean statement.

An entire Taylor program computes each rational coefficient exactly
and supplies an effective bound on the absolute tail on each polydisk.
The local results also hold for Taylor programs on a neighborhood
of zero. The polynomial claims follow from
\cref{thm:four-ls,thm:four-las}, and the analytic claims from
\cref{cor:entire}. In each reduction the input fields may agree
to any prescribed finite order at the equilibrium.

\subsection{Why is local attraction harder?}

The difference between LAS and GAS is visible in
the finite-time tests \eqref{eq:las-test} and \eqref{eq:gas-test}.
For GAS we can require every closed ball of integer radius $m$
to enter the ball of radius $1/m$ at a time depending on $m$. For LAS
we must first find a starting ball that works for every target.
The extra existential quantifier is necessary. For a computably
enumerable set $W_e$, the family in \cref{thm:four-las} satisfies
\[
 \begin{array}{rcl}
  \text{convergence from some neighborhood}
     &\Longleftrightarrow& \N\setminus W_e\text{ is finite},\\
  \text{convergence from every initial point}
     &\Longleftrightarrow& \N\setminus W_e\text{ is empty}.
 \end{array}
\]
Throughout this family zero is the unique equilibrium and the bound
$|\Phi_t(x)|\le K|x|$ holds for any preassigned $K>1$, where $\Phi_t$
denotes the solution map. At $K=1$ the norm is nonincreasing.
\Cref{tab:analytic} summarizes the resulting change in complexity.
The proofs for $K=1$ are in \cref{sec:analytic}.

For $K>1$ the same family limits searches for Lyapunov functions.
Even a search that aims only to certify LAS must miss some GAS
polynomial field if its verification rule is sound and uniformly
semidecidable (\cref{cor:las-certificates}).

\begin{table}[htbp]
\centering
\caption{Attraction in every fixed dimension $n\ge4$ with zero the
unique equilibrium and $|\Phi_t(x)|\le K|x|$ for all $x$ and all
$t\ge0$. Each class means completeness. In the first row the
polynomial lower bounds hold at every sufficiently high fixed
exact degree, with a threshold that may depend on $K$.}
\label{tab:analytic}
\smallskip
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Growth factor & Input & LAS & GAS\\
\midrule
Any fixed $K>1$ & Polynomial lists or entire Taylor programs
   & $\Sigma^0_3$ & $\Pi^0_2$\\
$K=1$ & Polynomial lists & decidable & decidable\\
      & Entire Taylor programs & $\Sigma^0_1$ & $\Pi^0_2$\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Why dimension four?}

In the plane both local tests for entire Taylor programs have the
Turing degree of the halting problem, whereas GAS has the degree
of its jump \cite[Table~2 and Theorem~9.1]{LiuPlane}. Thus GAS
is strictly harder than both local tests. From dimension four
onward the order reverses. Both local tests have degree $0'''$,
strictly above the degree $0''$ of GAS. For polynomial lists the
two local questions in the plane are also computable with a
halting oracle \cite[Table~2]{LiuPlane}. Consequently, for both
input models the least dimension in which either local test can
attain its general bound is three or four. We do not know which.
Effective smooth fields already attain both bounds in the plane
\cite[Theorem~5.1]{LiuPlane}.

Even with a unique equilibrium, bounded trajectories can make
large excursions from arbitrarily small initial states. In the LS
reduction we bound all forward images of each fixed ball. Stability
asks whether those bounds can tend to zero with the radius of the
ball. In the attraction reduction the stronger estimate
$|\Phi_t(x)|\le K|x|$ already guarantees stability.

\subsection{What changes with degree?}

Homogeneity lowers all three complexities already in dimension
four. By \cref{thm:hom-four}, in each fixed dimension $n\ge4$
the homogeneous rows of \cref{tab:poly} hold at every sufficiently
high fixed degree. In the LS reduction each nonzero solution stays
in a compact annulus for all real times. Stability asks whether
one can bound the amplification uniformly over all initial
directions. For attraction, scaling reduces the two questions to
a single strict contraction test on the unit ball.

For homogeneous fields an isolated zero is the only equilibrium,
since every nonzero equilibrium generates a ray of equilibria.
At every positive even degree an isolated zero is unstable,
since some ray points outward. At all sufficiently high odd
degrees LS remains
$\Sigma^0_2$-complete in dimension four, even when every forward
trajectory is bounded and solutions from almost every initial
point tend to zero (\cref{thm:iso-hom}).

We can instead fix the degree and allow more variables.
\Cref{tab:poly} gives the results in this regime. One dimension
bound suffices for all the listed degrees. Our proofs
give no numerical value for the common threshold in either regime.

\begin{table}[htbp]
\centering
\caption{Rational polynomial lists in sufficiently large fixed
dimension. Each class means completeness at the indicated fixed
degree. A dash means that the property is impossible.}
\label{tab:poly}
\smallskip
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccc@{}}
\toprule
Fields & Exact degree $d$ & LS & LAS & GAS\\
\midrule
General & $d\ge2$ & $\Pi^0_3$ & $\Sigma^0_3$ & $\Pi^0_2$\\
Homogeneous & odd $d\ge3$ & $\Sigma^0_2$ & $\Sigma^0_1$ & $\Sigma^0_1$\\
Homogeneous & even $d\ge4$ & $\Sigma^0_2$ & --- & ---\\
\bottomrule
\end{tabular*}
\end{table}

The first row follows from \cref{thm:poly-ls,cor:exact}.
The whole first row and the odd-degree homogeneous LS
entry remain valid with zero as the only equilibrium
(\cref{cor:iso-degree}). For both
attraction problems the hardness persists when the equilibrium
is unique and stable, all forward orbits are bounded, and there
are no nonconstant periodic orbits. Even under these promises,
neither the positive nor the negative instances are computably
enumerable. This answers both questions of Shevchenko, Liu and
Liu \cite[Sec.~11.3, p.~75]{SLL2026} in sufficiently large
dimensions. \Cref{thm:main} gives the same enumerability conclusions
in dimension four at sufficiently high degrees without the promise
on periodic orbits.

For the full degree ranges in \cref{tab:poly}, the homogeneous LS
entries follow from \cref{thm:hom-ls}. The odd-degree attraction
entries are due to Shevchenko, Liu and Liu
\cite[Theorem~1.1]{SLL2026}. The even-degree obstruction follows
by time reversal, as recalled in \cref{thm:upper}.

\subsection{Related work}

Arnold \cite{Arnold1976} asked whether an algorithm can decide
stability from the rational coefficients of a polynomial vector
field of fixed degree. In the formulation recalled by
Korda \cite[Sec.~1]{Korda2026}, the dimension is fixed as well.
Korda proved undecidability of LS for homogeneous fields of some
fixed odd degree \cite{Korda2026}, even in dimension five
\cite[Theorem~3.1]{KordaSupplement}. In the plane all three
homogeneous problems are decidable
\cite[Theorem~3.4]{KordaSupplement}. For their complexity in the
bit model see \cite{LiuHomogeneous}.

Ahmadi \cite[Theorem~2.1]{Ahmadi2012} proved that deciding asymptotic
stability of homogeneous cubics is strongly NP-hard when the dimension
varies. In sufficiently large fixed dimensions, Shevchenko, Liu and
Liu \cite[Theorem~1.1 and Corollaries~2.2 and~11.2]{SLL2026}
proved $\Sigma^0_1$-completeness for homogeneous GAS and
$\Sigma^0_1$-hardness for homogeneous LS at every odd degree $d\ge3$.
For general polynomial fields they proved $\Sigma^0_1$-hardness for
both LAS and GAS at every $d\ge3$. \Cref{cor:exact} separates
these two problems and includes quadratic fields.

For homogeneous LS at odd degrees $d\ge3$ in sufficiently large
fixed dimensions, the two reductions in
\cite[Sec.~11.2]{SLL2026} already imply that neither answer is
computably enumerable. The reduction from halting to stability
rules out enumerating the unstable fields. The reduction in
\cite[Remark~11.4]{SLL2026} maps nonhalting to stability.
The machine in \cite[Theorem~6.2]{KordaSupplement} has an
undecidable, computably enumerable halting set. If we could
enumerate the stable fields, we could also enumerate the complement
of that set and hence decide it. This argument does not require
the many-one completeness assumption in \cite[Remark~11.5]{SLL2026}.

By adapting Korda's construction, Dugongue
\cite[Assertion~1]{Dugongue2026} obtained $\Sigma^0_2$-completeness
for homogeneous LS at some fixed dimension and odd degree.

In independent work, Lu \cite[Theorem~1.1]{Lu2026} proved
$\Sigma^0_2$-completeness of homogeneous LS in dimension four
for every odd degree $d\ge143$. In Lu's family a plane consists
of equilibria and every trajectory starting outside that plane
tends to zero. In the LS family of \cref{thm:hom-four}, each
nonzero trajectory stays a positive distance from zero for all
real times. Our proof covers all sufficiently large even degrees
as well as all sufficiently large odd degrees.

Korda's rotation construction \cite[Lemma~7.1]{Korda2026}
makes the equilibrium unique while preserving homogeneous LS.
Starting with four variables of degree $d$, it gives six variables
of degree $2d+1$. The construction in \cref{app:isolation} keeps
four variables. One angle continues to move wherever the other
stops, so the singularities of the clock create no equilibria.

Combined with the cubic reduction in \cite[Theorem~2.4]{SLL2026},
Lu's result also gives $\Sigma^0_2$-hardness at every odd degree
$d\ge3$ in sufficiently large dimensions. \Cref{thm:hom-ls}
gives a separate proof and covers every even degree $d\ge4$ as well.

Korda's reduction for polynomial GAS
\cite[Theorem~3.3]{KordaSupplement} keeps zero as the unique
equilibrium with $DF(0)=-I$. Every input is LAS, and on each
negative instance some solution escapes in finite time.
In \cref{thm:four-las} all forward solutions exist and satisfy
\eqref{eq:four-growth}. Both LAS and GAS vary on this one family.

For right-hand sides given by expressions in elementary functions,
da Costa and Doria \cite{DaCostaDoria1993} studied undecidability
of stability. In their formulation of $\delta$-stability,
Gao, Kong and Clarke \cite[Definitions~4.9 and~4.16]{Gao2014}
allow a negative answer to certify that a $\delta$-perturbation
of the stability formula is false. We require an exact answer for
the given field. Gra\c ca and Zhong \cite[Theorem~3.2]{GracaZhong2015}
constructed a computable analytic system with a hyperbolic sink
whose basin is noncomputable. Given a field with a stable origin,
our GAS test asks whether its basin is all of $\R^n$.

\subsection{Guide to the proofs}

The four-dimensional LS and attraction arguments are independent.
For LS, \cref{sec:four-ls} uses a sequence of narrow pulses in one
turn of a rotating coordinate. The net radial change tests an
integer polynomial system. The proof uses the finite-fiber consequence
of the single-fold representation theorem \cite{SingleFold2026}.
To make the equilibrium unique, \cref{app:isolation}
uses two rotations. The first harmonic controls the time spent
in a range of angles. The second controls radial growth. This
separation gives both the general and the homogeneous LS bounds.

For attraction, \cref{sec:four-las} assigns each missing integer a
scale at which convergence must fail. A reversible computation
checks the integer. In \cref{sec:periods} three closed paths on
a family of algebraic curves implement the elementary operations
on two stacks. \Cref{sec:routing} realizes these operations in the
three coordinates available for direction. \Cref{sec:radius} uses
the fourth coordinate to test the scale and bounds the growth
from every initial point. \Cref{app:interpreter} supplies the
discrete computation. This argument uses no Diophantine
representation theorem.

For homogeneous fields, \cref{sec:hom-four} uses the same angular
computation with only the first inspection. Each successful
computation increases an angle by one turn. For attraction we
subtract a constant loss per unit of angular time. For LS we
replace the computation by a finite countdown and record the
total number of turns.

Readers interested in small degrees can go directly from
\cref{sec:tests} to \cref{sec:poly-ls,sec:poly-las,sec:lift}.
Those sections give independent reductions for \cref{tab:poly}.
\Cref{sec:analytic} treats analytic inputs and the endpoint $K=1$.
\Cref{sec:analytic-ls,sec:analytic-las} give direct analytic
constructions by resonance and Laurent series.

\section{Stability tests and index sets}\label{sec:tests}

\subsection{Solutions and inputs}

Let $F(0)=0$ and let $\Phi_t(x)$ denote the maximal solution at
time $t$ from $x$ of $\dot x=F(x)$ in $\R^n$. Write $B_a$ and
$\overline B_a$ for the open and closed Euclidean balls of radius
$a$ about zero. An inclusion involving $\Phi_t$ requires every
indicated solution to exist through $t$.

The origin is \emph{Lyapunov stable} (LS) if for each $\varepsilon>0$
there is $\delta>0$ such that $\Phi_t(B_\delta)\subset B_\varepsilon$
for every $t\ge0$. It is \emph{locally asymptotically stable} (LAS)
if it is LS and all solutions from some neighborhood exist for all
forward time and tend to zero. For \emph{global asymptotic stability}
(GAS) we require LS and this convergence from every initial point.
When we say that a field has one of these properties, we refer to
its equilibrium at zero.

A polynomial input is a finite list of rational coefficients and
exponents. The degree of a field is the maximum total degree of its
components. Unless stated otherwise a prescribed degree is exact.
A homogeneous field of degree $d$ satisfies $F(cx)=c^d F(x)$ for
real $c$. We write $|x|$ or $\|x\|$ for the Euclidean norm.
We use complex coordinates for pairs of real coordinates.
All operations on them, including real parts and complex conjugation,
are interpreted in the real coordinates.

An \emph{entire Taylor program} gives, for each component, the
coefficient $a_\alpha\in\Q$ of $x^\alpha$ exactly on input
$\alpha\in\N^n$, where $\N=\{0,1,\ldots\}$. Given rational $R>0$
and $j\in\N$, it also supplies an $m$ with
\[
             \sum_{|\alpha|>m}|a_\alpha| R^{|\alpha|}<2^{-j}.
\]
Thus each component extends holomorphically in the complexifications
of the real coordinates. Taking a larger $R$ gives effective uniform
approximations to the field and its derivatives on compact boxes.
For local questions one can instead give a positive rational radius
of convergence and require the bounds only for smaller radii.
We call these \emph{local Taylor programs}. Algorithms on program
inputs need only work on valid names. In particular we do not
ask whether a proposed program is total or its tail bounds correct.

Exact access to a coefficient is stronger than an algorithm
that approximates it to arbitrary precision. For example, let
$a=2^{-j}$ if a given machine halts at stage $j\ge1$ and $a=0$
otherwise. The linear field $x\mapsto ax$ and all its derivatives
can be approximated uniformly on compact boxes by finite simulation.
A uniform conversion of these data to the exact rational coefficient
would decide halting. On the other hand, every finite polynomial
list supplies both the coefficient algorithm and a tail cutoff.
This transfers polynomial lower bounds to Taylor programs.

\subsection{The hierarchy}

A predicate on integer codes is computably enumerable (c.e.) if a
procedure halts precisely on its positive instances. It is
$\Sigma^0_k$ if it can be written with $k$ alternating blocks of
number quantifiers over a decidable relation, starting with an
existential block. The complementary class $\Pi^0_k$ starts with a
universal block. In particular $\Sigma^0_1$ consists of the c.e.\
sets. Hardness and completeness refer to computable many-one
reductions. For a promise an upper bound need agree with the
question only on the promised inputs, and a reduction must satisfy
the promise on both answers.

We use $0'$ for the Turing degree of the halting problem and
$0'',0'''$ for its next two jumps. A complete problem on either
side of level $k$ has the degree of the $k$th jump
\cite[Secs.~16--17]{Marks2024}. A degree comparison alone does
not determine which answers can be enumerated.

Fix an acceptable enumeration of partial computable functions
$\varphi_e$ and let $W_e=\{m\in\N:\varphi_e(m)\text{ halts}\}$.
We use the complete predicates
\begin{equation}\label{eq:indices}
\begin{aligned}
  W_e\text{ is finite}     &\quad (\Sigma^0_2),\\
  W_e=\N                   &\quad (\Pi^0_2),\\
  \N\setminus W_e\text{ is finite} &\quad (\Sigma^0_3).
\end{aligned}
\end{equation}
See \cite[Propositions 17.4--17.5 and Theorem 17.7]{Marks2024}.
Shifting all elements by one gives the same statements over positive
integers. Enumerations can report at most one new element per stage.

For LS we use a uniformly c.e.\ family $W_{e,j}\subseteq\N$,
$j\ge1$, for which
\begin{equation}\label{eq:rows}
                 \forall j\ge1\quad W_{e,j}\text{ is finite}
\end{equation}
is $\Pi^0_3$-complete. Write a complete predicate
as $\forall j\ge1\,\exists k\,\forall l\,P(e,j,k,l)$ with $P$
decidable. At stage $s$ of row $j$, enumerate the least $k\le s$
passing all tests $l\le s$, or $s+1$ if there is none.
The reported values stabilize at the least witness when one exists
and tend to infinity otherwise.

\subsection{Upper bounds}

We recall the finite-time argument of \cite[Sec.~2]{LiuPlane}.
On a compact time interval, existence and strict containment of
the final image of a closed ball in a prescribed open ball are
jointly semidecidable. Local enclosures can be computed from
uniform bounds on the field and its derivative. By subdivision
and continuation one can enumerate certificates for the whole
ball. If the test holds, continuous dependence gives a compact
set of solution segments and a positive final margin, so a
finite subdivision suffices. See also
\cite[Theorem~21]{CollinsGraca2009} for effective solution on the
maximal interval. For local fields require all intermediate images
to stay in the supplied open domain.

\begin{theorem}\label{thm:upper}
In any fixed dimension the three tests LS, LAS and GAS belong to
$\Pi^0_3$, $\Sigma^0_3$ and $\Pi^0_2$, respectively.
For homogeneous polynomial fields LS belongs to $\Sigma^0_2$.
In this class LAS and GAS coincide and belong to $\Sigma^0_1$.
Both are impossible at even degrees.
\end{theorem}

\begin{proof}
For LS require that for every integer $m\ge1$ some integer $k>m$
has the following property. No rational start in $B_{1/k}$ reaches
norm strictly larger than $1/m$ at a nonnegative rational time.
A strict violation can be enumerated and persists under small
perturbations. A trajectory ceasing to exist in finite time must
leave the closed target ball by continuation. The weak bound thus
obtained suffices by taking $1/m<\varepsilon$. For local inputs
use only targets with closure in the given domain.

For LAS and GAS the respective tests are
\begin{align}
 &\exists a\in\Q_{>0}\ \forall m\ge1\ \exists T\in\Q_{>0}
       &&\Phi_T(\overline B_a)\subset B_{a/(m+1)},\label{eq:las-test}\\
 &\forall m\ge1\ \exists T\in\Q_{>0}
       &&\Phi_T(\overline B_m)\subset B_{1/m}.\label{eq:gas-test}
\end{align}
Here $m$ is integral. At a stable equilibrium, convergence is
uniform on each compact subset of its basin. Indeed each point
reaches a neighborhood from which trajectories stay in the target.
The same time works on a neighborhood of the point. A finite
subcover gives the assertion.

Conversely let $S$ be the first witnessed time, for $m=1$.
In \eqref{eq:las-test} the closed ball of radius $a$ returns
inside itself at $S$. In \eqref{eq:gas-test} the closed unit ball
has this property. For the relevant closed ball $B$, and a witness
$T_m$ with target radius $\eta_m$, write
$t=kS+T_m+u$ for $t\ge T_m$, $0\le u<S$. Then
\[
                \Phi_t(B)\subset \Phi_{[0,S]}(B_{\eta_m}).
\]
The right side shrinks to zero by continuity on the fixed interval.
This proves uniform attraction on $B$ and hence LS by finite-time
continuity. In the global case every point eventually enters $B$.
The strict inclusions are c.e., giving the stated upper bounds.

For homogeneous degree $d$, the identity
$\Phi_t(cx)=c\Phi_{c^{d-1}t}(x)$ for $c>0$ makes LS equivalent to
one common bound on the forward trajectories from the unit ball.
Given such a bound, scale down to any target. Conversely scale
the neighborhood for target radius one up to the unit ball.
For each integer bound a strict violation is c.e.\ as in the LS
test, so existence of a bound is $\Sigma^0_2$.

The same scaling extends local attraction to every initial point.
For homogeneous fields of degree $d\ge1$ it suffices to test
\[
           \exists T\in\Q_{>0}\qquad
           \Phi_T(\overline B_1)\subset B_{1/2}.
\]
Necessity follows from uniform attraction on the closed unit ball.
Conversely, a ball of radius $a>0$ contracts to one of radius $a/2$
in time $a^{1-d}T$. During this step its image stays in
$\overline B_{Ma}$, where $M$ bounds the images of the unit ball
through time $T$. Iterate with $a, a/2, a/4,\ldots$. The step
lengths have divergent sum, so every solution exists forward,
converges to zero and has norm at most $M$ times its initial norm.
The displayed test is c.e.

For even $d$, if $x(t)$ is a nonzero solution tending to zero,
then $-x(T-t)$ is a solution on $[0,T]$ starting arbitrarily
close to zero for large $T$ and reaching norm $|x(0)|$.
This contradicts LS.
\end{proof}

\section{Lyapunov stability in four dimensions}\label{sec:four-ls}

We prove that the LS bound in \cref{thm:upper} is sharp on $\R^4$
by reducing the $\Pi^0_3$-complete predicate \cref{eq:rows} to LS.
We use two complex coordinates $z,w$. The modulus of $z$ stays fixed
and twice its argument supplies a clock. Over one turn of the clock,
the change in $|w|^2$ tests for integer solutions of a polynomial
system. An infinite row gives a sequence of clock radii tending
to zero at which repeated turns drive $|w|$ above a fixed positive
threshold.

\begin{theorem}\label{thm:four-ls}
There is an integer $d_0$ such that, for every fixed $n\ge4$ and
every fixed $d\ge d_0$, LS for rational polynomial fields of exact
degree $d$ on $\R^n$ is $\Pi^0_3$-complete. The same classification
holds for entire Taylor programs in every fixed dimension $n\ge4$.
In both cases the lower bound holds for fields whose solutions exist
for all forward time and whose forward images of each bounded set
have bounded union. For each fixed $k\ge0$ the fields can also have
zero $k$-jet at the origin, with $d_0$ allowed to depend on $k$.
All these conclusions hold with zero as the only equilibrium.
\end{theorem}

We give two constructions. The first, developed in this
section, has two planes of equilibria in dimension four. It lets
us test the integer equations by a sequence of elementary flows.
The second, in \cref{app:isolation}, keeps one of two angles moving
at every nonzero point off the axes and contracts along the axes.
It also treats homogeneous fields. The boundedness
assertion allows the bound on an excursion to depend on the
initial set. The question for LS is whether these bounds can tend
to zero as the initial ball shrinks.

\subsection{A test for finite rows}

Apply the single-fold representation theorem
\cite[Theorem~1.1]{SingleFold2026} to the fixed c.e.\ relation
\[
             \{(e,j,l)\in\N^3:j\ge1,\ l\in W_{e,j}\}.
\]
Keep $j,l$ and all auxiliary variables in the representation.
For each of these variables add an equation expressing it as
a sum of four squares of new integer variables. By Lagrange's
four-square theorem each natural number has a nonempty finite set
of such representations. We obtain fixed integer polynomials $P_\nu(e,y)$
in a tuple $y$ of length $m$, with the following property. The
common zeros $k\in\Z^m$ for fixed $e$ project in the first two
coordinates onto exactly the pairs $(j,l)$ above, with finite
fibers. Finiteness of the fibers is the only part of the uniqueness
assertion we use.

Write $C=2\pi$ and let $d_*\ge1$ bound the degrees in $y$. Choose
integers
\[
 D>2d_*+12,\qquad a_1=1,\qquad a_{i+1}-a_i>D+d_*+10
                   \quad(1\le i<m).
\]
The parameter $T$ will equal $|z|^{-2}$, so small clock radii
correspond to large $T$. For $T>1$ and an angle $\phi$ set
\begin{equation}\label{eq:fls-arithmetic}
 \begin{aligned}
 h_i&=CT\sin(\phi+CT^{a_i}),&
 S(h)&=1+\sum_{i=1}^m h_i^2,\\
 E_e(h)&=\sum_\nu P_\nu(e,h)^2
             +\sum_{i=1}^m(1-\cos(C h_i)).
 \end{aligned}
\end{equation}
Our desired change in the squared radius $x=|w|^2$ will be a
small positive multiple of
\begin{equation}\label{eq:fls-test}
 G_e(T,x,\phi)=\big(1-(1+h_1^2)x\big)S(h)^4-T^2-T^D E_e(h).
\end{equation}
The last term penalizes deviations from an integer zero. The factor
containing $h_1$ limits the radius up to which a given row can
produce growth. The term $-T^2$ eventually dominates the contribution
of any fixed finite set of zeros.

\begin{lemma}[Signs of the radial change]\label[lemma]{lem:fls-signs}
There is a positive integer $J$, independent of $e$, with the
following properties.
\begin{enumerate}
\item If every row $W_{e,j}$ is finite, then for every $0<\eta<1$
and all sufficiently large $T$,
\[
       G_e(T,x,\phi)\le-1\qquad
            (\eta\le x\le1,\ \phi\in\R).
\]
\item If $W_{e,j}$ is infinite, put $\gamma_j=1/(4(1+j^2))$.
For arbitrarily large $T$,
\[
       G_e(T,x,\phi)\ge1\qquad
             (0\le x\le\gamma_j,\ |\phi|\le T^{-J}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose first that every row is finite and that $G_e>-1$ along
a sequence with $T\to\infty$ and $x\in[\eta,1]$. Then
$(1+h_1^2)x<1$ and $E_e(h)=O(T^{8-D})$, since $|h_i|\le CT$.
Round each $h_i$ to a nearest integer $k_i$. The inequality
$1-\cos(2\pi u)\ge8\,\operatorname{dist}(u,\Z)^2$ gives
$|h_i-k_i|=O(T^{4-D/2})$. By the mean value theorem,
\[
 |P_\nu(e,k)|\le |P_\nu(e,h)|+O_e(T^{d_*-1}T^{4-D/2})=o(1).
\]
Thus all the integers $P_\nu(e,k)$ vanish for large $T$. The
index $k_1$ stays bounded in terms of $\eta$. Finiteness of those
rows and of the fibers leaves only finitely many possible $k$.
Hence $S(h)$ stays bounded, contradicting \cref{eq:fls-test}.

Now take zeros $k$ from an infinite row $j$ with
$R=1+\sum_i k_i^2\to\infty$. We choose $T\in[R,R+m]$ so that
\begin{equation}\label{eq:fls-hit}
       |h_i(T,0)-k_i|\le T^{-D-d_*-3}\qquad(1\le i\le m).
\end{equation}
Starting at $R$, increase $T$ successively to solve
$CT\sin(CT^{a_i})=k_i$ for $i=1,\ldots,m$. At step $i$ an
increase of at most $R^{1-a_i}$ suffices. Over an interval of
this length the phase advances by at least $C$. The values at a
sine minimum and maximum bracket $k_i$ since $|k_i|\le\sqrt R$.
The derivative of
$h_i(T,0)$ on $[R,R+m]$ is $O(R^{a_i})$. All later steps
together therefore perturb the $i$th value by
$O(R^{a_i+1-a_{i+1}})$ for $i<m$, and the last equality is exact.
This proves \cref{eq:fls-hit} for large $R$.

At these parameters the mean value theorem and
$1-\cos v\le v^2/2$ give $T^D E_e(h)=o(1)$ at $\phi=0$.
Also $S(h)/T\to1$ and $h_1\to j$. The coefficient of $S(h)^4$
in \cref{eq:fls-test} is at least $1/2$ on $0\le x\le\gamma_j$
for all large $R$. Thus $G_e(T,x,0)$ tends uniformly to
$+\infty$ there. On $0\le x\le1$, $|\partial_\phi G_e|$ is
bounded by a constant depending on $e$ times a fixed power of
$T$, by \cref{eq:fls-arithmetic,eq:fls-test}. Taking $J$ larger
than that exponent plus two proves the second assertion.
\end{proof}

\subsection{Realizing the test by a finite sequence of flows}

We next produce the trigonometric expressions in
\cref{eq:fls-test} from fields with rational coefficients. The
parameter $T$ stays fixed during every operation. For this part
allow $x$ to take both signs and work on the cylinder
$\R\times(\R/2\pi\Z)$ with coordinates $(x,\phi)$. Angular
increments are computed on a continuous lift.

An operation runs a vector field for time $C$. We use generators
whose coefficients are Laurent polynomials in $T$ and polynomials
in $x,\cos\phi,\sin\phi$, with rational coefficients. Some
generators carry a further factor $\epsilon^a$ with $a\ge1$ an
integer. For fixed $T$ the map of such an operation has expansion
$\operatorname{Id}+\epsilon^a C V+O(\epsilon^{a+1})$, where $V$
is the generator before multiplication by $\epsilon^a$. All
expansions here are local on bounded strips in $x$ and use
$\epsilon$ near zero. We will give bounds uniform as $T$ grows
after constructing the sequence.

Together with their inverses we also use the maps
\begin{equation}\label{eq:fls-shears}
 \begin{aligned}
 (x,\phi)&\longmapsto(x,\phi+CT^{a_i}),\\
 (x,\phi)&\longmapsto(x,\phi+\lambda x),& \lambda&=CT^3,\\
 (x,\phi)&\longmapsto(x+\delta\sin\phi,\phi),& \delta&=CT^{-2}.
 \end{aligned}
\end{equation}
These maps are independent of $\epsilon$. Their generators are
$T^{a_i}\partial_\phi$, $T^3x\partial_\phi$
and $T^{-2}\sin\phi\,\partial_x$. In particular all occurrences
of $C$ in these maps arise from elapsed time.

\begin{lemma}[Synthesis of the test]\label[lemma]{lem:fls-synthesis}
There are integers $b,M\ge1$ and a finite sequence of the above
operations whose composition is
\begin{equation}\label{eq:fls-leading}
 \operatorname{Id}+\epsilon^b C^M G_e(T,x,\phi)\partial_x
                         +O(\epsilon^{b+1}).
\end{equation}
The list of generators, their degrees and the exponents can be
fixed independently of $e$, with $e$ entering only through
computable rational coefficients.
\end{lemma}

\begin{proof}
Say that a sequence realizes $U$ at order $a$ if its expansion is
$\operatorname{Id}+\epsilon^a U+O(\epsilon^{a+1})$. Concatenating
sequences of equal order adds their fields. One can match orders
at a common multiple by substituting a power of $\epsilon$ in
each sequence. Reversing the list of generators and negating each
one gives the exact inverse.

If two sequences realize $U,V$ at orders $a,b'$, running the two
sequences and then their inverses in the same order realizes
\[
                  [U,V]=DV\,U-DU\,V
\]
at order $a+b'$. Indeed the two opposite compositions agree
through order $a+b'-1$. Their first possible difference is
$\epsilon^{a+b'}(DV\,U-DU\,V)$, by Taylor expansion of each
displacement at the point shifted by the other. Composing with
the inverse of the opposite composition preserves this leading
difference. Running a fixed map $L$, a sequence realizing $V$,
and then $L^{-1}$ realizes $L^*V=(DL)^{-1}(V\circ L)$.
These operations also allow multiplication of a realized field by
a rational scalar times an integer power of $T$. Apply the factor to each
summand of a sum and to one operand of a bracket, using the inverse
of the modified sequence wherever the inverse is called for.
At a small generator simply scale its coefficient. Pullback is
linear, so the fixed maps in \cref{eq:fls-shears} stay unchanged.

Write $\partial=\partial_x$. Pulling $CT\sin\phi\,\partial$
back by the first map in \cref{eq:fls-shears} realizes
$h_i\partial$. To obtain $\cos(C h_i)$ we use the second map,
$L(x,\phi)=(x,u)$ with $u=\phi+\lambda x$. For $f=\sin$ or
$\cos$, take $f_0=-\cos$ or $\sin$, respectively. Then
\[
 L^*(f(\phi)\partial)+[\partial,f_0(u)\partial_\phi]
                         = f(u)\partial .
\]
The pullback has angular component $-\lambda f(u)$ and the
bracket adds $\lambda f(u)$. Both terms can be realized with
the factor $C^2$. For the first, form
$[C\partial_\phi,C f_0(\phi)\partial]$ before pulling back.
For the second, pull back $C f_0(\phi)\partial_\phi$ by $L$
and take its bracket with $C\partial$ on the left.

Set $b_i=\delta\sin(\phi+CT^{a_i})$. Conjugating the translation
in \cref{eq:fls-shears} by the constant rotation gives
$(x,\phi)\mapsto(x+b_i,\phi)$. Its pullback preserves $\partial$.
Consequently we can realize both fields in the bracket
\begin{equation}\label{eq:fls-nested}
 \begin{aligned}
 [C^2\cos u\,\partial,C^2\sin(u+\lambda b_i)\partial]
   &= C^4\lambda\cos(\lambda b_i)\partial\\
   &= C^5 T^3\cos(C h_i)\partial .
 \end{aligned}
\end{equation}
The common angle $u$ cancels, so the nested cosine is independent
of the initial radius. Multiplication by $T^{-3}$ leaves the
factor $C^5$.

For $f,g$ independent of $x$ we have
\[
 \begin{aligned}
 [f\partial,x\partial]&=f\partial,&
 [f\partial,x^2\partial]&=2xf\partial,\\
 [f\partial,[g\partial,x^2\partial]]&=2fg\partial .
 \end{aligned}
\]
Using the available fields $C x\partial$ and $C x^2\partial$
in these identities gives an extra factor $C$ in each formula.
Thus the last identity forms products and the first raises the
power of $C$ by one. Expand \cref{eq:fls-test} as a sum of
monomials, using $C\partial$ for constants. Form all products
independent of $x$ first and introduce the factor $x$ last where
needed. Before that last step, raise the powers of $C$ so that
the final terms all have the same factor $C^M$. Matching the
orders and adding proves \cref{eq:fls-leading}. The fixed
polynomial template gives a fixed list even when a coefficient
vanishes for a particular $e$.
\end{proof}

\subsection{One turn of an autonomous clock}

We now choose $\epsilon$ as a function of $T$ and run the
operations of \cref{lem:fls-synthesis} in successive short
intervals of a clock angle $\theta$. We need the error in $\phi$
to remain small over many turns, since \cref{lem:fls-signs}
guarantees a positive sign on an interval of width $2T^{-J}$.
We also allow a perturbation of the radial equation to bound
the solutions far from the origin.

\begin{lemma}[Return estimates]\label[lemma]{lem:fls-return}
There are positive integers $B,P$ and rational functions $U,V$
of $T,\cos\theta,\sin\theta,x,\cos\phi,\sin\phi$ such that the system
\[
              \frac{dx}{d\theta}=U+q,\qquad
              \frac{d\phi}{d\theta}=V
\]
has the following properties. The functions $U,V$ have no poles
for $T>0$ on the cylinder, and $U$ is polynomial of degree at most
two in $x$. The perturbation $q$ may be any smooth function
bounded by $O(T^{-P})$ on each fixed bounded strip in $x$,
uniformly in the lifted angles. For each fixed $R\ge1$, as $T\to\infty$,
the return from $\theta=0$ modulo $C$ to the next such section
satisfies, uniformly for $|x|\le R$,
\begin{equation}\label{eq:fls-return}
 \begin{aligned}
  x_+-x&=C^M T^{-B}G_e(T,x,\phi)+O(T^{-B-J-3}),\\
  \phi_+-\phi&=O(T^{-B-J-3}).
 \end{aligned}
\end{equation}
Every segment of angular length at most $C$ starting at any
phase with $|x|\le R$ changes $x$ by $O(T^{-2})$.
The exponents and the template of rational functions are
independent of $e,R$. The constants in the bounds may depend
on $e,R$ and the perturbation bounds.
\end{lemma}

\begin{proof}
We first bound the Taylor remainder in \cref{eq:fls-leading}.
On $|x|\le R+3$ all derivatives of the unscaled generators through
any fixed order are bounded by powers of $T$ with exponents
independent of $e,R$. Choose a positive integer $H_0$ so that for
$|\epsilon|\le T^{-H_0}$ each small generator $\epsilon^a V_j$
and its first spatial derivatives are $O(T^{-3})$ there.
For times of absolute value at most $C$, the derivatives of its
flow through order $b+1$ in the initial state and $\epsilon$
are polynomially bounded in $T$. Indeed, differentiate the
integral equation successively. The highest derivative satisfies
a linear equation with coefficient $\epsilon^a DV_j$ and hence
a bounded growth factor. The remaining terms are products of
derivatives of the generator and lower derivatives of the flow,
so induction gives the assertion.

The three fixed maps in \cref{eq:fls-shears} have explicit
polynomial bounds for these derivatives, also at intermediate
times. Each changes $x$ by at most $CT^{-2}$. Since the list
is finite, all partial compositions from $|x|\le R+1$ stay in
$|x|\le R+2$ for large $T$. The chain rule and Taylor's theorem
therefore bound the remainder by $O(T^{A}|\epsilon|^{b+1})$
for a fixed exponent $A$. Take an integer $H>H_0+A+J+4$ and
put $\epsilon=T^{-H}$ and $B=Hb$. Increase $H$ if needed so that the leading
displacement in \cref{eq:fls-leading} is $O(T^{-3})$. This
proves \cref{eq:fls-return} for the composition of the flows.

To implement the composition, give the successive operations
disjoint closed intervals in $(0,C)$, in their order. Choose
a center $\theta_j$ in the interior of each with rational sine
and cosine. Such points are dense by the rational parametrization
of the unit circle. For a large integer $N$ put
\[
 \rho=\frac{T^N}{1+T^N},\qquad
 K_j(\theta)=\frac{1-\rho^2}
                   {1-2\rho\cos(\theta-\theta_j)+\rho^2}.
\]
Let $F_j$ denote the actual generators after the substitution
for $\epsilon$, including the fixed generators and inverses.
Define
\begin{equation}\label{eq:fls-pulses}
                  (U,V)=\sum_j K_j(\theta) F_j .
\end{equation}
Each kernel is positive and has integral $C$ over a turn, by
the geometric series. Outside its assigned interval it is
$O(T^{-N})$. The rationality and degree assertions follow
from the list of elementary generators, whose radial components
have degree at most two in $x$.

On $|x|\le R+2$ every radial component of an $F_j$ is
$O(T^{-2})$. Hence for $P\ge2$ the total variation of $x$
over any interval of length at most $C$ is $O(T^{-2})$ as
long as the solution stays in the strip. Starting at $|x|\le R$
this bound prevents exit, and the solution exists through the
interval by continuation. This proves the partial-turn assertion.

It remains to compare the maps in both coordinates. On the
interval of operation $j$ the omitted terms, consisting of the
other pulses and $(q,0)$, have integrated norm
$O(T^{A_1-N}+T^{-P})$ for a fixed $A_1$. We use a derivative
bound for the individual flow to control the effect of these
terms even in the presence of a large shear. Write $y=(x,\phi)$,
let $\Phi^j$ denote the flow of $F_j$, and put
$a(\theta)=\int_\theta^{\theta_*}K_j(v)\,dv$ for the right
endpoint $\theta_*$ of the interval. Along the actual solution,
\[
 \frac{d}{d\theta}\Phi^j_{a(\theta)}(y(\theta))
    =D\Phi^j_{a(\theta)}(y(\theta))
                  \big(y'(\theta)-K_j(\theta)F_j(y(\theta))\big).
\]
Since $0\le a(\theta)\le C$, the derivative on the right
has a polynomial bound from the first part of the proof.
Integration bounds the discrepancy from the flow of the one
retained pulse. Its duration differs from $C$ by $O(T^{-N})$,
at a further cost of at most $O(T^{-N})\sup|F_j|$.
On gaps the same argument uses the identity map.

Composing the finitely many estimates costs only further powers
of $T$, by the derivative bounds for the individual maps.
The resulting error is $O(T^{A_2-N}+T^{A_2-P})$ with $A_2$
independent of $N,P$. Taking both integers larger than
$A_2+B+J+4$ proves \cref{eq:fls-return}.
\end{proof}

\subsection{The polynomial field and its trajectories}

On $zw\ne0$ use the variables
\[
 T=|z|^{-2},\qquad x=|w|^2,\qquad
 e^{\mathrm i\theta}=z^2/|z|^2,\qquad
 e^{\mathrm i\phi}=w^2/x .
\]
Both angles are doubled so the equations in real coordinates
are rational. For an integer $\ell\ge0$ put
$\chi_\ell=(1+\operatorname{Re}z)^\ell$. First consider the
rational field
\begin{equation}\label{eq:fls-field}
 \begin{aligned}
 z'&=\tfrac{\mathrm i}2\chi_\ell z,\\
 w'&=\chi_\ell\left(\frac{U}{2x}+\frac{\mathrm i V}2\right)w
                     -\frac{T^{-P}(1+x)^3}{2x}w .
 \end{aligned}
\end{equation}
The factor $\chi_\ell$ will give the desired exact degree.
The last term controls large $x$ since the radial component
$U$ in \cref{eq:fls-pulses} has degree at most two in $x$.

Choose a common polynomial multiplier $D_e$ independent of $\ell$.
Take the product of the squares of the polynomial denominators
in the two parts of \cref{eq:fls-field}, with an additional
factor $|z|^2|w|^2$. Use the displayed positive denominators
before cancellation. Then $D_e>0$ on $zw\ne0$, and the cleared
polynomial field vanishes on both coordinate planes $z=0$ and
$w=0$. Uniqueness prevents any other trajectory from reaching
these planes in finite time. The radius $|z|$ remains constant.

For each fixed $\ell$ and all large $T$, $\chi_\ell\ge1/2$,
so $\theta$ increases strictly off the planes. In angular time
the cleared field has exactly the equations of
\cref{lem:fls-return} with
\[
                     q=-T^{-P}(1+x)^3/\chi_\ell .
\]
The two lifts of a doubled angle may give different values of
$\chi_\ell$. On each lift the required perturbation bound holds
uniformly, so \cref{eq:fls-return} holds at every turn. Each
finite angular segment in a compact subset of $zw\ne0$ takes
finite physical time since $D_e\chi_\ell$ has a positive
minimum there for these $T$.

\begin{lemma}[Bounded forward images]\label[lemma]{lem:fls-bounded}
For every $e,\ell$ the cleared field has global forward solutions,
and the union of the forward images of each bounded set is bounded.
\end{lemma}

\begin{proof}
Fix a bounded set of starts with $x(0)\le R$, where $R\ge2$.
For $R\le x\le R+1$ we have $G_e\le-T^2$ by \cref{eq:fls-test}.
For all sufficiently large $T$, complete turns starting in this
interval therefore decrease $x$, and partial turns change it by
less than $1/4$. An upward crossing from $R$ to $R+1$ is
impossible. Indeed, from the last hit of $R$ before a first
hit of $R+1$, at most two incomplete turns together add less
than $1/2$, and the intervening complete turns add nothing
positive. The angular speed is bounded on the compact segment
of any such crossing, so only finitely many turns occur there.

For all remaining starts off the coordinate planes, $T$ lies
in a compact subinterval of $(0,\infty)$ because the initial
$|z|$ is bounded. On this range $\chi_\ell$ is bounded and
the coefficients of $U$ as a polynomial in $x$ are bounded
uniformly in the angles. Thus in \cref{eq:fls-field}
\[
                 x'=\chi_\ell U-T^{-P}(1+x)^3
\]
is strictly negative for all sufficiently large $x$, uniformly
on the range. Clearing preserves this sign. Together with the
stationary coordinate planes these bounds give a common bounded
set for the trajectories on their forward intervals of existence.
Continuation now gives the result.
\end{proof}

\begin{proof}[Proof of \cref{thm:four-ls} without the uniqueness requirement]
Suppose first that all rows are finite. Fix $0<\eta<1/4$.
For large $T$, \cref{lem:fls-signs,lem:fls-return} give a
strict decrease in $x$ over each complete turn starting with
$\eta\le x\le1$. Starting anywhere in $0<x\le1$, a partial
turn changes $x$ by less than $\eta/4$. The last-passage
argument of \cref{lem:fls-bounded} excludes any upward crossing
from $\eta$ to $2\eta$. Thus $x(0)<\eta/2$ and sufficiently
small $|z(0)|$ imply $x(t)<2\eta$ for all $t\ge0$, including
on the stationary planes. Since $|z(t)|=|z(0)|$, this proves LS.

Conversely, let $W_{e,j}$ be infinite. Take the arbitrarily
large $T$ of \cref{lem:fls-signs} and start at
\[
             \theta=\phi=0,\qquad |z|=T^{-1/2},\qquad x=T^{-1}.
\]
Consider the first $\lceil3T^B\rceil$ turns or stop earlier if
$x$ reaches $\gamma_j$. By \cref{eq:fls-return} the accumulated
angular error in $\phi$ at the sections is
$O(T^{-J-3})<T^{-J}$. Hence every completed turn before stopping
gains at least $T^{-B}/2$ in $x$. Inductively $x\ge T^{-1}$
at the sections, and the partial-turn estimate gives
$x>1/(2T)$ between them. This also justifies each next turn in
physical time. Until the first hit the state stays in a compact
set away from the coordinate planes at this fixed $T$. The
total gain if all these turns were completed without a hit would
exceed $\gamma_j$. Thus the initial norms tend to zero while
the trajectories reach norm at least $\sqrt{\gamma_j}$. This
contradicts LS.

It remains to fix the degree. Write the cleared field as
$\chi_\ell A_e+B_e$ with $B_e$ the contribution of the last
term in \cref{eq:fls-field}. The field $A_e$ is nonzero by its
$z$ component. Both degrees have a common finite upper bound
independent of $e$. Indeed the Diophantine polynomials, the list
of operations, the centers and the powers in the estimates are
fixed. The input $e$ changes only rational coefficients. In
particular the existence of the single-fold representation for
one fixed relation suffices to fix a finite polynomial template.
The argument gives no numerical degree threshold.

For every target $d$ above the common bound, compute
$d_e=\deg A_e$ and take $\ell=d-d_e$. The first term now has
degree $d$ and the second has smaller degree. This works for
both odd and even $d$, since positivity of $\chi_\ell$ was
needed only for large $T$. To prescribe a zero $k$-jet, include
a sufficiently large fixed power of $|z|^2+|w|^2$ in $D_e$
before choosing the degree. All the time and sign arguments
are unchanged. Adjoining frozen coordinates preserves LS, the
degree and the boundedness assertion in every dimension $n>4$.
The polynomial list also gives an entire Taylor program with
its degree as a tail cutoff. The reduction from \cref{eq:rows}
and the upper bound in \cref{thm:upper} prove
the claims without the uniqueness requirement.
\end{proof}

\begin{proof}[Proof of the unique-equilibrium assertion]
The general polynomial family of \cref{prop:iso-rotations} has
zero as its only equilibrium. It realizes the same reduction from
\eqref{eq:rows} with the prescribed jet and bounded forward images.
The transfer to Taylor programs is unchanged.
\end{proof}

\section{Local and global attraction in four dimensions}\label{sec:four-las}

We now keep the origin stable on every input. We want a failure of
convergence at a positive distance from zero for each integer missing
from $W_e$. If the missing integers form a finite set, a sufficiently
small neighborhood should escape all these obstructions. An infinite
set should bring them arbitrarily close to zero.

\begin{theorem}\label{thm:four-las}
Fix $K>1$. There is a degree $d_0$ such that for every fixed $n\ge4$
and every fixed $d\ge d_0$, LAS and GAS of rational polynomial fields
of exact degree $d$ on $\R^n$ are respectively $\Sigma^0_3$-complete
and $\Pi^0_2$-complete. One computable family $F_e$ realizes both
reductions,
\begin{equation}\label{eq:four-missing}
 \LAS(F_e)\ \Longleftrightarrow\ W_e\text{ is cofinite},\qquad
 \GAS(F_e)\ \Longleftrightarrow\ W_e=\N .
\end{equation}
Zero is the unique equilibrium, $DF_e(0)=0$, and all forward
solutions exist and satisfy
\begin{equation}\label{eq:four-growth}
                   |\Phi_t(x)|\le K|x|\qquad(t\ge0).
\end{equation}
For any prescribed $k$, we can require the $k$-jet at zero to vanish,
allowing $d_0$ to depend on $k$. The same completeness statements
and promises hold for entire Taylor programs in each dimension $n\ge4$.
\end{theorem}

The construction uses the radius and three coordinates for the
direction. In these three coordinates a trajectory passes through a
sequence of boxes connected by tubes. Each box represents a state
of a finite graph. Two coordinates on a transverse section encode
the contents of two stacks. A passage through a tube carries out a
single operation on the stacks. At two of the boxes we compare the
stack contents, first to check the input $e$ and then to test the
radius. Each successful computation earns a fixed increase in the
logarithm of the radius to offset a continuous loss.

There are two obstacles. A small error in a stack operation can
change a letter arbitrarily far down the stack. Also, an arbitrary
initial point can enter a computation halfway through, with real
coordinates that encode no words at all. We address the first
obstacle by an exact transport equation in
\cref{sec:periods,sec:routing}. For the second we need the following
property of the graph and the estimates in \cref{sec:radius}.

\subsection{The discrete computation}

A stack is an infinite word over a finite alphabet, with its top
letter first. A \emph{transfer} removes a specified top letter from
one stack and pushes a specified, possibly different, letter onto
the other. It is enabled only if the letter read is present at the
top. An idle edge changes only the state. We require that whenever
a vertex has several outgoing edges, they read distinct letters
from the same stack. Whenever it has several incoming edges, they
write distinct letters on the same stack. The first condition
separates the exits of a box and the second separates the entrances.

A distinguished idle edge, called the success edge, returns to the
entry vertex. A \emph{complete epoch} runs from entry through the
next success. An execution may stop or continue forever without
completing its current epoch.

\begin{lemma}\label[lemma]{lem:interpreter}
There is a fixed finite graph of transfers and idle edges with the
preceding properties and two inspection vertices $A,B$, each with
a single idle entrance and exit. It has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every complete epoch validates integers $j,n\ge0$ and
$T=C(j,n)>j+n+10$, where $C$ is strictly increasing in $n$ for
each $j$. It visits $A$ and $B$ once each, in that order. At each
inspection the two stacks have a common prefix followed by letters
$1$ on the left and $2$ on the right. The common prefix has length
$j$ at $A$ and $j+T$ at $B$. The epoch itself writes both letters
and both prefixes, with possible intervening matched pushes and pops.
\item From any initial state and words, infinitely many successes
give, after the first success, fixed $j,n$ with $n\notin W_j$.
\item For each $n\notin W_j$ there is a bi-infinite execution of
complete epochs with these parameters and at most $C_0(T+1)^p$
edges per epoch, for fixed constants $C_0,p$.
\end{enumerate}
\end{lemma}

The proof is in \cref{app:interpreter}. The length $T$ is the padded
sum of compilation times in \eqref{eq:interpreter-time}. Its role is twofold.
It identifies $n$ once we know $j$, and it bounds the work
between successive inspections on the executions in part (iii).

\subsection{Two real coordinates and two inspections}

Choose positive rational $\delta,\eta,\lambda$ satisfying
\[
 \delta<1/100,\qquad \eta<\delta/1000,\qquad
 2\pi\lambda<\delta/100,\qquad
 e^{12\pi\lambda}\sqrt{(1+\delta)/(1-\delta)}<K .
\]
Number the letters by positive digits at most $b_*$. Choose an integer
$m$ so large that
\[
 R=(3+2\sqrt2)^m>1000,\qquad b_* /(R-1)<\eta/10 .
\]
Encode $d_1d_2\cdots$ by $\sum_{i\ge1}d_iR^{-i}$. Write $l,r_c$
for the two codes. A push of $d$ maps $z$ to $(z+d)/R$ and a pop
maps it to $Rz-d$. Thus a transfer is affine with diagonal linear
part $\operatorname{diag}(R,1/R)$ or its inverse.

At every vertex require both real coordinates to have absolute
value less than $\eta$. At a pop of $d$ require $|Rz-d|<\eta$.
All actual words pass with a strict margin. Conversely, every
finite or infinite forward itinerary of real pairs passing these
tests has a symbolic realization. On each stack match each pop to
the latest unmatched push if one exists. The operations inside
a matched pair cancel by induction. For a push of $d$ matched
to a pop of $d'$, the value $z$ before the push therefore satisfies
$|z|<\eta$ and $|z+d-d'|<\eta$, so $d=d'$. Use the unmatched
pops in order as the initial letters and fill any unread tail
arbitrarily.

In particular, at either inspection during a complete epoch, the
freshly written digits give
\begin{equation}\label{eq:display-scale}
  r_c-l=Q_i(1+\epsilon),\qquad
  Q_i=R^{-i-1},\qquad |\epsilon|\le2\eta ,
\end{equation}
where $i=j$ or $i=j+T$. Only the two values just before the
pushes of $1$ and $2$ contribute to the error. The first inspection
will require $Q_j$ to be close to $Q_e$. The second will require
$Q_{e+T}$ to be close to the squared radius. For this we need to
observe the difference $r_c-l$ with a small \emph{relative} error
even as $i$ tends to infinity.

\section{Exact stack operations from periods of algebraic curves}\label{sec:periods}

A transfer expands one stack code and contracts the other. The
letters read and written determine the two offsets. We realize these operations by
transporting a vector $X\in\R^2$ along closed paths. One path acts
linearly about a fixed center, with eigenvalues $3\pm2\sqrt2$.
Two other paths translate in the \emph{same} direction, by amounts
in the ratio $\sqrt2$. The match between this ratio and the eigenvalues
will let us translate along either eigenline separately.

We need the actions to remain exact when we deform the paths to
obtain rational equations in a three-dimensional chart. For this
reason we use a flat equation, meaning that transport depends only
on the homotopy class of the path with its endpoints fixed.

\subsection{A rational equation for two real variables}

Let $u,V\in\R$ with $\Delta=V^2+u^4>0$. Over each such pair take
one point $(r_i,Y_i)$ on each of the two curves
\begin{equation}\label{eq:curve}
  Y_i^2=1-4k_i V-4k_i^2u^4,\qquad
  k_i=r_i^4/c_i,\qquad c_1=1,\quad c_2=4 .
\end{equation}
These equations define a smooth manifold $\mathcal C$ of dimension
four. Indeed, at $Y_i=0$ we have $k_i>0$ and
$V+2k_i u^4=1/(4k_i)+k_i u^4>0$, so the derivative of the right
side in $r_i$ is nonzero.

Along paths in $\mathcal C$ we transport a column $X=(X_1,X_2)^\top$
by the affine equation
\begin{equation}\label{eq:transport}
                     dX=M X+B^{(1)}+B^{(2)} .
\end{equation}
Here $M$ depends on the two common parameters. Put
\[
  \alpha=\frac{V\,dV+2u^3\,du}{4\Delta},\qquad
  \beta=\frac{V\,du-u\,dV/2}{\Delta},\qquad
  M=\begin{pmatrix}-\alpha&\beta\\ u^2\beta/4&\alpha\end{pmatrix}.
\]
For $B^{(i)}$ suppress the subscript $i$ on $r,Y,k,c$. When $r\ne0$
define
\[
  Z=\frac{1+Y}{2k},\qquad F=Z-V,\qquad E=Z^2+u^4 .
\]
Then $F=kE$ by \eqref{eq:curve}, and $E>0$ since $E=0$ would give
$Z=u=V=0$. Use the column of one-forms
\begin{equation}\label{eq:period-forcing}
 B=\begin{pmatrix}
       r\bigl(dF/F-4\alpha\bigr)\\[2pt]
       r u^2\bigl((u\,dZ-2Z\,du)/E+\beta\bigr)
    \end{pmatrix}
\end{equation}
at the corresponding point. The two choices of $c$ give the same
equation for $r/c^{1/4}$ and $Y$. The factor $r$ in
\eqref{eq:period-forcing} accounts for the different periods.

\begin{lemma}\label[lemma]{lem:period-flat}
The forms in \eqref{eq:transport} extend regularly across $r_i=0$
with rational coefficients. Transport is flat and gives an affine
bijection of determinant one along each piecewise smooth path.
\end{lemma}

\begin{proof}
At $r=0$ there are two points on each curve. Near $Y=-1$ use
\[
        Z=\frac{2(V+ku^4)}{1-Y},\qquad
        r\,\frac{dF}{F}=4\,dr+r\,\frac{dE}{E}.
\]
Here $Z=V$ and $E=\Delta$ at $r=0$. Near $Y=1$ use
$T=1/Z=2k/(1+Y)$. Then
\[
 \begin{aligned}
  r\,\frac{dF}{F}
    &=-4\,dr+r\,\frac{dY}{1+Y}+r\,\frac{d(1-VT)}{1-VT},\\
  \frac{dZ}{E}&=-\frac{dT}{1+u^4T^2},\qquad
  \frac{Z}{E}=\frac{T}{1+u^4T^2}.
 \end{aligned}
\]
In particular $B$ pulls back to zero on either section
$r=0,\ Y=\pm1$. The local rational formulas can be combined on
any compact set they cover. For expressions $N_j/D_j$ of the
same form with polynomial numerators and denominators, use
$\sum_j D_jN_j/\sum_j D_j^2$.

We verify the two identities
\begin{equation}\label{eq:period-flat}
                     dM=M\wedge M,\qquad dB=M\wedge B,
\end{equation}
where products use matrix multiplication with wedge products of
entries. For $u\ne0$ set $t=V/u^2$ and
$S=\operatorname{diag}(u^{-1/2},u^{1/2})$ using a local complex
square root. Direct substitution gives
\begin{equation}\label{eq:period-gauge}
 M=dS\,S^{-1}+S N S^{-1},\qquad
 N=\frac{dt}{1+t^2}
       \begin{pmatrix}-t/4&-1/2\\-1/8&t/4\end{pmatrix}.
\end{equation}
Thus $X=S W$ takes the homogeneous equation to $dW=N W$.
Since $N$ depends on one variable only, $dN=N\wedge N=0$,
which proves the first identity.

For the second identity use coordinates $(u,V,Z)$ at $r\ne0$,
and denote coefficients of differentials by subscripts. Since
$r^4=cF/E$,
\[
 \frac{dr}{r}=\frac{dZ-dV}{4F}-\frac{Z\,dZ+2u^3\,du}{2E}.
\]
Differentiating \eqref{eq:period-forcing} and using
$\Delta/(FE)=1/F-(Z+V)/E$ gives
\[
 \partial_V B_Z-\partial_Z B_V
 =\frac r\Delta
   \begin{pmatrix}
     -V/(4F)-u^4/(2E)\\
     -u^3/(8F)+Vu^3/(4E)
   \end{pmatrix}
 =M_V B_Z .
\]
This verifies the $dV\wedge dZ$ coefficient since $M_Z=0$.
For the other two coefficients consider the scaling generated by
$H=u\partial_u+2V\partial_V+2Z\partial_Z$. We have $Hr=-r/2$,
$B(H)=0$, and $M(H)=\operatorname{diag}(-1/2,1/2)$.
The two entries of $B$ have weights $-1/2$ and $1/2$, respectively,
so the Lie derivative satisfies $\mathcal L_H B=M(H)B$.
Since $\mathcal L_H B=\iota_H dB+d(B(H))$, contraction of
$dB-M\wedge B$ with $H$ vanishes. For $u\ne0$ the vectors
$H,\partial_V,\partial_Z$ span the tangent space in these three
coordinates. Both identities in \eqref{eq:period-flat} now follow
everywhere by continuity.

For completeness, append a constant last coordinate to make
\eqref{eq:transport} linear, with matrix one-form $\mathcal A$.
By \eqref{eq:period-flat}, $d\mathcal A=\mathcal A\wedge\mathcal A$.
On a smooth homotopy with parameters $s,t$, solve
$\partial_t W=\mathcal A_t W$ from a fixed value at the common
start. The difference $\partial_s W-\mathcal A_s W$ satisfies
the same homogeneous equation in $t$ with zero initial value.
At the common endpoint $\mathcal A_s=0$, so $\partial_s W=0$
there. Subdivision gives the same conclusion for piecewise smooth
homotopies. The solution exists along every compact path of this
kind by linearity. Its linear part has determinant one since
$\operatorname{tr}M=0$.
\end{proof}

\subsection{The three closed paths}

Choose a reference point on \eqref{eq:curve} with $u=0,V=1$,
both $r_i$ small positive rationals, $r_2^2\ne2r_1^2$, and
$Y_i<0$. We use three loops based there, shown in \cref{fig:periods}.
\begin{enumerate}
\item For the dilation loop keep both $r_i$ fixed and take the
negative square roots in \eqref{eq:curve} along
\begin{equation}\label{eq:period-circle}
        u=\sin\theta,\qquad V=\cos\theta,\qquad
        0\le\theta\le2\pi .
\end{equation}
The radicands stay positive for all sufficiently small $r_i$.
\item For each $i=1,2$ keep $u=0,V=1$ and the other point fixed.
Move point $i$ twice around the oval $Y_i^2=1-4r_i^4/c_i$,
in the direction of increasing $r_i$ at $r_i=0,Y_i=-1$.
Doubling will give even numbers of crossings in the rational
approximation below.
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth, font=\small]
\definecolor{period}{HTML}{006B65}
\definecolor{accent}{HTML}{A45130}
\begin{scope}[shift={(1.35,1.28)}]
  \draw[gray!85,->] (-1.15,0)--(1.22,0) node[right] {$u$};
  \draw[gray!85,->] (0,-1.03)--(0,1.08) node[above] {$V$};
  \draw[very thick,navy,->] (0,.83) arc (90:-125:.83);
  \draw[very thick,navy] (-125:.83) arc (-125:-270:.83);
  \fill[navy] (0,.83) circle (1.6pt);
  \draw[accent,thick] (-.07,-.07)--(.07,.07) (-.07,.07)--(.07,-.07);
  \node at (0,-1.46) {Dilation loop};
\end{scope}
\begin{scope}[shift={(5.32,1.28)}]
  \draw[gray!85,->] (-1.68,0)--(1.79,0) node[right] {$r_i$};
  \draw[gray!85,->] (0,-1.05)--(0,1.08) node[above] {$Y_i$};
  \foreach \size/\col/\style in {1.31/accent/solid,0.9263/period/densely dashed} {
  \draw[thick,\col,\style] plot[domain=0:360,samples=241] ({\size*sqrt(abs(cos(\x)))*sign(cos(\x))},{.84*sin(\x)});
  \draw[thick,\col,->] (\size,-.028)--(\size,.115);
  }
  \node at (0,-1.46) {Two turns per oval};
\end{scope}
\begin{scope}[shift={(10,1.28)}]
  \draw[gray!85,->] (-1.47,0)--(1.65,0) node[right] {$l$};
  \draw[gray!85,->] (0,-1.03)--(0,1.09) node[above] {$r_c$};
  \draw[navy,very thick,->] (.24,0)--(1.34,0);
  \draw[navy,very thick,->] (0,.88)--(0,.18);
  \draw[accent,thick,->] (-1.2,-.6)--(-.31,-.6);
  \draw[period,thick,->] (-1.2,-.6)--(-1.2,.42);
  \node at (0,-1.46) {Actions on the codes};
\end{scope}
\end{tikzpicture}
\caption{The loop in the $(u,V)$-plane gives reciprocal dilations.
At $(0,1)$ the two ovals give parallel translations whose lengths
are in the ratio $\sqrt2$. Conjugating a translation by the
dilation and composing paths gives separate translations of the
two codes.}\label{fig:periods}
\end{figure}

\begin{lemma}\label[lemma]{lem:periods}
In affine coordinates $(l,r_c)$ on the response plane at the
reference point, the dilation loop acts by
$(l,r_c)\mapsto(\rho l,\rho^{-1}r_c)$, where $\rho=3+2\sqrt2$.
Finite compositions of the three loops and their reversals give
independent unit translations in both coordinates. There is a
constant $\kappa\ne0$ such that at every nearby point with $u=0$
we have
\begin{equation}\label{eq:period-inspection}
                X_2=\kappa V^{1/4}(r_c-l),
\end{equation}
where the codes are recovered by transport back to the reference
point inside a small coordinate ball.
\end{lemma}

\begin{proof}
First use the auxiliary point with $u=0,V=1$, $r_i=0$ and $Y_i=-1$
for both $i$. Along \eqref{eq:period-circle} keep $r_i=0,Y_i=-1$.
The forcing vanishes by the proof of \cref{lem:period-flat}.
Write $A_0$ for the resulting linear map after one turn.
Its determinant is one. The coefficient of $d\theta$ in $\beta$
is $(\cos^2\theta+\sin^2\theta/2)/\Delta>0$. The other off-diagonal
coefficient is its product with $u^2/4$. Removing the diagonal
terms by positive integrating factors gives a matrix equation
with nonnegative coefficients. The iterated integral series
starts with the identity and has strictly positive off-diagonal
integrals over a turn. Thus every entry of $A_0$ is positive.
Reflection $u\mapsto-u$ reverses the loop and conjugates $M$ by
$\operatorname{diag}(1,-1)$. Comparing the resulting matrix
with $A_0^{-1}$ shows that the diagonal entries of $A_0$ agree.

\paragraph{The trace.}
We compute the trace using the one-variable equation in
\eqref{eq:period-gauge}. At a simple pole of a matrix one-form
with residue $C$, the angular coefficient on a small circle tends
uniformly to $iC$ as the radius decreases to zero. The matrices
for different radii are conjugate by radial transport. Hence
the trace around the pole equals $\operatorname{tr}\exp(2\pi iC)$.
The residues of $N$ at $t=i,-i$ have zero trace and determinant,
so both are nilpotent. The residue at infinity, computed in the
coordinate $1/t$, is $\operatorname{diag}(1/4,-1/4)$.
Thus the trace around either finite pole is two, and around
both poles it is zero. Here we use simple circles, possibly
joined to the basepoint by a path and its inverse. All the
matrices have determinant one, so reversal preserves their trace.

Start \eqref{eq:period-circle} at $u=1,V=0$, which only conjugates
$A_0$. At each of the two crossings of $u=0$, replace the short
arc $|u|\le\epsilon$ by a semicircle $|u|=\epsilon$ in the complex
$u$ plane, keeping $V$ at the common endpoint value
$\pm\sqrt{1-\epsilon^2}$. Both deformations stay in $\Delta\ne0$
for small $\epsilon$, where the first identity of
\eqref{eq:period-flat} holds over $\C$ as well. Choose both
semicircles clockwise. Then $t=V/u^2$ describes a large
counterclockwise circle on each semicircle. The first circle
is reached from $t=0$ along the negative real ray, the second
along the positive real ray, and each time the return follows
the same ray. Since $u$ has now made one clockwise turn, the
matrix $S$ in \eqref{eq:period-gauge} returns to $-S$. Thus
$\operatorname{tr}A_0$ is the negative of the trace of the
product of the two circle matrices.

Split each circle into an upper and a lower semicircle, joining
the ends to zero along the real axis. The two resulting loops
each enclose one finite pole. Switching the initial ray interchanges
their order. Hence the circle matrices are $J=UW$ and
$WU=U^{-1}JU$, where $\operatorname{tr}U=\operatorname{tr}W=2$
and $\operatorname{tr}J=0$. By Cayley--Hamilton, $J^2=-I$ and
$U=2I-U^{-1}$. Since $\operatorname{tr}(JU^{-1})=2$, we get
\[
 \operatorname{tr}(JU^{-1}JU)
   =2\operatorname{tr}(JU^{-1}J)
         -\operatorname{tr}\bigl((JU^{-1})^2\bigr)=-4-2=-6 .
\]
It follows that
\begin{equation}\label{eq:period-matrix}
 A_0=\begin{pmatrix}3&b\\c_*&3\end{pmatrix},
 \qquad b,c_*>0,\qquad bc_*=8 .
\end{equation}
The eigenvalues are $\rho$ and $\rho^{-1}=3-2\sqrt2$.

\paragraph{The translations.}
At $u=0,V=1$ we have $M=0$ along either oval. Starting at the
auxiliary point, the first half of a turn goes from $Z=1$ to
infinity with $r>0$, and the return has $r<0$. By
\eqref{eq:period-forcing}, the doubled turn of the first point
translates by
\[
         p=\binom{p_1}{0},\qquad
         p_1=4\int_1^\infty (Z-1)^{-3/4}Z^{-1/2}\,dZ>0 .
\]
The exponent at $Z=1$ is $-3/4$ and the integrand is
$O(Z^{-5/4})$ at infinity. The second doubled turn translates by
$\sqrt2\,p$, since $c_2^{1/4}=\sqrt2$.

Return now to the chosen reference point. Transport from the
auxiliary point along the two short oval arcs at $u=0,V=1$
adds a vector $P$ with $P_2=0$. Varying the two fixed $r_i$
from zero to their reference values deforms the dilation loop
with the basepoint following these arcs. By flatness its action
at the reference point is $X\mapsto P+A_0(X-P)$. The two oval
translations are unchanged by this conjugation.

Decompose $p=p_++p_-$ along the two eigenlines of $A_0$, where
\[
               p_\pm=\frac{p_1}{2}\binom{1}{\pm c_*/(2\sqrt2)}.
\]
Run the dilation loop backwards, translate by $p$, and run
the dilation loop forwards. The result is translation by $A_0p$.
Combining this with integer multiples of the two oval translations
gives the two vectors
\[
   (A_0-3I)p+2\sqrt2\,p=4\sqrt2\,p_+,\qquad
   (3I-A_0)p+2\sqrt2\,p=4\sqrt2\,p_- .
\]
Thus each coordinate can be translated by one independently if we set
\begin{equation}\label{eq:period-code}
                    X=P+4\sqrt2\,(p_+l+p_-r_c).
\end{equation}
They give \eqref{eq:period-inspection} at the reference point
with $\kappa=-p_1c_*\ne0$. On any path in $u=0$, $V>0$, the
second row of \eqref{eq:transport} reduces to $dX_2=X_2\,dV/(4V)$.
For nearby points with $u=0$ the path back can be chosen in
this slice, using the local coordinates $(u,V,r_1,r_2)$.
Flatness gives the same result for every path inside the ball.
This proves \eqref{eq:period-inspection}.
\end{proof}

Taking the $m$th power of the dilation loop gives the factors
$R=\rho^m$ and $1/R$. For a transfer, first add the digit to be
pushed to the code that will contract. Apply the appropriate
dilation pair and subtract the digit to be popped from the
expanded code. This implements the transfer on every real pair
of codes. The constants in \eqref{eq:period-code} enter only
the choice of coordinates. For the inspection we can fix a
rational $c_0$ with $|c_0\kappa-1|<\delta/500$ and restrict the
reference neighborhood so that $|V^{1/4}-1|<\delta/500$.

\subsection{The crossings used in rational approximation}

To parametrize the two curves together we will use
\[
       L=2r_1^2Y_2+r_2^2Y_1,\qquad D=2r_1^2Y_2-r_2^2Y_1 .
\]
Eliminating $V$ from \eqref{eq:curve} gives
\begin{equation}\label{eq:split-product}
          LD=(4r_1^4-r_2^4)(1+r_1^4r_2^4u^4).
\end{equation}
We distinguish six types of crossings. Four are given by
$r_i=0$ with the two possible signs of $Y_i$ for each $i$.
The remaining two are given by $L=0$ with the two signs of
$r_2/r_1=\pm\sqrt2$.

The dilation loop meets none of these sets. On one turn of an
oval the moving $r_i$ vanishes once at each sign of $Y_i$.
For either prescribed ratio $r_2/r_1=\pm\sqrt2$, the moving
$r_i$ takes the required small nonzero value once on each branch.
At those points $|Y_1|=|Y_2|$ by \eqref{eq:curve}. The other
point stays on $Y_{3-i}<0$, so $L=0$ only on the positive
branch of the moving point. There $D\ne0$, and the crossing
is transverse by \eqref{eq:split-product} since $r_i$ is a
local coordinate. It is also a local coordinate at its zeros.
Consequently all six types are disjoint along the paths, and
each occurs an even number of times in every word formed from
the dilation loop, the doubled oval turns and their reversals.

\section{Realizing the graph in three coordinates}\label{sec:routing}

We now construct a polynomial field $G$ in a chart $U\in\R^3$.
Later we will multiply $G$ by a scalar that depends on $U$, the
input, and the physical radius. The paths of $G$ must already
implement the transfers of \cref{lem:interpreter} exactly.

The main difficulty in passing from smooth paths to rational
functions occurs at the six types of crossings in \cref{sec:periods}.
Direct polynomial approximation of the entries in \eqref{eq:curve}
would destroy the identities on which flatness depends. We first
show how to preserve them, including at the crossings.

\subsection{Rational approximation with prescribed crossings}

Consider a compact union of vertex boxes and connecting tubes,
with the same construction on a slightly larger open neighborhood.
On each box let a smooth map $F_0$ to $\mathcal C$ take the
reference value in \cref{lem:periods}. Along each tube let it
traverse the word implementing the given edge, depending only
on the longitudinal coordinate. Choose smooth parametrizations
constant near the ends, flat at joins and strictly advancing at
the six types of crossings. If an edge is idle, its word is empty.

\begin{lemma}\label[lemma]{lem:rational-paths}
On this compact set, $F_0$ can be approximated in $C^1$ by maps
to $\mathcal C$ whose components are rational functions over $\Q$
with denominators nowhere zero there. If $u$ vanishes near a
rational affine plane, we may require the approximating $u$ to
vanish on that plane.
\end{lemma}

\begin{proof}
Write $r_i,Y_i,u,V,L,D$ first for the smooth data. We call
the sections of the tubes corresponding to one type of crossing
the cuts of that type. The cuts for different types are disjoint.
By the parity proved in \cref{sec:periods}, each tube meets each
type an even number of times.

Choose a smooth real defining function $f_j$ per type, equal to
a common positive constant in the vertex boxes, vanishing simply
at its crossings and nowhere else. This can be done on each tube
separately by alternating signs, since the count is even. Retain
the convention also for an empty type. For a ratio type take
$h_j=\sqrt{2+f_j}$, making $|f_j|<1$ first. Use
$f_j=h_j^2-2$ for those types. Let $F_1,F_2,F_L$ be the respective
products of the two defining functions for $r_1=0$, $r_2=0$ and
$L=0$, respectively.
Each of $r_1/F_1,r_2/F_2,L/F_L$ is smooth and nonvanishing.
We give formulas using smooth free functions which can be
approximated independently by polynomials with rational coefficients.

For any selected set $S$ of types use the weights
\[
 W_j=\frac{\prod_{i\in S,\ i\ne j} f_i^2}
             {\sum_{k\in S}\prod_{i\in S,\ i\ne k} f_i^2}.
\]
Their denominators are strictly positive. Modulo $f_j^2$ the $j$th
weight is one and all the others vanish. Put $r_1=F_1 H$.
For the two ratio types $S$, with ratio signs $\sigma_j$, put
\[
 B_0=\sum_{j\in S}W_j\,\frac{\sigma_j h_j r_1 F_2}{F_2^2+f_j^2},
 \qquad r_2=F_2(B_0+F_L B).
\]
Indeed on $f_j=0$ the prescribed $r_2/F_2$ equals $B_0$.
Thus the required $B$ is smooth by division transverse to each
simple zero. These formulas impose $r_2^2-2r_1^2=0$ at each
ratio cut even after approximation.

Next take $S$ to contain the four zero-coordinate types. Put
$T_j=\pm r_2^2$ at a first-coordinate type according to its
prescribed $Y_1$ sign, and $T_j=\pm 2r_1^2$ at a second-coordinate
type according to its $Y_2$ sign. Define
\[
 J_0=\sum_{j\in S}W_j\,\frac{T_j F_L}{F_L^2+f_j^2},\qquad
 L=F_L(J_0+F_1^2F_2^2 J).
\]
For the desired data $L-T_j$ vanishes to second order at the
corresponding cut. This follows from the definition of $L$ and
$Y_i=\pm1+O(r_i^4)$ there. Hence $J$ is smooth as well.

Approximate $H,B,J$, the four ordinary $f_j$, the two $h_j$,
and $u$ in $C^1$ by rational polynomials. For the optional plane condition,
divide $u$ by a rational affine defining function of the plane,
extending by zero near it. Approximate the quotient and multiply
back by the defining function. Extend the smooth functions by cutoffs to a box.
On a cube the tensor Bernstein approximants converge with their
first derivatives, by the finite difference formulas for derivatives
and uniform continuity of the derivatives of the function. Round
the coefficients of each finite polynomial. The defining functions
stay separated and transverse, and the nonvanishing factors stay
nonzero.

Recover $D$ by \eqref{eq:split-product}, cancelling the two factors of $F_L$.
Then use
\[
 Y_1=(L-D)/(2r_2^2),\qquad Y_2=(L+D)/(4r_1^2).
\]
These formulas have only removable rational divisions on the
neighborhood. For detail, near a ratio cut $r_2-\sigma_j h_j r_1$
is divisible by $f_j$ in the rational formulas since the weights
have the stated congruences. Also $h_j^2-2=f_j$. At a first-coordinate
cut $L^2\equiv r_2^4$ modulo $f_j^2$, and $LD\equiv-r_2^4$ there,
so $L+D$ is divisible by $f_j^2$ since $L$ is a unit there.
At a second-coordinate cut $L^2\equiv4r_1^4\equiv LD$ modulo
$f_j^2$, giving the other cancellation. All congruences are identities
of rational expressions with denominators nonzero near the indicated
cuts. They do not require a real zero set to imply polynomial
divisibility. For example the factors $1-W_j$ and
$1-F_L^2/(F_L^2+f_j^2)$ visibly contain $f_j^2$.
The same identities hold for the smooth free data. With disjoint
factors in a product one can cancel locally one at a time.
If a rational function has several regular expressions $N_i/D_i$
covering a compact set, use $\sum_i N_iD_i/\sum_i D_i^2$ to
obtain a single regular expression. The local formulas after
cancellation depend smoothly on the free data with denominators
bounded away from zero on a finite cover. Hence the approximations
can be taken arbitrarily close in $C^1$.

Finally recover $V$ by adding the two equations
$4k_iV=1-Y_i^2-4k_i^2u^4$ and dividing by $4(k_1+k_2)>0$.
Identity \eqref{eq:split-product} implies consistency when both $r_i\ne0$, and
continuity covers the remaining points. We have obtained
an exact rational map to \eqref{eq:curve} on the neighborhood. All regular
formulas for \eqref{eq:transport} can be pulled back there.
\end{proof}

\subsection{The field in the chart}

\begin{lemma}\label[lemma]{lem:chart}
There are a bounded open set $N\subset\R^3$, a rational polynomial
field $G$, real polynomials $D_X,y$ over $\Q$ and a complex polynomial
$Q$ with rational real and imaginary parts with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each complete passage in $N$ follows an edge of the graph
with real codes satisfying the tests of \cref{sec:four-las}.
Every bi-infinite execution on words lifts to a trajectory in a
fixed compact subset of $N$, with a common upper bound on the
time per edge.
\item The middle sections of $A,B$ lie in the plane $y=0$.
At these sections during a complete epoch, $D_X$ measures the
scales in \eqref{eq:display-scale} with relative error less than
$\delta/40$.
\item $Q$ is nonzero on $\overline N$. In $N$ the path $Q(U)$
crosses the positive real ray once per success and nowhere else,
in the direction of increasing argument. Even outside $N$, $G$
crosses the preimage of this ray in the same direction.
Both $G$ and the polynomial extension of
$g_Q=\Im(dQ(G)/Q)$ vanish at $Q=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Boxes and tubes.}
Use disjoint boxes with longitudinal coordinate increasing from
the bottom to the top. Order the transverse axes as
$(r_c,l)\in(-\eta,\eta)^2$, with the right stack first. Choose
the forward longitudinal direction followed by these two axes
to give a positively oriented frame. For a transfer that reads
$d$ on the left and writes $d'$ on the right, take at the exit
the rectangle
\[
 |Rl-d|<\eta/2,\qquad |r_c|<\eta/2.
\]
At the next entrance take its affine image
$|l'|<\eta/2$, $|Rr_c'-d'|<\eta/2$. Exchange the two sides for
an opposite transfer. Use the square of half-width $\eta/2$
for an idle edge. These rectangles have strict margins for all
true data. Their closures at a common exit are disjoint by the
read condition, and at a common entrance by the write condition.
Work also on slightly larger rectangles with the same separations,
still strictly within the tests. This leaves room for approximation.

Connect each exit rectangle to its assigned entrance by a smooth
tube parametrized by an interval and the starting rectangle. The
identification at its far end is the specified affine map. Use
straight collars with constant transverse coordinates in the
respective boxes. Orient the boxes in the same way. The affine maps
have positive determinant, so each tube can be oriented consistently.
Here is a construction. Continue the disjoint ports a short distance
out of the boxes and taper their transverse sizes to small disks
containing the scaled rectangles. More precisely one can shrink
each rectangle by a positive scalar about its center, then continue
in an arbitrarily thin tube. Join the center ends by simple smooth
arcs in the complement of the boxes and collars. Finitely many
polygonal arcs can be kept disjoint by moving interior vertices
in three dimensions, and corners can be smoothed in disjoint balls.
This includes edges returning to their own box. Choose transverse
frames along each arc, matching the two prescribed end frames
by a path of matrices of positive determinant. Small enough
thickness gives embeddings by the local inverse function theorem
and compact separation off the diagonal of each arc. Expand back
to the prescribed affine image at the arrival collar. The same
construction works with slightly enlarged boxes and tubes.

Arrange the two inspection boxes with horizontal middle sections
at a common rational height, denoting height relative to it by
$y(U)$. Other passages may cross this plane. On each edge concentrate
the entire nonconstant part of the path on a short subinterval
in a ball away from the plane. This is possible by choosing the
arcs first with such an interval. Thus the desired $u$ vanishes
on a neighborhood of the plane throughout the network. Approximate
$u/y$ after smooth extension by zero there and multiply back by $y$.
This makes $u=0$ exactly on the plane after approximation, in
particular on both inspection sections.

Reserve a separate straight vertical portion of the idle success
tube. In local translated orthonormal coordinates $z_1,z_2,z_3$
with rational translation and standard coordinate axes, arrange upward motion along the third
axis. Use the polynomial
\[
 Q(U)=h_0^2-z_1^2-z_2^2+i z_3
\]
with rational $h_0>0$. Take the whole closed disk
$z_3=0$, $z_1^2+z_2^2\le h_0^2$ inside an enlarged straight tube, with the working rectangle
strictly inside this disk. The edge is idle, so we can enlarge its
square of half-width $\eta/2$ to one of half-width $4\eta/5$.
The latter contains the circumdisk of the former. The disk
meets no other working pieces. This can be arranged by putting
the straight portion in a separate ball and shrinking its
cross-section first. The active network, denoted by $N$, has
compact closure in the enlarged one and avoids $Q=0$. Use an
open network with the boxes and tubes overlapping only on matching
collars. On the working network the positive ray of $Q$ is crossed
just once per forward success edge.

\emph{Pulling back the transport equation.}

On the enlarged network define a smooth map $F_0$ to \eqref{eq:curve} as in \cref{lem:rational-paths}. Prescribe a smooth response $X^0$ as follows. In a
vertex box use the affine formula \eqref{eq:period-code} on the transverse
coordinates. Along a tube transport this response by \eqref{eq:transport} from
the starting rectangle. The longitudinal parametrization is
independent of the transverse coordinates. By the exact word action
this gives the specified affine response at the far end, so the
smooth formulas agree on collars. The two components of
\[
 dX^0-(F_0^*M)X^0-F_0^*(B^{(1)}+B^{(2)})
\]
annihilate the longitudinal direction and have invertible transverse
matrix. Indeed the transverse matrix is the initial code matrix
multiplied on the left by the linear transport. In the
order $(r_c,l)$, the columns of the initial matrix are
$4\sqrt2\,p_-$ and $4\sqrt2\,p_+$ by \eqref{eq:period-code}.
Its determinant is $4\sqrt2\,p_1^2c_*>0$. Linear transport has
determinant one by \cref{lem:period-flat}, so this sign is preserved
along each tube.

Use \cref{lem:rational-paths} to replace $F_0$ by a rational map $F$, including
the height condition, and approximate $X^0$ independently by a
pair $X$ of rational polynomials in $C^1$. Denote the rows of
\begin{equation}\label{eq:chart-forms}
 dX-(F^*M)X-F^*(B^{(1)}+B^{(2)})
\end{equation}
by $\omega_1,\omega_2$. Identify covectors and vectors using the
Euclidean chart coordinates. With the orientation above,
$\omega_1\times\omega_2$ points forward for sufficiently close
approximation. Clear its denominators by a
polynomial positive on the enlarged compact network, for example
a square of a common regular denominator. Multiply also by
$|Q|^4$. This defines the polynomial $G$ everywhere. On $N$ it
is nonzero, with strictly positive longitudinal component in
each piece. Before multiplication by $|Q|^4$ that component
is positive also on the whole closed success disk. These facts
hold by compactness and sufficiently close approximation. Set
\[
 g_Q(U)=\Im\big(dQ(G)/Q\big).
\]
This is polynomial by the factor $|Q|^4$ and vanishes at $Q=0$.

\emph{Recovering the exact codes.}

In a vertex box recover the actual code pair by transporting
$X(U)$ from $F(U)$ back to the reference point in a small
coordinate ball, then undoing the affine code formula. This is
well-defined by flatness. On a tube use a short connector from
$F(U)$ to the prescribed point $F_0(U)$ and transport backwards
over the prescribed prefix of the edge word. This gives the
codes at the starting port. The two definitions agree there,
and at the opposite collar the starting codes are related to
the arrival codes by exactly the assigned edge action.
Choose short connectors smoothly, for example by a metric on a
neighborhood of the compact images and sufficiently short geodesics.
They can be chosen inside the small reference ball on collars.
Homotopy invariance shows that the code functions are constant on
solutions of \eqref{eq:chart-forms} in their respective pieces. In fact the connectors
vary by a homotopy, and the path along $F_0$ on the tube just follows
or retraces the assigned interval. The argument also applies during
reversals.

These recovered coordinates are $C^1$ close to the prescribed
transverse coordinates by smooth dependence of linear transport
on endpoints in regular patches. For the long part of a tube,
a fixed smooth family of prefixes on a compact interval suffices.
Consequently each true pair has a unique point with those recovered
coordinates on each required transverse section, inside the working
piece and with a uniform margin. In rectangle coordinates the map
has the form $z\mapsto z+e(z)$ with $\|De\|<1/2$ and $\|e\|$
smaller than half the available interior margin. The contraction
$z\mapsto z_* - e(z)$ on a ball around a desired pair $z_*$
gives existence, and the derivative bound on the rectangle gives
uniqueness. The implicit function theorem joins these points along
the passage. On the collars they agree by the exact transition
formula. This proves existence for entire bi-infinite itineraries
without summing small errors. Their traversals take uniformly
bounded chart time per edge, by strict longitudinal speed on a
compact set. The bound holds on the closure of all these traversals.

Conversely every complete forward passage staying in $N$ must
use the prescribed ports, since on the collars and in the boxes
longitudinal motion is strictly forward. The real recovered codes
there pass the tests of \cref{sec:four-las} by the margins and closeness.
The intersection of a tube and a box may be taken as a collar
of the port, with the same forward coordinate in both. Thus
no jump to another tube is possible. The uniform local statements
apply also to arbitrary starts, after any initial partial passage.
In the inspection boxes the recovered codes are constant along each
passage. Since $u=0$ on the middle plane, the short connector
there can be taken within $u=0$ and \eqref{eq:period-inspection}
applies. For $D_X(U)=c_0 X_2(U)$, the quotient $D_X/Q_i$ is the
product of $c_0\kappa$, $V^{1/4}$ and $1+\epsilon$ in
\eqref{eq:display-scale}. Their deviations from one are bounded by
$\delta/500,\delta/500$ and $2\eta$, respectively. Hence
\begin{equation}\label{eq:observed-scale}
 |D_X/Q_i-1|<\delta/40
\end{equation}
at the appropriate crossing of every complete display from the graph,
including for arbitrary real codes passing the tests.
\end{proof}

For homogeneous LS we will need finite executions which need
not extend in either direction.

\begin{corollary}\label[corollary]{cor:finite-chart}
Let a finite transfer graph satisfy the entrance and exit rules
of \cref{sec:four-las}, with an idle success edge to entry and
a single inspection vertex $A$ with a private idle entrance and
exit. The construction of \cref{lem:chart} lifts every finite
execution on words, including one starting or ending in the
middle of the success edge. All lifts lie in a common compact
subset of $N$ with a uniform upper bound on chart time per edge.
Every complete fresh display at $A$ satisfies
\eqref{eq:observed-scale}.

Conversely, between two crossings of the success midsection,
a finite forward trajectory in $N$ reads a finite path with one
symbolic realization for the whole path.
\end{corollary}

\begin{proof}
The construction uses the two local rules to separate ports.
The path and its transport are prescribed separately on each
edge, and the plane constraint on $u$ works for a single box.
Keep the original $Q$ and its zero set outside $\overline N$.

For the inverse on each section, use working vertex boxes of
half-width $3\eta/4$ inside the test boxes of half-width $\eta$.
All true codes, including remainders after a pop, have absolute
value at most $\eta/10$. On the narrow side of a pop port the
margin is therefore at least $(\eta/2-\eta/10)/R$ in the starting
coordinate. Take the decoder error smaller than half the least
of the finitely many margins. The contraction in the proof of
\cref{lem:chart} uses only the prescribed pair on the section
in question. Its inverse points join on the collars, with no
condition on a preceding or following edge. In particular any
true pair can be prescribed at the initial success midsection.
The same margins give compact containment and the time bound.
The proof of \eqref{eq:observed-scale} uses only the pushes in
the display and their intervening matches.

For the converse, place transverse sections in the matching
collars. Positive longitudinal motion forces each intervening
passage to traverse a whole tube. Choose two separated interior
levels in each tube. The closed rectangles at these levels have
positive distance. Since there are finitely many tubes and $G$
is bounded on $\overline N$, a finite segment traverses only
finitely many of these pairs. Use the matching argument of
\cref{sec:four-las} on the entire resulting word. The initial and
final parts of the idle edge do not change either stack.
\end{proof}

\section{The radius and the two attraction tests}\label{sec:radius}

We complete the proof of \cref{thm:four-las}. The angular path
will follow the field $G$ of \cref{lem:chart}. Two scalar factors
in its velocity test the index and the radius. When a test fails,
the path may stall or reverse. We count only forward crossings
of the positive real ray by $Q$, since only these can sustain
the radius.

\subsection{Polynomial tests at arbitrarily small scales}

For $b>0$ define the three bounded functions
\[
 H_b=\frac{bD_X}{b^2+D_X^2},\qquad
 I_b=\frac{D_X^2}{b^2+D_X^2},\qquad
 J_b=\frac{y^2}{b^2+y^2}.
\]
Write $Z_b=(H_b,I_b,J_b)$. We recover $D_X/b$ as
$H_b/(1-I_b)$ when $I_b<1$. The last coordinate measures the
distance to the inspection plane on the same scale $b$.
For each $n\notin W_e$, fix a bi-infinite execution given by
\cref{lem:interpreter}(iii) with $j=e$ and lift it by \cref{lem:chart}.
We call these the selected trajectories. The trajectory associated
with $e,n$ has scale $q=Q_{e+T}$, where $T=C(e,n)$.

Let $a_e$ be a positive rational within relative error
$\delta/500$ of $Q_e$. It can be computed since $R$ is a fixed
real algebraic number. This is the only input-dependent constant.

\paragraph{Inspection at $A$.}
There is a fixed rational polynomial $S(U,Z)$ such that
$S_e(U)=S(U,Z_{a_e})$ satisfies the following.

\begin{itemize}
\item $S_e\ge1$ on the selected complete trajectories for input $e$.
\item $S_e\ge0$ implies $U\in N$. At the middle section of $A$ it
  also implies $1/2<D_X/a_e<2$.
\end{itemize}

For the approximation take the closure of all pairs $(U,Z_{a_e})$
along the selected trajectories over all $e$. Their chart coordinates
lie in a fixed compact subset of $N$ by \cref{lem:chart}.
At the middle section of $A$, \eqref{eq:observed-scale} gives
a uniform strict margin for the ratio test. This margin persists
in the closure. Indeed, approaching that section with $J_{a_e}\to0$
gives
$|y|=o(a_e)$. Uniform positive longitudinal speed on the compact
passages gives chart time $O(|y|)$ to or from the corresponding
middle crossing. Thus $D_X$ differs from its value there by
$o(a_e)$. Use a closed portion of the middle plane extending
past the working box in both transverse directions, meeting no
other part of the network. It can be taken inside the enlarged
inspection region. In the space of pairs $(U,Z)$ with
$Z=(H,I,J)$ in the fixed compact range closure, the forbidden
points are those outside $N$ in the first coordinate, together
with those on the extended section for which $J=0$ and
\[
                 I=1\quad\text{or}\quad
                 H/(1-I)\notin(1/2,2)\quad (I<1).
\]
This closed set misses the compact set on which $S$ must be positive.
We give the polynomial separation argument below.
By \eqref{eq:display-scale} and \eqref{eq:observed-scale}, a complete display with the indicated ratio at
$A$ forces $j=e$ since consecutive $Q_i$ differ by a factor $R$.

\paragraph{Inspection at $B$.}
Write $s$ for the squared physical radius. Choose a small open slab
in the private box of $B$ about its middle section. It may extend
past the sides of the working box. Its closure avoids the success
disk and all other working pieces. A second fixed polynomial
$\Psi(U,Z)$ can be chosen so that $\Psi_s(U)=\Psi(U,Z_s)$ has
the following properties.

\begin{itemize}
\item $\Psi_s\ge1$ everywhere outside the slab, for $s>0$.
\item At the middle section of $B$ within the working box, $\Psi_s\ge0$
  implies $D_X>0$ and $|s/D_X-1|<3\delta/4$.
\item On the selected trajectories with $q=Q_{e+T}$, $\Psi_s\ge1$
  whenever $|s/q-1|\le\delta/2$.
\end{itemize}

For the second condition make the polynomial strictly negative
on the compact forbidden part with $J_s=0$, using a slightly
extended middle section as at $A$. This includes both limit
ratios zero and infinity. For the third, the same argument with
$|y|=o(s)$ applies. In the protected range
$|s/q-1|\le\delta/2$, equation \eqref{eq:observed-scale} puts $s/D_X$ strictly inside
the required interval with a uniform margin at each middle
crossing. Thus the closure of the required positive pairs $(U,Z_s)$ is
disjoint from the forbidden set. In particular \eqref{eq:observed-scale} and the
second condition give, at a completed inspection of $B$ following
the test $j=e$ at $A$,
\begin{equation}\label{eq:inspection-radius}
 |s/Q_{e+T}-1|<\delta.
\end{equation}

\paragraph{Polynomial separation.}
For both tests use continuous functions with values at least
two on the positive sets and at most minus two on the negative
sets, for instance by distances, then approximate on a large box
and round coefficients. The $Z_b$ stay in a fixed compact cube.
To enforce the exterior sign everywhere add a term of the desired
sign $C(|U|^2/L^2)^b$. Choose $L$ sufficiently large to enclose
the bounded set requiring the opposite sign strictly inside the
ball. Approximate on a larger box containing the ball of radius
$2L$. A constant $C$ independent of large $b$ suffices for
$|U|\ge2L$ by the coefficient bound for the fixed approximant
and $2b$ larger than its degree. On the opposite compact set the
term tends uniformly to zero. This construction is independent
of $e$, including when its positive data are specified by a
noneffective compact closure.

\subsection{A polynomial field in physical coordinates}

The angular velocity in the chart will be a positive multiple of
$S_e\Psi_s G$ inside the unit ball. To clear the denominators in
$Z_{a_e}$ and $Z_s$, choose a sufficiently large fixed integer $J$
and set
\[
 \begin{aligned}
 D_0&=[(a_e^2+D_X^2)(a_e^2+y^2)(s^2+D_X^2)(s^2+y^2)]^J,\\
 P_e&=D_0 S_e\Psi_s G,\qquad b_e=D_0 S_e\Psi_s g_Q .
 \end{aligned}
\]
These are polynomial with rational coefficients in $(U,s)$, of
$s$-degree at most $4J$ by growth for fixed $U$. The $s^{4J}$
coefficient of $P_e$ is nonzero. Indeed the limiting factor
$\Psi(U,0)$ is at least one outside the slab, $S_e$ is strictly
negative for large $|U|$, and $G$ is not identically zero.
The coefficients are bounded uniformly in $e$, since after
clearing they are polynomial in the bounded $a_e$.

On the unit sphere write $v=(z,w)\in\R^3\times\R$,
and use $U=z/w$ on either hemisphere. Choose a fixed odd integer
$\ell$ exceeding both $\deg_U P_e$ and $1+\deg_U b_e$ uniformly.
Put
\[
 \mathcal T=(I-vv^\top)(w^\ell P_e(z/w,s),0),\qquad
 \mathcal B=w^{\ell-1}b_e(z/w,s).
\]
Both are polynomial in $v,s$ and vanish at $w=0$.
For $x\in\R^4$ let $r=|x|$, $s=r^2$, $v=x/r$ off zero.
Choose any odd $d\ge\ell+2$ and a fixed sufficiently large integer
$k>8J+1$. Use either $\chi=1$ or
$\chi=1+x_1^{2k+1-8J}/100$. The field is
\begin{equation}\label{eq:four-field}
 \dot x=r^d\{\chi\mathcal T+
                 v[\lambda\mathcal B-\gamma(s^{k-4J}+s^k)]\}.
\end{equation}
Choose a fixed rational $\gamma\ge1$ with
$|\lambda\mathcal B|\le(\gamma/2)\max(1,s^{4J})$ on the sphere.
It can be fixed before $k$. Each unscaled spherical monomial in
the braces, apart from $\chi$, has odd degree $i\le\ell+2$ in
$v$. Multiplication by $r^d$ thus clears the radial denominator
with an even nonnegative power. The two fields extend by zero as
rational polynomial fields of exact degrees $d+2k$ and $d+2k+1$.
For the first, radial damping supplies the top degree. For the
second, the tangent term before multiplication by $\chi$ has degree
$d+8J$. Its top coefficient cannot vanish under the projection
since the unprojected vector has last coordinate zero and is
nonzero somewhere off the equator. This proves the degree claims.

In time $d\tau=r^{d-1}dt$ the chart equations are
\[
 U'=\chi M_0 S_e\Psi_s G,\qquad
 (\log r)'=\lambda M_0 S_e\Psi_s g_Q-\gamma(s^{k-4J}+s^k),
 \qquad M_0=w^{\ell-1}D_0>0 .
\]
For $s\ge1$ the radial rate is strictly negative and forces
entry into the unit ball. Every orbit exists forward. The
equator is invariant with strict decay off zero. On $S_e=0$
or $Q=0$ the chart point stays fixed and the radius decreases.
All three sets are invariant because the angular velocity
vanishes there and the field is smooth. Away from them, in
the unit ball $\chi>0$, so vanishing angular velocity forces
the angular contribution to the radial rate to vanish as well.
There is no nonzero equilibrium.

In the unit ball take a continuous lift of the argument wherever
$Q\ne0$ off the equator. We obtain
\begin{equation}\label{eq:angular-loss}
 (\log r)'=\lambda(\arg Q)'-E,\qquad
 \tfrac{\gamma}{2}s^{k-4J}\le E\le3\gamma s^{k-4J}.
\end{equation}
Indeed $E=\gamma(s^{k-4J}+s^k)+(\chi-1)\lambda\mathcal B$,
and $|\chi-1|\le s^{k-4J+1/2}/100$. This accounts for the even
degree choice too.

\subsection{Controlling every initial point}

\begin{lemma}\label[lemma]{lem:radius-control}
Every forward solution of \eqref{eq:four-field} satisfies
\eqref{eq:four-growth}. If some solution fails to converge to zero,
there is an $n\notin W_e$ for which this solution visits the range
\eqref{eq:inspection-radius} with $T=C(e,n)$ infinitely often.
\end{lemma}

\begin{proof}
Analyze crossings only after entry into the unit ball. Before
that time the radius strictly decreases, even if the multiplier
$\chi$ reverses the chart velocity.

A trajectory with $S_e<0$ cannot cross the positive ray of $Q$
positively since $\Psi_s\ge1$ there and $G$ points upwards on
its whole open disk. The boundary $Q=0$ is invariant. A trajectory
with $S_e>0$ remains inside $N$. It crosses this ray only on the
distinguished success edge and only positively. Outside the
inspection slab the chart path follows $G$ forward. Inside it the
path can reverse or stall. It cannot traverse the entrance collar
backwards since $\Psi_s\ge1$ there. A complete passage hits the
middle section from below with nonnegative normal derivative,
so $\Psi_s\ge0$ at that hit. No reversal changes the recovered
codes. Consequently, after an initial partial success passage,
every further positive crossing requires an entire epoch, including
both tests. The cut lies inside the idle success tube. At the cut
we may already count the last edge symbolically, since it reads no
letter and leaves both codes fixed. A stall or unfinished epoch cannot earn
further turns. Crossings on compact time intervals are isolated
and finite by transversality and the invariant exceptional sets.

On an interval with at most $m_0$ positive crossings,
\eqref{eq:angular-loss} bounds
the increase of $\log r$ by $2\pi\lambda(m_0+1)$, using argument
in $(0,2\pi)$ between crossings. Mark the hit satisfying \eqref{eq:inspection-radius}
in every complete epoch between consecutive positive crossings.
Consecutive marks have at most one intervening crossing. Their
selected scales cannot increase, since that would require an
increase of $\log r$ at least
\[
 \tfrac12\log(R(1-\delta)/(1+\delta))>4\pi\lambda .
\]
From the start to the first mark and from the last to the end
of any finite segment there are at most two crossings on each
side. If there are no marks the segment has at most one crossing,
apart from endpoints, which can be handled by limits.
The first and last marked radii differ upwards by at most the
factor $\sqrt{(1+\delta)/(1-\delta)}$. Thus on every forward
segment, including an initial part outside the ball,
\[
 r(t)\le e^{12\pi\lambda}
                \sqrt{(1+\delta)/(1-\delta)}\,r(0)\le K r(0).
\]

If an orbit fails to converge to zero then $\inf r>0$ by applying
this estimate from every later time. Hence $\tau\to\infty$, and
the loss in \eqref{eq:angular-loss} has divergent integral. There must be infinitely
many positive crossings. The scales at their marks are bounded
below and eventually constant. The tests give $j=e$ and one
fixed $T=C(e,n)$ on that tail. By the symbolic realization and
\cref{lem:interpreter}(ii), $n\notin W_e$.
\end{proof}

Thus GAS holds if $W_e=\N$. If $W_e$ is cofinite, the finite
set of possible final scales is bounded away from zero whenever
it is nonempty. The norm estimate excludes all of them from
sufficiently small starts. This proves LAS in that case.

\subsection{An orbit for each missing integer}

\begin{lemma}\label[lemma]{lem:radius-orbit}
One choice of $k$ in \eqref{eq:four-field} works for all $e,n$ as
follows. For each $n\notin W_e$ there is a solution starting at
squared radius $q=Q_{e+C(e,n)}$ whose radius stays bounded away
from zero.
\end{lemma}

\begin{proof}
Fix $n\notin W_e$ and the corresponding bi-infinite execution,
$T=C(e,n)$ and $q=Q_{e+T}$. Use its lifted chart trajectory
on the positive hemisphere. On this trajectory $S_e\ge1$.
The physical path reparametrizes this same chart orbit even
during reversals, by solving for its chart time with derivative
$\chi M_0 S_e\Psi_s$. Start off the cut at $s=q$. Between positive
crossings put
\[
 b_r=\log r-\lambda\arg Q,\qquad 0<\arg Q<2\pi,\qquad
 b_{\min}=\tfrac12\log q-\delta/8 .
\]
This quantity decreases at rate $E$ and jumps up by $2\pi\lambda$
at each crossing. Initially it exceeds $b_{\min}+2\pi\lambda$.
Throughout the interval $b_{\min}\le b_r\le b_{\min}+2\pi\lambda$
we have $|s/q-1|<\delta/2$, by the choice of $\lambda$ and
$\delta$. Thus $\Psi_s\ge1$ there, and in this interval the
motion follows the computation strictly forward.

There is a constant $c>0$ with $M_0\ge c q^{8J}$ in this range
on the selected chart orbits. Indeed $|w|$ is bounded below
there, $a_e\ge q/2$, $s\ge q/2$ and the four denominator
factors have the indicated lower bounds. In chart time the
duration to the next crossing is at most $C_1(T+1)^p$, by
the finite passage bounds and \cref{lem:interpreter}(iii).
For a point partway through the success edge one may count
pieces of two adjacent epochs.
It follows that the loss in $b_r$ before this crossing, or
on any initial portion still in the interval, is at most
\[
 C_2(T+1)^p (2q)^{k-4J} q^{-8J}.
\]
All constants are independent of $k,e,n$. Since $q\le R^{-T-1}$
and $2/R<1$, the bound tends uniformly to zero as $k$ increases.
Choose $k$ to make it less than $\pi\lambda$. This last choice
does not change the chart field or the preceding constants.

A downward traversal of the interval is now impossible
(\cref{fig:barrier}). Starting
at the upper endpoint the next forward crossing occurs before
half the width can be lost, and its jump restores at least the
upper endpoint. Remaining in the interval indefinitely without
a crossing is impossible by the positive speed bound for the
fixed $q$. Hence $r\ge\exp(b_{\min})$ throughout.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
  \fill[teal!9] (0,.28) rectangle (9.3,1.68);
  \draw[gray,->] (0,0)--(9.65,0) node[right] {$\tau$};
  \draw[gray,->] (0,0)--(0,3.12) node[above] {$b_r$};
  \draw[teal] (0,.28) node[left] {$b_{\min}$} -- (9.3,.28);
  \draw[teal] (0,1.68) node[left] {$b_{\min}+2\pi\lambda$} -- (9.3,1.68);
  \draw[densely dashed,gray] (0,.98)--(9.3,.98);
  \draw[very thick,navy] (.08,2.47) to[out=-10,in=158] (2.52,1.68)
    to[out=-22,in=174] (4.63,1.18);
  \draw[very thick,navy,->] (4.63,1.18)--(4.63,2.58)
     node[midway,right] {$2\pi\lambda$};
  \draw[very thick,navy] (4.63,2.58) to[out=-3,in=157] (7.71,1.68)
    to[out=-23,in=168] (9.1,1.33);
  \draw[navy,densely dashed] (2.52,1.68)--(2.52,0);
  \draw[navy,densely dashed] (4.63,1.18)--(4.63,0);
  \node[below] at (2.52,0) {entry};
  \node[below] at (4.63,0) {success};
  \node[teal] at (7.1,.62) {protected interval};
\end{tikzpicture}
\caption{A missing integer prevents decay to zero. Once $b_r$
enters the shaded interval from above, the loss before the next
success is less than half its width. The jump comes from the
choice of argument. The physical radius is continuous.}
\label{fig:barrier}
\end{figure}

\begin{proof}[Proof of \cref{thm:four-las}]
By \cref{lem:radius-orbit} a single missing integer disproves GAS.
Infinitely many missing integers give starts with $q\to0$,
disproving LAS. Together with \cref{lem:radius-control} this
proves \eqref{eq:four-missing}.

All approximation choices concern one fixed finite graph and
compact sets fixed before $e$. Only the rational $a_e$ varies
with the input for any one choice of degree.
Although the argument supplies no practical numerical degree
threshold, existence of the fixed rational polynomials suffices
for a computable many-one reduction by hardwiring their finite
lists. Varying $d$ in \eqref{eq:four-field} gives every sufficiently large exact
degree.
Increasing the odd exponent $d$ also makes any prescribed jet
at zero vanish. For higher dimensions append independent equations
$\dot y=-y^{2a+1}$ with $2a+1$ above the jet order and below the
degree of the field. These preserve both equivalences, uniqueness
of the equilibrium and \eqref{eq:four-growth}. Finally polynomial
lists convert uniformly to entire Taylor programs. The upper bounds
are those of \cref{thm:upper}.
\end{proof}

\subsection{Homogeneous fields in four or more dimensions}\label{sec:hom-four}

The test at $B$ in \cref{thm:four-las} compares a displayed
quantity with the physical radius. Homogeneity precludes this
dependence of the angular path on the radius. We retain the
inspection at $A$ and use the radius only to record angular gain.

\begin{theorem}\label{thm:hom-four}
There is a $d_0$ such that for every fixed $n\ge4$ and every
fixed $d\ge d_0$ the following hold for rational homogeneous
polynomial fields of exact degree $d$ on $\R^n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item LS is $\Sigma^0_2$-complete. The lower bound holds for a
family in which zero is a nonisolated equilibrium and each
nonzero solution exists for all real times and stays in a
compact annulus depending on the solution.
\item For odd $d$, LAS and GAS are $\Sigma^0_1$-complete. The lower
bound holds for a family with a unique equilibrium and with a
solution escaping to infinity in finite forward time on every
negative instance.
\end{enumerate}
\end{theorem}

The two reductions use different graphs. For LS we count the
steps of a finite countdown. For attraction we use the infinite
executions of \cref{lem:interpreter}. The upper bounds and the
even-degree obstruction to attraction are in \cref{thm:upper}.

\begin{proof}
\emph{Recording the argument.}
We first give the common construction in $\R^4$. For attraction
take $G,Q,g_Q,S_e$ as above. For LS we will specify a second
choice below. In both cases write $g=\Im(dQ(G)/Q)$ off $Q=0$,
with $G=g=0$ on that set. The factor $S_e=S(U,Z_{a_e})$ tests
the input at $A$. Fix an integer $J\ge1$ at least the degree of
$S$ in the three feature variables and put
\[
 D_e=[(a_e^2+D_X^2)(a_e^2+y^2)]^J,\qquad L_e=D_e S_e .
\]
Then $L_e$ is a rational polynomial of uniformly bounded degree.
Choose an odd $\ell$ greater than both $\deg(L_eG)$ and
$1+\deg(L_eg)$ for every $e$. For any odd $d\ge\ell+2$ set
\begin{equation}\label{eq:hom-four}
 F_e(x)=r^d\left\{(I-vv^\top)(w^\ell L_e G,0)
             +v\big(w^{\ell-1} L_e g-\gamma_e\big)\right\},
 \qquad v=x/r=(z,w).
\end{equation}
Here $r=|x|$, the chart quantities are evaluated at $U=z/w$,
and $\gamma_e\ge0$ is rational. The powers of $w$ clear the
chart denominators and both chart terms vanish at $w=0$.
The degrees in $v$ belong to $\{1,\ell,\ell+2\}$. Each monomial
of degree $i$ becomes the corresponding monomial in $x$ times
$(x\cdot x)^{(d-i)/2}$. This gives a rational homogeneous polynomial
field, nonzero for both choices below.

In time $d\tau=r^{d-1}dt$ the direction follows a smooth field
on the compact sphere. Off the equator the projection term
cancels in the quotient derivative, giving
\begin{equation}\label{eq:hom-chart}
 U'=w^{\ell-1}L_eG,\qquad
 (\log r)'=w^{\ell-1}L_e g-\gamma_e .
\end{equation}
The equator, $L_e=0$ and $Q=0$ consist of stationary directions.
At every stationary direction the radial rate in \eqref{eq:hom-chart}
is $-\gamma_e$, since any other such direction has $G=0$.
By uniqueness a nonstationary path avoids these sets at finite
angular times. Its logarithmic gain over any segment is
\begin{equation}\label{eq:hom-gain}
             \Delta\log r=\Delta\arg Q-\gamma_e\Delta\tau
\end{equation}
for a continuous lift of the argument. Call a crossing of the
positive real ray a hit. Hits are transverse and finite on compact
time intervals. An accumulation would give a nontransverse hit or
a point with $Q=0$. Between hits we can use the branch $(0,2\pi)$.

\medskip
\emph{A disk inside the success tube.}
For part \textup{(i)} take the graph of \cref{lem:countdown} and
apply \cref{cor:finite-chart}. Denote its original polynomials
by $G,Q$. We need every hit, even on arbitrary real data, to
occur inside the working network. To this end retain the original
factor $|Q|^4$ in $G$ and use a smaller disk for counting.

In the reserved straight portion of the success tube take a
scalar transverse scale $\sigma>0$. The working square has
half-width $\sigma\eta/2$. Take the inverse error less than
$\eta/20$ in each normalized coordinate. True crossings have
distance at most $3\sqrt2\,\sigma\eta/20<\sigma\eta/4$ from the
axis. In the translated coordinates of \cref{lem:chart} choose
a rational $h$ with $\sigma\eta/4<h<\sigma\eta/3$ and set
\[
 \begin{aligned}
 Q_*&=h^2-z_1^2-z_2^2+\mathrm i z_3,
 &K_*&=\{z_3=0,\ z_1^2+z_2^2\le h^2\},\\
 G_*&=|Q_*|^4G,
 &g_*&=|Q_*|^2\Im\big(\overline{Q_*}\,dQ_*(G)\big).
 \end{aligned}
\]
The closed disk $K_*$ lies in $N$. Its relative interior is
the preimage of the positive ray under $Q_*$. Off its rim $G_*$
is a positive multiple of $G$ and $g_*=\Im(dQ_*(G_*)/Q_*)$.
On the rim both vanish. True lifts stay uniformly away from the
rim by the transverse margin and the separation of the reserved
portion from the other pieces.

For each $e$ select the true chains of valid countdown epochs with
$j=e$, cut at the initial and terminal success midsections.
Construct $S$ as for inspection $A$ above, using these segments
and adding $K_*\times\overline{\mathcal Z}$ to the positive data,
where $\overline{\mathcal Z}$ is the compact closure of the range
of $Z_b$, $b>0$. The disk misses the extended inspection section.
All segment endpoints lie on the disk. Thus a point of a
selected segment approaching the section with $J_{a_e}\to0$
has a crossing on that segment within chart time $O(|y|)$
for $G$. Indeed $dy(G)$ is bounded below by a positive constant
on the compact inspection collar. Since $|y|=o(a_e)$ and
$dD_X(G)$ is bounded there, the change in $D_X$ is $o(a_e)$.
At the crossing,
\[
 \frac{1-\delta/40}{1+\delta/500}
 \ \le\ \frac{D_X}{a_e}\ \le\
 \frac{1+\delta/40}{1-\delta/500}.
\]
This interval lies strictly inside $(1/2,2)$. Hence the closed
positive and forbidden data remain disjoint. Polynomial separation
with the same exterior correction gives $S_e\ge1$ on the selected
segments and the entire disk. As before, $S_e\ge0$ implies
$U\in N$ and forces $1/2<D_X/a_e<2$ at inspection $A$.

\medskip
\emph{Counting on arbitrary segments.}
Use $G_*,Q_*,g_*$ in \eqref{eq:hom-four} with $\gamma_e=0$.
The field is nonzero at a direction over the open disk by
transversality. The equator consists of equilibria. A segment
containing a hit has $S_e>0$ throughout by uniqueness, so it
stays in $N$ and follows $G$ in the forward direction.

Suppose a finite segment has $m\ge2$ hits. Cut at the first and
last. Discard the initial idle suffix up to entry and complete
the last idle edge symbolically. Its source already certifies
the successful update and the edge changes no letters. We have
at least $m-1$ complete epochs, since an intervening success can
miss the smaller disk. By \cref{cor:finite-chart} they have one
symbolic realization. Each inspection forces $j=e$ by
\eqref{eq:observed-scale} and the separation of the $Q_i$.
By \cref{lem:countdown} there is a common $n$ with
\[
                         m-1\le n,\qquad n-1\in W_e .
\]
If $W_e$ is finite this bounds $m$ uniformly, with $m\le1$ for
the empty set. Even for infinite $W_e$ there is a bound on each
individual orbit. Fix any two hits on it and one complete epoch
between them. The transfer labels of that epoch determine $n$
on every longer finite segment containing it. Enlarging the
segment in either time direction therefore gives at most $n+1$
hits in total.

By \eqref{eq:hom-gain}, $|\Delta\log r|\le2\pi(m+1)$ on a segment
with $m$ hits. The individual bound keeps the radius between two
positive constants for all angular times, so physical time extends
to both infinities. The uniform bound for finite $W_e$ gives LS.
Conversely, for $n-1\in W_e$ choose a witnessing stage $t$ and
start at the preceding success midpoint with $c=n$. The finite
lift of \cref{lem:countdown}\textup{(ii)} has exactly $n+1$ hits,
all strictly inside the disk. It takes finite angular time since
the multiplier of $G$ is positive on the compact lift. In the
northern hemisphere the gain is $2\pi n$. An initial radius
$\exp(-2\pi n)$ gives final radius one. Thus an infinite $W_e$
disproves LS.

For even degree use $x_4 F_e(x)$, of exact degree $d+1$ in the
same four variables. Its angular velocity and logarithmic radial
rate are both multiplied by $w$ in its own angular time.
The equator is fixed. Each finite segment off it traces an old
segment, in reverse order in the south. The two-sided bounds
therefore persist. Each northern witness persists as well, since
$w$ has a positive minimum on that finite segment. This proves
part \textup{(i)} in dimension four by \eqref{eq:indices}.

\medskip
\emph{Attraction at odd degrees.}
For part \textup{(ii)} return to the original graph of
\cref{lem:interpreter}, the original disk and the first test $S_e$.
Given a halting instance, compute an index $e$ for a program which
on every input waits for that instance to halt and then returns.
Thus $W_e=\N$ if it halts and $W_e=\varnothing$ otherwise.

Take a fixed integer $M\ge1$ bounding both $|U|$ and the $G$-time
per edge, including the adjacent box passages, on the selected
trajectories of \cref{lem:chart}. There
$w^{\ell-1}L_e\ge(1+M^2)^{-(\ell-1)/2}a_e^{4J}$.
Using integer upper bounds $C_0,p$ in \cref{lem:interpreter},
put
\[
 T_e=M\big[C_0(C(e,0)+1)^p+2\big]
          (1+M^2)^{(\ell-1)/2}a_e^{-4J},\qquad
 \gamma_e=\frac1{1+T_e}.
\]
If $0\notin W_e$, the angular time between successive hits on
the selected path for $0$ is at most $T_e$. The extra two edges
allow for the endpoint pieces. Both $T_e$ and $\gamma_e$ are
rational and computable on every input. Indeed, the compiler
in \eqref{eq:interpreter-time} always halts. Computing $C(e,0)$
requires only the time to produce the machine table. Since $\gamma_e>0$, all
stationary directions contract. Zero is the only equilibrium.

Suppose the instance halts. On $S_e<0$ all hits are downward
by the orientation on the whole disk in \cref{lem:chart}.
On $S_e>0$ infinitely many forward hits would give infinitely
many successes in $N$. After any initial partial passage the
matching rule of \cref{sec:four-las} gives one symbolic execution
of the whole forward itinerary. Each complete inspection at $A$
forces $j=e$, contradicting \cref{lem:interpreter}\textup{(ii)}
since $W_e=\N$. Each direction therefore has only finitely many
upward hits in forward time. Its argument increase is bounded
above, so its logarithmic gain $B(v,\tau)$ from direction $v$
tends to $-\infty$ by \eqref{eq:hom-gain}. The same conclusion
holds at stationary directions.

For each $v$ choose a positive angular time giving strictly
negative gain. By continuity and compactness, finitely many such
times suffice with a common negative upper bound $-\epsilon<0$.
At the end of each step choose the next time for the new direction.
The step lengths are bounded above and away from zero, and the
gain during a step is uniformly bounded by compactness. Additivity
gives $B(v,\tau)\le C-c\tau$ for some $C,c>0$. Thus the physical
time
\[
             r(0)^{1-d}\int_0^\tau
                        \exp\big((1-d)B(v,s)\big)\,ds
\]
tends to infinity. The radius tends to zero and its amplification
is uniformly bounded, proving GAS.

If the instance never halts, follow the selected execution for
$0\notin W_e$ from a hit in the northern hemisphere. Between
successive hits the gain is at least $2\pi-\gamma_e T_e>2\pi-1$.
During each such interval the gain from its start stays above
$-1$, since the argument stays on the branch beginning at that
hit. The hit times tend to infinity in angular time because the
radial rate is bounded on the sphere. The radius tends to infinity
and from initial radius one the total physical time is at most
\[
              T_e\exp(d-1)\sum_{k\ge0}
                 \exp\big(-(d-1)(2\pi-1)k\big)<\infty .
\]
Scaling disproves LS and hence both attraction properties.

All graph and approximation choices are fixed before the input.
Their finite rational coefficients and the integer bounds above
can be built into the reductions. Take a common degree threshold
large enough for both graphs and for the even-degree step.
For dimensions above four append stationary coordinates in
part \textup{(i)} and independent equations $\dot y=-y^d$ in
part \textup{(ii)}. These products preserve the stated equivalences
and the respective orbit properties.
\end{proof}

\subsection{Homogeneous fields with an isolated equilibrium}

In the countdown construction the equator consists of equilibria.
What happens if we require zero to be isolated? At high odd degrees
we can remove every other equilibrium and still allow arbitrarily
large amplification.

\begin{theorem}\label{thm:iso-hom}
For a homogeneous polynomial field of positive even degree on
$\R^n$, $n\ge2$, an isolated equilibrium at zero is unstable.
There is a $d_0$ such that for every fixed $n\ge4$ and every fixed
odd $d\ge d_0$, LS at an isolated zero of a rational homogeneous
polynomial field of degree $d$ is $\Sigma^0_2$-complete.
On every input to the odd-degree reduction, all solutions exist
and are bounded in forward time. Solutions from Lebesgue almost
every initial point tend to zero.
\end{theorem}

\begin{proof}
By homogeneity an isolated zero is the only zero. For even $d$
the map $f(u)=F(u)/|F(u)|$ on the unit sphere is even. Its
topological degree is even, since the preimages of a regular
value occur in antipodal pairs and degree modulo two counts
these preimages modulo two. If $f$ had no fixed point, then
\[
              (u,t)\longmapsto
              \frac{(1-t)f(u)-tu}{|(1-t)f(u)-tu|},
              \qquad 0\le t\le1,
\]
would give a homotopy to the antipodal map, whose degree is
$(-1)^n$. Hence $F(u)=\lambda u$ for some unit $u$ and
$\lambda>0$. Along its positive ray $\dot R=\lambda R^d$,
which disproves LS.

At odd degrees use the homogeneous family of
\cref{prop:iso-rotations}. It reduces finiteness in
\eqref{eq:indices} to LS. The upper bound follows from
\cref{thm:upper}.
\end{proof}

The two LS families have different orbit properties. In
\cref{thm:hom-four}\textup{(i)} each nonzero orbit stays away
from zero. In \cref{thm:iso-hom} almost every orbit converges to
zero, yet some periodic orbits occur arbitrarily close to it.

\section{Low degrees and homogeneity in Lyapunov stability}\label{sec:poly-ls}

The proof of \cref{thm:four-ls} uses a high degree to perform a
sequence of tests in four coordinates. We now allow more coordinates
and work down to degree two. This also lets us impose homogeneity
and use the ordinary Diophantine representation theorem, with no
restriction on the number of witnesses.

In both reductions, ratios of rotation frequencies represent integers. A scalar equation converts the
first two integers into a lower and an upper threshold for growth. For
homogeneous fields we instead use one integer to prescribe the total
increase in the logarithm of the radius.

\begin{theorem}\label{thm:poly-ls}
There is an \(n_0\) such that for every fixed \(n\ge n_0\) and every
fixed \(d\ge2\), LS for rational polynomial fields of exact degree
\(d\) on \(\R^n\) is \(\Pi^0_3\)-complete.
\end{theorem}

\begin{theorem}\label{thm:hom-ls}
There is an \(n_0\) such that for every fixed \(n\ge n_0\) and every
fixed \(d\ge3\), LS for rational homogeneous polynomial fields of
degree \(d\) on \(\R^n\) is \(\Sigma^0_2\)-complete.
\end{theorem}

We first encode the entries of \(W_{e,j}\) and \(W_e\) by Diophantine
equations. A common integral estimate lets us reduce finiteness of
every row to general LS and finiteness of a single set to homogeneous
LS. We then reduce the degree to two for general fields and to three
for homogeneous fields of odd degree. For even degrees we construct
a homogeneous quartic field directly.

\subsection{Diophantine representations}

Write \(\langle a,b\rangle=(a+b)^2+a\) for \(a,b\in\N\). This pairing is
injective since the intervals \([s^2,s^2+s]\) for distinct sums \(s=a+b\)
are disjoint. We use the two c.e.\ sets of codes
\[
 \{\langle e,\langle j,n+1\rangle\rangle:j\ge1,\ n\in W_{e,j}\},
 \qquad
 \{\langle e,n+1\rangle:n\in W_e\}.
\]
Thus every row index and every encoded entry is positive.

By the Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{Poonen2014}, each of these sets \(S\) admits
an integer polynomial \(Q\) such that
\[
 a\in S\quad\Longleftrightarrow\quad
 Q(a,z)=0\ \text{for some }z\in\Z^r .
\]
Substitute \(a=\langle e,\langle p_1,p_2\rangle\rangle\) for the
first set and \(a=\langle e,p_1\rangle\) for the second. In each
polynomial replace every integer witness \(z_i\) by the difference
of two new variables. Denote the resulting polynomial in each case
by \(P_e(p_1,\ldots,p_k)\).

By injectivity of the pairing, every zero \(m\in\N^k\) satisfies
\((m_1,m_2)=(j,n+1)\) for some \(n\in W_{e,j}\) in the first case,
or \(m_1=n+1\) for some \(n\in W_e\) in the second. Conversely,
each such pair or entry occurs at a zero with all coordinates
positive, since every integer is a difference of two positive
integers. In each family \(k\) and a bound \(D\ge1\) on the degree
of \(P_e\) are independent of \(e\).

\subsection{A uniform integral bound}

We construct a norm-preserving system with a nonnegative output \(A\).
Its integral is uniformly bounded unless the frequency ratios are close
to an integer zero of \(P_e\). Each positive integer zero gives an orbit
on which the integral diverges.

Use \(Z,Y_1,\ldots,Y_k\in\C\), \(u\in\R^k\) and \(w\in\R\), and define
\[
 \alpha=|Z|^2,\qquad X_i=|Y_i|^2,\qquad
 B=|u|^2+w^2,\qquad A=\alpha^{2D}B w^2 .
\]
For \(\alpha>0\) put \(p_i=X_i/\alpha\). Write
\(P^h=\alpha^D P_e(p)\), using the expanded polynomial in
\(\alpha,X_1,\ldots,X_k\) also at \(\alpha=0\).
In auxiliary time \(t\), the equations are
\begin{align}
 Z'&=\mathrm i\alpha Z,\qquad Y_i'=\mathrm i X_iY_i,
 \label{eq:pls-rot}\\
 u'&=Bwh-uw(u\cdot h),\qquad w'=-w^2(u\cdot h),
 \label{eq:pls-proj}\\
 h_i&=\alpha^{2D}(H_i-B)-16(P^h)^2,\qquad
 H_i=\operatorname{Re}\frac{\overline{Y_i}^{\,2}}{1-Z^2/2}.
 \label{eq:pls-observe}
\end{align}
We call these the base equations. The rotations preserve \(\alpha\)
and the \(X_i\). Since
\(B'=2w(B-|u|^2-w^2)(u\cdot h)=0\), the base norm is constant.
For base norm at most one the solutions exist for all real times and
\[
 M=|1-Z^2/2|^2\in[1/4,9/4].
\]
Multiplying the equations by \(M\) clears denominators since
\(MH_i=\operatorname{Re}(\overline{Y_i}^{\,2}(1-\bar Z^2/2))\).
The resulting field is polynomial in the real coordinates with rational
coefficients. Its time \(\sigma\) satisfies \(dt/d\sigma=M\).

If \(w(0)=0\), then \(w\) vanishes identically. Otherwise uniqueness
keeps \(w\ne0\) at every finite time, and \cref{eq:pls-proj} gives
\begin{equation}\label{eq:pls-ratio}
 U=u/w,\qquad U'=Bh,\qquad w^2=\frac{B}{1+|U|^2}.
\end{equation}

\begin{lemma}\label[lemma]{lem:pls-test}
For each \(e\) there is a constant \(C_e<\infty\) such that every
base orbit of norm at most one satisfies
\(\int_{\R} A(t)\,dt\le C_e\), except possibly when \(\alpha>0\) and
\begin{equation}\label{eq:pls-exception}
  P_e(m)=0,\qquad \|p-m\|_\infty<1/4
  \quad\text{for some }m\in\N^k.
\end{equation}
For every positive integer zero \(m\) there are arbitrarily small base
states with \(p=m\) and \(\int_0^\infty A(t)\,dt=\infty\).
\end{lemma}

\begin{proof}
The output is zero if \(\alpha B w(0)=0\). Otherwise choose \(K_e\ge1\)
so that \(\|\nabla P_e\|_1\le K_e\alpha^{1-D}\) on
\([0,2/\alpha]^k\) for \(0<\alpha\le1\). Such a bound follows by
summing the bounds on the monomials. Put
\(\delta=\alpha^D/(4K_e)\).

Suppose first that \(\|p-m\|_\infty<\delta\) for \(m\in\N^k\).
The segment from \(p\) to \(m\) lies in the indicated box, so
\(|P_e(p)-P_e(m)|\le\alpha/4\). Outside \cref{eq:pls-exception},
\(|P_e(m)|\ge1\) by integrality. Hence
\(|P^h|\ge\alpha^D/2\). Since \(H_i\le2\), every
\(h_i\le-2\alpha^{2D}\). Changing variables to \(U_i\) in
\cref{eq:pls-ratio} gives
\[
 \int_{\R} A(t)\,dt
 \le \frac{\alpha^{2D}B^2}{2B\alpha^{2D}}
     \int_{\R}\frac{dv}{1+v^2}\le\frac{\pi}{2}.
\]

Otherwise some \(p_i\) has distance at least \(\delta\) from \(\N\).
By \cref{eq:pls-rot} the complex expression defining \(H_i\) equals
\begin{equation}\label{eq:pls-fourier}
 \sum_{\ell\ge0}\overline{Y_i(0)}^{\,2}
       \bigl(Z(0)^2/2\bigr)^\ell
       \exp\bigl(2\mathrm i\alpha(\ell-p_i)t\bigr).
\end{equation}
The absolute coefficient sum is at most two. Each frequency has
modulus at least \(2\alpha\delta\), so the primitive of \(H_i\)
from zero has modulus at most \(2/(\alpha\delta)\). Consequently
\[
 U_i(t)=U_i(0)-ct+E(t),\quad
 c=B\bigl(\alpha^{2D}B+16(P^h)^2\bigr)\ge\alpha^{2D}B^2,
 \qquad |E(t)|\le 8K_e B\alpha^{D-1}\le8K_e .
\]
Set \(v=U_i(0)-ct\). Since \(|U_i(t)|\ge(|v|-8K_e)_+\), where
\(x_+=\max\{x,0\}\), we obtain
\begin{equation}\label{eq:pls-drift}
 \int_{\R} A(t)\,dt
 \le \frac{\alpha^{2D}B^2}{c}
      \int_{\R}\frac{dv}{1+(|v|-8K_e)_+^2}
 \le 16K_e+\pi .
\end{equation}
This estimate is uniform even when the initial ratio \(u/w\) is large.

Finally take a zero \(m\) with all \(m_i>0\). Choose \(Z(0)=\sqrt\alpha\)
and \(X_i=\alpha m_i\) with \(\alpha>0\) small. The constant term in
the real part of \cref{eq:pls-fourier} is
\[
 b_i\cos(2\arg Y_i(0)),\qquad b_i=\alpha m_i(\alpha/2)^{m_i}>0.
\]
Choose \(0<B<\min_i b_i\), \(u(0)=0\), \(w(0)=\sqrt B\).
Choose each phase so that the corresponding constant term equals \(B\).
Now \(P^h=0\) and all remaining frequencies have modulus at least
\(2\alpha\). Thus every \(h_i\) has a bounded primitive on this orbit.
By \cref{eq:pls-ratio}, \(U\) is bounded and \(w^2\) has a positive
lower bound. The output integral diverges. The initial squared norm
\(\alpha(1+\sum_i m_i)+B\) can be arbitrarily small.
\end{proof}

\subsection{Two thresholds for the scalar equation}

We use the first Diophantine representation. The row
sets the largest excursion, while the entry sets the initial size
needed to produce it.

\begin{proof}[Proof of \cref{thm:poly-ls}]
Adjoin \(y\in\R\) and, writing \(s=y^2\), set
\begin{equation}\label{eq:pls-scalar}
 y'=y A\bigl[X_2s\bigl(\alpha-(\alpha+X_1)s\bigr)-\alpha^2\bigr].
\end{equation}
Multiply the entire field, including \cref{eq:pls-scalar}, by \(M\).
We work in auxiliary time, since the base norm stays fixed and \(M\)
is bounded above and below by positive constants for starts of norm
at most one.

When \(\alpha=0\), \(y\) is constant. Otherwise the bracket is
\(\alpha^2[p_2s(1-(1+p_1)s)-1]\). It is negative for
\(s\ge1/(1+p_1)\), so
\begin{equation}\label{eq:pls-barrier}
 s(t)\le\max\{s(0),1/(1+p_1)\}\le1 \qquad(t\ge0).
\end{equation}
In particular, all these forward solutions are complete.

Suppose every row is finite. Fix \(0<\varepsilon<1\). We show that
sufficiently small starts give \(|y(t)|<\varepsilon\) for all \(t\ge0\).
Outside \cref{eq:pls-exception} the bracket in \cref{eq:pls-scalar}
is at most one. Thus \cref{lem:pls-test} gives
\(|y(t)|\le e^{C_e}|y(0)|\).
For the exceptional orbits choose \(J\) so large that
\(1/(1+J-1/4)<\varepsilon^2\). If \(m_1\ge J\),
\cref{eq:pls-barrier} suffices whenever \(|y(0)|<\varepsilon\).
For \(m_1<J\), the finitely many rows involved have only finitely many
entries. Hence \(p_2\le K\) for a common \(K\ge1\), regardless of the
other witnesses. The bracket is nonpositive for \(s\le1/(2K)\).
These bounds and conservation of the base norm prove LS.

Conversely, suppose row \(j\) is infinite. Take arbitrarily large
encoded entries \(N=n+1>8(1+j)\) in this row and positive zeros with
\((m_1,m_2)=(j,N)\). For each zero choose a base state as in
\cref{lem:pls-test} of norm less than \(1/N\), and start at
\(s(0)=4/N\). On \(4/N\le s\le1/[2(1+j)]\) we have
\(Ns(1-(1+j)s)-1\ge1\), whence \(s'\ge2s\alpha^2 A\).
The divergent forward integral forces \(s\) to reach the upper endpoint
in finite time. The initial states tend to zero, while this endpoint
is independent of \(N\). Thus LS fails.

The dimension is \(2(k+1)+k+1+1=3k+4\). The scaled base derivatives
have degree at most \(4D+9\), since \(M h_i\) has degree at most
\(4D+6\). In the scalar equation \(A\) has degree \(4D+4\), the
bracket has degree eight and \(M\) has degree four. The product of
their highest homogeneous parts with \(y\) is nonzero. Hence the exact
degree is \(4D+17\), and the linearization is zero.

Applying \cref{thm:lift} to this family reduces finiteness of every
row to LS for quadratic fields in a fixed dimension. For any \(d>2\),
adjoining the equation \(\dot z=-z+x_1^d\) driven by the first coordinate gives
exact degree \(d\) and preserves LS, since
\(|z(t)|\le |z(0)|+\sup_{0\le s\le t}|x_1(s)|^d\). We may add frozen
coordinates to reach any larger dimension. The added coordinates
remain small, and setting them to zero recovers the original field.
The upper bounds follow from \cref{thm:upper}.
\end{proof}

\subsection{A bound on radial growth}

For homogeneous fields we use the angular criterion of
\cite[Lemma~2.2]{Korda2026} and \cite[Lemma~4.2]{SLL2026}.
We recall the construction to keep track of parity and degree.

Let \(T(v)\) be a polynomial field tangent to the unit sphere and
\(R(v)\) a polynomial on the sphere, both with rational coefficients.
Suppose every monomial of \(T(v)+vR(v)\) has degree at most \(d\)
and the same parity as \(d\). Then
\begin{equation}\label{eq:pls-hom}
 F(x)=|x|^d\bigl(T(v)+vR(v)\bigr),\qquad v=x/|x|,\qquad F(0)=0
\end{equation}
is polynomial for \(d\ge1\), since each monomial of degree \(a\)
acquires the factor \((|x|^2)^{(d-a)/2}\). In angular time
\(d\sigma/dt_{\rm phys}=|x|^{d-1}\) we have
\[
 \frac{dv}{d\sigma}=T(v),\qquad
 \frac{d\log|x|}{d\sigma}=R(v).
\]
Thus LS holds exactly when \(\int_0^S R(v(\sigma))\,d\sigma\) has a
common upper bound for all initial directions and all \(S\ge0\).
Indeed, a bound \(L\) gives \(|x(t_{\rm phys})|\le e^L|x(0)|\)
and hence forward completeness. Conversely, every finite angular
interval takes finite physical time from any positive initial radius,
because the radius stays positive on that interval. Unbounded
amplification therefore contradicts LS.

Use the second Diophantine representation. Adjoin
\(\xi,\eta\in\R\) to the base and restrict to the unit sphere.
In auxiliary time put
\begin{equation}\label{eq:pls-budget}
 \xi'=-\alpha A\xi\eta^2,\qquad \eta'=\alpha A\eta\xi^2,
 \qquad R_0=X_1 A\xi^2\eta^2 .
\end{equation}
The two coordinates preserve \(\xi^2+\eta^2\). Their purpose is to
keep the total radial growth finite even on an orbit with
\(\int_0^\infty A=\infty\). In fact, for \(\alpha>0\),
\begin{equation}\label{eq:pls-budget-id}
 \int_0^t R_0(s)\,ds
    =\frac{p_1}{2}\bigl(\eta(t)^2-\eta(0)^2\bigr).
\end{equation}

\begin{proof}[Proof of \cref{thm:hom-ls} for odd degrees]
Let \(T_0\) denote the base and the two equations in
\cref{eq:pls-budget}. Use \(T=MT_0\) and \(R=MR_0\) in
\cref{eq:pls-hom}. Then \(R\,d\sigma=R_0\,dt\).
All \(h_i\) are even under simultaneous negation of the coordinates.
Hence \(T\) is odd and \(R\) is even.

If \(W_e\) is finite, \cref{eq:pls-exception} bounds \(p_1\) by a
common constant on the exceptional orbits. Apply
\cref{eq:pls-budget-id} there. Elsewhere \(0\le R_0\le A\) and
\cref{lem:pls-test} applies.

If \(W_e\) is infinite, take arbitrarily large \(N=n+1\) for \(n\in W_e\).
Choose positive zeros with \(m_1=N\) and exact base states of norm less
than \(1/2\) as in \cref{lem:pls-test}. Divide the remaining squared norm
equally between \(\xi(0)^2\) and \(\eta(0)^2\), so both exceed \(3/8\).
Then \(\eta^2\) is nondecreasing and the divergent integral of \(A\)
forces \(\xi\to0\). By \cref{eq:pls-budget-id} the total forward
integral of \(R_0\) is \(N\xi(0)^2/2\ge3N/16\). Finite angular
intervals therefore give unbounded amplification over the initial
directions. This proves the reduction from finiteness.

The ambient dimension is \(N_*=2(k+1)+k+1+2=3k+5\). The scaled derivatives
in \cref{eq:pls-budget} have degree at most \(4D+13\) and \(R\)
has degree at most \(4D+14\). Hence \(d_*=4D+15\) suffices in
\cref{eq:pls-hom}. The field has exact degree \(d_*\) since its
tangent component rotates \(Z\) whenever \(Z\ne0\).

Write \(d_*=2a+1\). By \cite[Theorem~2.4, (2.6)]{SLL2026} this
family maps computably to homogeneous cubics in the fixed dimension
\(\binom{N_*+a-1}{a}\), preserving LS. We append
the independent stable equation \(\dot z=-z^3\) to ensure exact degree
three. Multiplication by \((|x|^2)^{(d-3)/2}\) gives any prescribed
odd degree \(d\ge3\) without changing the angular field or radial rate
on the sphere. Appending zero components preserves homogeneity and LS
in all larger dimensions. The upper bound follows from \cref{thm:upper}.
\end{proof}

The Lean proof of \cref{thm:hom-ls} uses ordered tensor powers
for the cubic reduction. It keeps a coordinate for each ordered
tuple of indices, including tuples that differ only by a permutation.
This gives a larger sufficient dimension than the symmetric power
used above. In both proofs a single dimension threshold works for
all $d\ge3$.

\subsection{Homogeneous fields of even degree}

\begin{proof}[Proof of \cref{thm:hom-ls} for even degrees]
We construct a quartic field directly. Two observations
let us use linear functions in \cref{eq:pls-proj}. First, an auxiliary
rotation tests the size of a constant polynomial by the shift of a
primitive over each period. Second, translating the integer witnesses
by a common integer lets us keep all the \(Y_i\) rotation speeds away
from zero.

\paragraph{Signed and translated witnesses.}
Apply \cite[Theorem~8.1]{Poonen2014} to the c.e.\ subset
\(\{\langle e,(n+1)^2\rangle:n\in W_e\}\) of \(\Z\).
Substitute \(\langle e,p_1^2\rangle\) for the parameter in its
Diophantine representation. Introduce an integer variable for each
gate of a fixed arithmetic circuit evaluating this polynomial,
and require its output to vanish. This gives integer polynomials
\(P_{e,j}\), \(1\le j\le L\), of degree at most two in \(k\)
variables, with \(k,L\) independent of \(e\). The first coordinates
of their simultaneous zeros in \(\Z^k\) are precisely
\(\pm(n+1)\) for \(n\in W_e\), by injectivity of the pairing on
nonnegative integers. Put
\[
 \widetilde P_{e,j}(p)=P_{e,j}(p_1-p_0,\ldots,p_k-p_0),
 \qquad p=(p_0,\ldots,p_k).
\]
At an integer zero the difference \(p_1-p_0\) now encodes the entry.

\paragraph{The angular field.}
On the unit sphere freeze \(a,b,c,\tau\in\R\) and \(x_i,s_i\in\R\)
for \(0\le i\le k\). Put \(p_i=x_i/a\) when \(a\ne0\) and use
the expanded polynomials \(Q_j=a^2\widetilde P_{e,j}(p)\) also at
\(a=0\). Let \(J=L+k+4\), \(\beta=1/(100(k+J+2))\), and
\(\varepsilon=\beta/8\). List as \(G_1,\ldots,G_J\) the following
frequencies, in the indicated order,
\begin{equation}\label{eq:pls-four-G}
 \begin{aligned}
 &cQ_j\ (1\le j\le L),\qquad c(cx_i-\varepsilon-s_i^2)\ (0\le i\le k),\\
 &\tau(c^2-1/4),\qquad c\bigl(b(x_1-x_0)-ca\bigr),\qquad \tau b^2 .
 \end{aligned}
\end{equation}
Each is odd of degree at most three.

Use \(Z,Y_0,\ldots,Y_k,V_1,\ldots,V_J\in\C\) and put
\(M=1-\operatorname{Re}(Z^2)/2\). In angular time \(\sigma\) set
\begin{equation}\label{eq:pls-four-rot}
 \dot Z=\mathrm i aMZ,\qquad
 \dot Y_i=2\mathrm i x_i M Y_i,\qquad
 \dot V_j=\mathrm i G_j V_j.
\end{equation}
Let \(h\in\R^{k+1+J}\) consist of the linear observations
\(\operatorname{Re}Y_i-\tau\) and \(\operatorname{Re}V_j-\tau\).
Taking \(u\) of the same dimension as \(h\) and \(w\in\R\), complete
the tangent field and define the radial rate by
\begin{equation}\label{eq:pls-four-rate}
 B=|u|^2+w^2,\qquad
 \dot u=Bwh-uw(u\cdot h),\qquad
 \dot w=-w^2(u\cdot h),\qquad R=\tau w^2 .
\end{equation}
All rotation radii and \(B\) are preserved, so the field is tangent
to the sphere and \(1/2\le M\le3/2\). The derivatives are even of
degree at most four, and \(R\) is odd of degree three.

\paragraph{Two integral bounds.}
If \(\tau\le0\) then \(R\le0\), and if \(w(0)=0\) then \(R=0\).
Take \(\tau>0\) and \(w(0)\ne0\). By \cref{eq:pls-ratio},
\(U=u/w\) satisfies \(\dot U=Bh\) and \(w^2=B/(1+|U|^2)\).
If any observation has primitive \(f(\sigma)+E(\sigma)\) from zero
with \(f\) continuously differentiable, \(f'\le-\tau/2\) and
\(|E|\le C_e\), then \(\int_0^\infty R\,d\sigma\le2(2C_e+\pi)\).
Indeed, writing \(y=U_i(0)+Bf(\sigma)\) for the corresponding
coordinate, we have \(|U|\ge(|y|-C_e)_+\) and
\(|dy/d\sigma|\ge B\tau/2\), as in \cref{eq:pls-drift}.

For the second bound suppose that \(|G_j|\ge\lambda\tau\) for
some \(\lambda>0\). Put \(P=2\pi/|G_j|\) and \(l=B\tau P>0\).
The coordinate \(U_i\) corresponding to \(V_j\) satisfies
\(U_i(\sigma+P)=U_i(\sigma)-l\), since the real part of \(V_j\)
has zero integral over a period. For any \(y\in\R\),
\[
 \sum_{r\in\Z}\frac1{1+(y-rl)^2}\le 2+\frac{\pi}{l}.
\]
Indeed bound the nearest term on each side of zero by one,
and bound the rest by the integrals on the two half-lines divided
by \(l\). Summing at a fixed phase of the rotation gives
\begin{equation}\label{eq:pls-four-shift}
 \int_0^\infty R\,d\sigma
 \le B\tau\int_0^P\sum_{r\ge0}
      \frac{d\sigma}{1+(U_i(\sigma)-rl)^2}
 \le 2l+\pi\le4\pi/\lambda+\pi .
\end{equation}
The estimate is independent of the amplitude of \(V_j\).

\paragraph{The rotation estimates.}
By \cref{eq:pls-four-shift} we may assume \(|c|\ge1/4\), since
otherwise \(|\tau(c^2-1/4)|\ge3\tau/16\). We may also assume
\(|x_i|\ge\varepsilon/2\) for every \(i\), since otherwise
\(|c(cx_i-\varepsilon-s_i^2)|\ge\varepsilon/8\ge\varepsilon\tau/8\).
If \(a=0\), then \(M\) is constant and the primitive of
\(\operatorname{Re}Y_i\) has modulus at most \(4/\varepsilon\).
The first integral bound applies with drift \(-\tau\).

For \(a\ne0\), choose \(K_e\ge1\) so that the gradient \(1\)-norms
of the \(\widetilde P_{e,j}\) are bounded by \(K_e/|a|\) on
\([-2/|a|,2/|a|]^{k+1}\), and put \(\delta=|a|/(4K_e)\).
In time \(t=\int_0^\sigma M(s)\,ds\), the rotations are
\(Z=Z(0)e^{\mathrm i at}\) and \(Y_i=Y_i(0)e^{2\mathrm i x_it}\).
Write
\begin{equation}\label{eq:pls-four-series}
 \frac1M=\sum_{r\ge0}
 \left(\frac{Z(0)^2e^{2\mathrm i at}+
                \overline{Z(0)}^{\,2}e^{-2\mathrm i at}}4\right)^r
 =\sum_{\ell\in\Z} d_\ell e^{2\mathrm i\ell at}.
\end{equation}
The absolute coefficient sum is at most two and
\(|d_\ell|\le2^{1-|\ell|}\), since only powers \(r\ge|\ell|\)
contribute.

In the primitive of \(\operatorname{Re}Y_i\) in \(\sigma\), that is,
of \(\operatorname{Re}Y_i/M\) in \(t\), all terms with
\(|p_i+\ell|\ge\delta\) have a uniformly bounded total contribution.
Each contributes at most \(|d_\ell|/|x_i+\ell a|\). For
\(|\ell|<\varepsilon/(4|a|)\) the denominator is at least
\(\varepsilon/4\). The remaining terms with \(|p_i+\ell|\ge\delta\)
contribute in total at most
\[
 \frac{4K_e}{a^2}
    \sum_{|\ell|\ge\varepsilon/(4|a|)}2^{1-|\ell|},
\]
which is bounded for \(0<|a|\le1\). Denote the combined bound by \(C_e\).
If some \(p_i\) has distance at least \(\delta\) from \(\Z\), its
observation therefore gives the first integral bound with drift
\(-\tau\).

Otherwise take \(m\in\Z^{k+1}\) with \(\|p-m\|_\infty<\delta\).
Only \(\ell=-m_i\) was omitted in each series. Since
\(|m_i|\ge\varepsilon/(2|a|)-1/4\), there is a constant \(A\ge1\)
such that \(M|d_{-m_i}|\le A a^2/2\) uniformly for \(0<|a|\le1\).
If \(\tau\ge A a^2\), include the omitted primitive in \(f\) along
with \(-\tau\sigma\). Differentiating in \(\sigma\) introduces the
factor \(M\), so \(f'\le-\tau/2\). Again the first bound applies.

\paragraph{Finite sets.}
It remains to consider \(\tau<A a^2\). If \(m\) fails a polynomial
equation, the gradient bound gives
\(|\widetilde P_{e,j}(p)|\ge3/4\) for a failed equation. Thus
\(|cQ_j|\ge3a^2/16>3\tau/(16A)\), and
\cref{eq:pls-four-shift} applies. By the same estimate we may
assume \(|c(b(x_1-x_0)-ca)|<\tau/(32A)\). Then
\[
 |b(p_1-p_0)-c|<\frac{\tau}{8A|a|}\le\frac18,
 \qquad |b(p_1-p_0)|\ge\frac18 .
\]
If \(W_e\) is finite, the simultaneous zeros \(m\) have
\(|m_1-m_0|\) uniformly bounded, and hence so is \(|p_1-p_0|\).
It follows that \(|b|\) is bounded below by a positive constant.
The last frequency \(G_J=\tau b^2\) now gives a uniform bound
by \cref{eq:pls-four-shift}. This proves LS.

\paragraph{Infinite sets.}
For \(W_e\) infinite take arbitrarily large \(N=n+1\) for \(n\in W_e\).
Choose an integer zero \((n_1,\ldots,n_k)\) of the original equations
with \(n_1=N\). Take \(n_0=0\) and an integer
\(H>2\max_i |n_i|\), and put
\[
 c=1/2,\qquad b=c/N,\qquad a=\beta/H,\qquad
 m_i=H+n_i,\qquad x_i=a m_i,\qquad
 s_i=\sqrt{cx_i-\varepsilon}.
\]
Then \(\beta/2<x_i<3\beta/2\) and all \(G_j\) vanish except \(G_J\).

Choose \(Z(0)=\beta\) and \(|Y_i(0)|=\beta\).
All \(d_\ell\) in \cref{eq:pls-four-series} are positive, by the
term \(r=|\ell|\) and nonnegativity of the other contributions.
Choose \(0<\tau<\min\{\beta,a^2\}\) so small that
\(\tau d_0<\beta\min_i d_{-m_i}\), and choose phases satisfying
\(\operatorname{Re}Y_i(0)\,d_{-m_i}=\tau d_0\).
Thus the constant term in \((\operatorname{Re}Y_i-\tau)/M\)
in time \(t\) vanishes. The remaining primitive is bounded uniformly
in \(N\). The nonconstant terms of \(\operatorname{Re}Y_i/M\)
contribute at most \(C_e\) by the rotation estimates, and those
of \(\tau/M\) at most \(2\tau/a\le2\).

Take \(V_j(0)=\tau\) for all \(j\), \(u(0)=0\), and use the
remaining squared norm for \(w(0)^2=B\). We have \(B>1/4\).
Indeed \(c^2+b^2\le5/16\) for \(N\ge2\), each
\(x_i^2+s_i^2\le2\beta\), and the other prescribed coordinates
contribute at most \((k+4+J)\beta^2\).
For \(j<J\) the \(V_j\) observations vanish identically. The last is
\(\tau(\cos(\tau b^2\sigma)-1)\). Its primitive has modulus at most
\[
 \frac{\tau^3 b^4\sigma^3}{6}\le\frac{b}{6}
 \qquad\text{for }0\le\sigma\le1/(\tau b).
\]
Consequently \(U\) is bounded uniformly in \(N\) on this interval.
By \cref{eq:pls-ratio}, \(w^2\ge\kappa_e>0\) there. Hence the
integral of \(R\) is at least \(\kappa_e/b\), which is unbounded
as \(N\to\infty\). This proves failure of LS.

The tangent field is nonzero when \(aZ\ne0\), so \cref{eq:pls-hom}
gives nonzero homogeneous fields for every even degree \(d\ge4\).
The dimension is \(4+2(k+1)+2(k+2+J)+(k+1+J)+1=5k+3J+12\).
Taking the larger of the odd and even dimension bounds and appending
zero components proves the uniform assertion, by \cref{thm:upper}.
\end{proof}

\section{Attraction without periodic orbits}
\label{sec:poly-las}

We give a second reduction from cofiniteness and fullness. It
excludes all nonconstant periodic orbits, including on negative
instances. It also supplies a leading term that controls the dynamics
at infinity after the quadratic lift in \cref{sec:lift}. We no longer
require dimension four or the prescribed growth factor in
\eqref{eq:four-growth}.

Put $S_e=\{j+1:j\in W_e\}$ and call a positive integer missing
if it is outside $S_e$. Associate to $n\ge1$ the number
\[
                         q_n=2^{-n}/n.
\]
We construct a field with a nonconverging orbit at squared radius
comparable to $q_n$ for each missing $n$. The field must also
control the orbits starting between these scales.

\begin{theorem}\label{thm:poly-attract}
There are fixed integers $N,D$ and a computable sequence of
rational polynomial fields $f_e$ on $\R^N$ of degree $D$ with
$f_e(0)=0$ and $Df_e(0)=0$ such that
\begin{align}
 \LAS(f_e)&\ \Longleftrightarrow\ W_e\text{ is cofinite},
       &\GAS(f_e)&\ \Longleftrightarrow\ W_e=\N . \label{eq:poly-both}
\end{align}
All the fields are LS, have bounded forward orbits, and have
neither another equilibrium nor a nonconstant periodic orbit.
The top homogeneous part is $-\gamma |x|^{D-1}x$ with $\gamma>0$.
\end{theorem}

We prove the theorem in four steps. First we specify the part of
the construction of Shevchenko, Liu and Liu \cite{SLL2026} that we
use. We then put every integer input into a single compact system.
A passage from a product of spheres to one sphere keeps track of
the input even off the embedded product. Finally a radial equation
separates the scales $q_n$.

\subsection{Polynomial tests for a missing integer}

We call a solution $x$ defined for all real times \emph{forward recurrent} if
$x(t_j)\to x(0)$ for some $t_j\to+\infty$. For an observable $h$,
a zero average means
$\lim_{T\to\infty}T^{-1}\int_0^T h(x(t))\,dt=0$.

\begin{lemma}\label[lemma]{lem:affine-tests}
There are rational polynomial equations $\dot x=X_{e,n}(x)$ on
$\R^{n_s}$ and a rational polynomial vector $h(x)\in\R^{n_h}$
of tests. The dimensions and degree bounds are fixed. The parameters
$e,n$ enter only affinely in the coefficients of the field.
Some tests are distinguished nonnegative residuals. For positive
integer $n$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If a complete forward recurrent solution has all residuals
identically zero, all test averages zero, and
\[
             \sup_{T\ge1}\frac1T\int_0^T |x(t)|^\mu\,dt<\infty
             \quad\text{for some }\mu\ge1,
\]
then $n\notin S_e$.
\item If $n\notin S_e$ there is a complete solution with zero
residuals and $|x(t)|^2\le M_0$ for which $h(x(t))$ has a
primitive of norm at most $K_e2^{Ln}$ on $\R$. Here $M_0$ is fixed,
$L\ge1$ is a fixed integer and $K_e\ge1$ is computable from $e$.
The bounds may be taken rational.
\item On any periodic solution with zero residuals, one unit
complex coordinate rotates at speed $\pm\sqrt{p_1}$, where $p_1$
is a fixed prime.
\end{enumerate}
\end{lemma}

\begin{proof}
We give the two-input specialization because the dependence on $n$
in (ii) matters. The map $(e,n)\mapsto(e+n)^2+e$ is injective on
$\N^2$, by the disjoint intervals $[j^2,j^2+j]$. Apply the
Diophantine representation theorem \cite[Theorem~8.1]{Poonen2014}
to the c.e.\ set of codes with $n\in S_e$. Substitute the coding
polynomial and use the construction of \cite[Lemma~7.2]{SLL2026}
with two input variables fixed by linear equations. It gives
fixed integer matrices $A,B$ and vectors $c_i$ such that
\begin{equation}\label{eq:two-input}
 n\in S_e\quad\Longleftrightarrow\quad
 A z^{\circ 2}+Bz=c_0+e c_1+n c_2
          \quad\text{for some }z\in\Z^k ,
\end{equation}
where $z^{\circ 2}$ denotes entrywise squaring. Indeed sums are
linear and products use $2uv=(u+v)^2-u^2-v^2$ with a new variable
for $u+v$.
Duplicating each variable and imposing equality to its copy makes
every column of $B$ nonzero.

For these fixed matrices use the field and tests of
\cite[Sec.~8.4.1, (8.21)--(8.23)]{SLL2026}. The right side $c$
of \eqref{eq:two-input} enters only in the frequency of the
oscillator in \cite[(8.4)]{SLL2026}. In particular it does not
enter as a degree or a number of variables. The test vector
consists of the residuals, real and imaginary parts of prescribed
moments, and real and imaginary parts of a final observable.
Under the hypotheses in (i), \cite[Theorem~8.18]{SLL2026}
identifies the last observable, up to a constant of modulus one,
with a function along a torus rotation with rationally independent
frequencies. Its average is the constant Fourier coefficient.
By \cite[Lemma~7.3]{SLL2026} that coefficient is positive precisely
when the integer system is solvable. This proves (i), as in
\cite[Corollary~8.20]{SLL2026}.

When the system is unsolvable the torus solution of
\cite[Lemma~8.19]{SLL2026} has zero residuals and zero mean for
every test. The primitive estimate in \cite[Lemma~9.4]{SLL2026}
is $K_0\rho_*^{4D_h|c|_1}$ and the squared state bound is $M_0$.
Here $D_h$ is the fixed degree bound for the tests and
$\rho_*>1$ is the fixed weight in that lemma. The state bound
is independent of $c$ because the only varying state component
on this solution has modulus one. As in the proof of the lemma,
its frequency contributes the factor exponential in $|c|_1$
to the weighted Fourier bound. All other constants depend only
on the fixed matrices and tests.
Choose an integer $J\ge1$ with $\rho_*^{4D_h}\le2^J$ and enlarge
$K_0$ to a rational at least one. The choices
\[
      K_e=K_0\,2^{J(|c_0|_1+e|c_1|_1)},\qquad
      L=1+J|c_2|_1
\]
give (ii). The fixed matrices and upper bounds can be included in
the reduction. No search depending on the answer to
\eqref{eq:two-input} is needed. Finally (iii) follows from
\cite[Lemma~8.1 and (8.21)]{SLL2026}, since the projection onto
the clock controller is recurrent and satisfies its unit constraint.
\end{proof}

\subsection{Selecting an integer by two first integrals}

Take two frozen unit circles. Let $a,b$ be the squares of their
respective first coordinates and set $q=ab$. For $q>0$ substitute
$p=1/a$ for $n$ in $X_{e,n}$, and append three complex coordinates
\begin{equation}\label{eq:add-clocks}
             X'=iX,\qquad Y'=ipY,\qquad U'=iXU^2/2 .
\end{equation}
Here primes denote the original time $t$ of \cref{lem:affine-tests}.
Add the three residuals
\[
       (|X|^2-1)^2,\qquad (|Y|^2-1)^2,\qquad |(1-X/2)U-1|^2
\]
and the real and imaginary parts of $U\bar Y-b$ to the tests.
Write $x$ for the enlarged affine state and $h_*$ for the enlarged
test vector.

With zero residuals we have $U=(1-X/2)^{-1}$, so
\[
 U\bar Y=\sum_{j\ge0} 2^{-j} X(0)^j\overline{Y(0)}e^{i(j-p)t}.
\]
Absolute convergence permits termwise averaging. If the new tests
have mean zero then $b>0$ forces $p$ to be a positive integer $n$.
The modulus of the surviving term gives $b=2^{-n}$, hence $q=q_n$.
At this point the parameter in the old equations is an integer
and \cref{lem:affine-tests}(i) applies if recurrence and the moment
bound hold.

Conversely, let $n$ be missing. Take $a=1/n$, $b=2^{-n}$ and
$X(0)=Y(0)=1$, with $U=(1-X/2)^{-1}$. The primitive of $U\bar Y-b$
obtained by dividing the other terms by $i(j-n)$ has norm at most
two. Combining this orbit with the one in
\cref{lem:affine-tests}(ii) gives
\begin{equation}\label{eq:primitive}
 |x|^2\le M_0+6,\qquad
 \mathcal H'(t)=h_*(x(t)),\qquad |\mathcal H(t)|\le(K_e+2)2^{Ln}.
\end{equation}
The tests are concatenated, so no independence between the new and
old clocks is required.

Multiply the enlarged affine field by $a$ to give a polynomial
$P$ defined even at $a=0$. Set
\[
        w_*=(1+M_0+6)^{-1},\qquad
        \kappa=\frac{w_*}{4(K_e+2)}\,b^L .
\]
On the selected orbits $\kappa |\mathcal H|\le w_*/4$. The factor $b^L$
makes this estimate uniform in the integer selected by the
continuous parameters.

\subsection{A polynomial flow on a product of spheres}

We use the two sphere factors of \cite[Sec.~9]{SLL2026} and
include the two parameter circles. Choose a fixed even $M$ greater
than the degrees of $P$ and $h_*$ in $x$. On the unit sphere in
$(y,w)$ form $P^h=w^M P(y/w)$ and $h^h=w^M h_*(y/w)$ by expansion.
On a second unit sphere in $(u,u_0)$ set $g=a\kappa h^h$. Use
compact time $\sigma$ and the polynomial equations
\begin{equation}\label{eq:sphere-pair}
\begin{aligned}
 \dot y&=w(P^h-y(y\cdot P^h)), &\dot w&=-w^2(y\cdot P^h),\\
 \dot u&=(1+u_0)g-(u\cdot g)u,&\dot u_0&=-(1+u_0)(u\cdot g).
\end{aligned}
\end{equation}
They preserve both unit spheres. The equator $w=0$ and the pole
$u_0=-1$ are invariant. Away from them the coordinates
$x=y/w$ and $z=u/(1+u_0)$ satisfy
\[
 \frac{dx}{d\sigma}=w^MP(x),\qquad
 \frac{dz}{d\sigma}=a\kappa w^M h_*(x).
\]
In particular $dt/d\sigma=a w^M$ on either hemisphere when $q>0$.
Write $Z$ for the resulting field on the product $K$ of the four
spheres. Define
\[
 R=\frac4{w_*}\left(u_0+2w^2-1-\frac{w_*}{4}\right),\qquad
 E_e=\{q_n:n\ge1,\ n\notin S_e\}.
\]

\begin{lemma}\label[lemma]{lem:reward}
If $q>0$ and $q\notin E_e$, every invariant probability measure
on that level of $K$ satisfies $\int R\le-1$.
For every $q_n\in E_e$ there is a trajectory with $q=q_n$ and
$R\ge4$ at all times.
\end{lemma}

\begin{proof}
By ergodic decomposition it suffices to prove the first assertion
for an ergodic measure. We use the continuous-time ergodic theorem
in both directions and Poincar\'e recurrence, as in
\cite[(E1)--(E4), Lemmas~9.2--9.3]{SLL2026}. The frozen parameters
are constant almost surely. A measure concentrated on the equator
or at the pole gives $R\le-1$. Otherwise both exceptional sets
have measure zero by ergodicity.

Choose a recurrent point typical for the finitely many averages
used below. If $g$ has nonzero mean, $z(\sigma)/\sigma$ tends to
that nonzero vector, forcing $u_0\to-1$ since
$1+u_0=2/(1+|z|^2)$. This contradicts recurrence. Thus the mean
of $g$ is zero. Each weighted residual is continuous and nonnegative
and vanishes almost everywhere, hence everywhere on the support.
The residuals themselves vanish along the trajectory since
$a\kappa w^M>0$ at every finite time.

The ratio $t(\sigma)/\sigma$ tends in both directions to the
strictly positive mean of $a w^M$, taking $t(0)=0$. The affine
trajectory is therefore complete and forward recurrent. The
change of time gives zero averages of $h_*$ because $\kappa$ is
constant and positive. Also
\[
  \int_0^{t(\sigma)} |x(t)|^M\,dt
  = \int_0^\sigma a |y(\xi)|^M\,d\xi\le\sigma
           \qquad(\sigma>0).
\]
The added tests force $q=q_n$ as above. Projecting to the old
coordinates now gives every hypothesis of \cref{lem:affine-tests}(i).
It follows that $n$ is missing, a contradiction.

For a missing integer use \eqref{eq:primitive} and lift the affine
solution to $w>0$. Take $z=\kappa\mathcal H(t)$ in the second sphere.
Both time directions are complete since $w^2=(1+|x|^2)^{-1}\ge
w_*$ and $a$ is a positive constant along this orbit. Now
$1-u_0\le2|z|^2\le w_*/8$. Substitution gives $R\ge4$.
\end{proof}

\subsection{Preserving the label on one sphere}

We adapt the passage to one sphere in \cite[Theorem~10.1]{SLL2026}.
The four blocks of $K$ need not have unit length at an arbitrary
initial point. The directions of the two parameter blocks must
still give the same $q$ along an orbit.

Use a scalar $v_0$ and blocks $v_1,\ldots,v_4$ in the ambient spaces
of the factors of $K$. Work on $|v|^2=\ell=5$, write $s_i=|v_i|^2$
for $0\le i\le4$, and put $H=\prod_{i=0}^4 s_i\le1$.
For a sufficiently large fixed odd $d_0$ define, by expansion,
\[
 \Pi_i=v_0^{d_0}Z_i(v_1/v_0,\ldots,v_4/v_0),\qquad
 T_i=s_i\Pi_i-v_i(v_i\cdot\Pi_i)\quad(1\le i\le4),\qquad T_0=0.
\]
Use angular time $\tau$ and the odd polynomial field
\begin{equation}\label{eq:one-sphere}
 v_i'=B_i(v)=T_i+(1-s_i-\bar f)v_i,\qquad
 \bar f=\ell^{-1}\sum_{j=0}^4 s_j(1-s_j).
\end{equation}
Since $s_i'=2s_i(1-s_i-\bar f)$ the field is tangent to the sphere.
Choose the first two blocks to be the parameter circles.
For $H>0$ their directions are fixed, so
\[
 a=\frac{v_{1,1}^2}{s_1},\qquad b=\frac{v_{2,1}^2}{s_2},
 \qquad q=ab
\]
are constant. The polynomial $J=v_{1,1}^2 v_{2,1}^2 s_0s_3s_4$
equals $Hq$ when $H>0$ and vanishes when $H=0$. A zero block
stays zero. Extend $R$ to an even polynomial $R_*$ by multiplying
$R(v_1/v_0,\ldots,v_4/v_0)$ by a sufficiently high even power
of $v_0$ and expanding.

If $H>0$ initially, every $s_i$ stays above or equal to
$\min(s_i(0),1)$, since $\bar f\le0$ by Cauchy--Schwarz. Moreover
\[
 \frac{d}{d\tau}\sum_{i=0}^4(s_i-s_i^2/2)
       =2\sum_{i=0}^4 s_i(1-s_i-\bar f)^2 .
\]
The left-hand function has a limit and is constant on the
forward limit set. On that set all $s_i$ are therefore equal
and hence one. On either copy $v_0=\pm1$, $s_i=1$, division by
$v_0$ gives precisely the field $Z$ and the observable $R$,
by tangency and oddness of the power $d_0$.

Consequently for $H>0$, $q>0$ and $q\notin E_e$,
\begin{equation}\label{eq:mean-negative}
 \limsup_{T\to\infty}\frac1T\int_0^T H^2(R_*-2)\,d\tau\le -3 .
\end{equation}
Indeed each weak limit of time averages of point masses is invariant,
by translating the integration interval by any fixed time. It is
supported on the two copies just described and retains the label
by continuity there. Apply \cref{lem:reward} and use compactness
of the space of probabilities. No uniform bound on the time to
approach these copies is needed.

\subsection{The radial equation}

\begin{proof}[Proof of \cref{thm:poly-attract}]
Along \eqref{eq:one-sphere} prescribe $r'=rP_r$ with $s=r^2$ and
\begin{equation}\label{eq:polyrad}
                 P_r=-J^2+HJR_*s-s^2.
\end{equation}
Take a fixed odd $2m+1\ge3$ at least the degree in $v$ of
$B(v)+vP_r(v,s)$. For $x=rv$, $r=|x|/\sqrt{\ell}$, put
\[
             f_e(x)=r^{2m+1}\big(B(v)+vP_r(v,r^2)\big).
\]
All monomials in $v$ have odd degree. Every remaining power of
$r$ is a nonnegative even power after substitution, so expansion
gives a rational polynomial. Its leading term comes from $-s^2$
and is $-(|x|^2/\ell)^{m+2}x$. Thus $D=2m+5$ and the linearization
vanishes. In physical time $t_{\rm ph}$, the change
$d\tau/dt_{\rm ph}=r^{2m}$ gives the stated angular and radial
equations.

Fix $C\ge4$ bounding $|R_*|$ on the sphere. If $H=0$ or $q=0$,
then $P_r=-s^2$. Otherwise
\[
           P_r=-H^2q^2+H^2qR_*s-s^2 .
\]
When $s\le q/(2C)$ we have $P_r\le-s^2$, and the trajectory
tends to zero. For $s\ge2Cq$, $P_r\le-s^2/2$. Thus when the
initial value is above the smaller threshold,
\[
          s(\tau)\le\max(s(0),2Cq)\le4C^2s(0).
\]
The radius stays positive at every finite angular time for nonzero
starts, by boundedness of its logarithmic derivative. The integral
of $r^{-2m}$ over angular time is finite on finite intervals and
diverges on the positive half-line. This proves forward existence,
boundedness and LS in physical time.

For $H>0$, $q>0$ rewrite the rate as
\[
 P_r=-H^2(q-s)^2+H^2qs(R_*-2)-(1-H^2)s^2.
\]
Hence
\begin{equation}\label{eq:inverse-s}
                      (1/s)'\ge-2qH^2(R_*-2).
\end{equation}
If $q\notin E_e$, \eqref{eq:mean-negative} implies $1/s\to\infty$.
If $E_e$ is finite, a single sufficiently small initial radius
meets $s(0)\le q/(2C)$ for every exceptional label. Thus
cofiniteness gives LAS and $W_e=\N$ gives GAS.

Conversely at each missing label the orbit in \cref{lem:reward}
lifts to the copy $v_0=1$ with $H=1$ and $R_*\ge4$. At $s=q_n$
the rate is at least $2q_n^2$. A solution starting there remains
at $s\ge q_n$. One such solution precludes GAS, and infinitely
many give nonconverging starts tending to zero.

Finally suppose there is a nonzero periodic solution, allowing
an equilibrium. The changes of time on its compact image preserve
periodicity. Strict decay excludes $H=0$ and $q=0$. Monotonicity
in \eqref{eq:one-sphere} puts the orbit on a copy of $K$.
Integrating \eqref{eq:inverse-s} around the period gives mean $R$
at least two. Neither $w=0$ nor $u_0=-1$ is possible. The periodic
coordinate $z=u/(1+u_0)$ returns to its initial value. Since
$dz/dt=\kappa h_*$ in affine time, all tests have zero average
over the corresponding affine period. The nonnegative residuals
vanish identically and the added tests force $p$ to be a positive
integer.
The unit coordinate $X$ in \eqref{eq:add-clocks} has frequency one
whereas \cref{lem:affine-tests}(iii) gives a unit coordinate of
irrational frequency. They cannot have a common period.
\end{proof}

\section{Reducing the degree to two}\label{sec:lift}

A polynomial equation can be written as a quadratic one on the
graph of its monomials. A stability reduction must also control
every nearby initial condition off this graph. We choose the
equations of the added variables so that, after a polynomial
change of coordinates, the errors decay independently.

\begin{theorem}\label{thm:lift}
Let $f$ be a rational polynomial field on $\R^N$ of degree at most
$D$, $D\ge2$, with $f(0)=0$ and $Df(0)=0$. There is a computable
quadratic field on $\R^{\binom{N+D}{D}-1}$ preserving both LS
and LAS in both directions. If for some $c>0$ and all sufficiently
large $|x|$,
\begin{equation}\label{eq:infinity}
                    x\cdot f(x)\le-c|x|^{D+1},
\end{equation}
the new field also preserves GAS in both directions and has bounded
forward trajectories from every bounded set of initial conditions.
All equilibria and periodic orbits of the new field lie on the graph
of the original equation.
\end{theorem}

\begin{proof}
Use variables $Y_\alpha$, $1\le|\alpha|\le D$, with $Y_0=1$ a
constant and $x_i=Y_{e_i}$ for the coordinate multi-indices $e_i$.
Let $L_i(Y)$ be obtained from $f_i$ by replacing each $x^\alpha$
by $Y_\alpha$. Put
\begin{equation}\label{eq:moment-field}
 \dot Y_\alpha=\sum_{i:\alpha_i>0}
       \alpha_i(L_i(Y)+x_i)Y_{\alpha-e_i}-|\alpha|Y_\alpha .
\end{equation}
The first equations give $\dot x=L(Y)$. In the equation for
$Y_{2e_i}$ the term $2x_i^2$ cannot cancel since $f$ has zero
linearization. Thus the degree is exactly two.

\paragraph{The invariant graph.}
Define the centered variables
\[
 C_\alpha=\sum_{\beta\le\alpha}\binom{\alpha}{\beta}
              (-x)^{\alpha-\beta}Y_\beta .
\]
Then $C_0=1$ and $C_{e_i}=0$. Keeping $x$ and the $C_\alpha$ of
orders at least two gives a polynomial change of coordinates.
The inverse uses the same sum with $x$ in place of $-x$ and
$C_\beta$ in place of $Y_\beta$.

To differentiate, work modulo monomials of total degree greater
than $D$ in formal variables $\xi$. Put
$\mathcal Y=\sum Y_\alpha\xi^\alpha/\alpha!$ and
$\mathcal E=\xi\cdot\partial_\xi$. Equation \eqref{eq:moment-field}
gives
\[
 \dot{\mathcal Y}=((L+x)\cdot\xi)\mathcal Y-\mathcal E\mathcal Y,
 \qquad
 \mathcal C=e^{-x\cdot\xi}\mathcal Y,\qquad
 \dot{\mathcal C}=-\mathcal E\mathcal C .
\]
Expanding the inverse transform in $L$ gives the full equations
\begin{equation}\label{eq:centered}
 \dot C_\alpha=-|\alpha|C_\alpha\quad(2\le|\alpha|\le D),\qquad
 \dot x=f(x)+\sum_{2\le|\beta|\le D}
                     \frac{C_\beta}{\beta!}\partial^\beta f(x).
\end{equation}
Hereafter $C$ denotes the vector of orders at least two.
Thus $C=0$, equivalently $Y_\alpha=x^\alpha$, carries the original
flow. Exponential decay forces every periodic solution, including
a constant solution, to lie on that graph. Restriction proves
necessity of each stability property of $f$.

\paragraph{Tracking near zero.}
Multiply $f$ by a smooth cutoff equal to one on a small ball and
zero outside twice that ball. The resulting field $g$ can be given
a global Lipschitz constant $\lambda<1$. Indeed on the larger ball
of radius $2\delta$ we have $Df=o(1)$ and $f=o(\delta)$, whereas
the cutoff derivative costs $O(1/\delta)$. Cut off the coefficients
of the perturbation in \eqref{eq:centered} in the same way.
The modified solution is global, and its first equation is of
the form $\dot x=g(x)+h(t)$ with
$|h(t)|\le K|C(0)|e^{-2t}$.

Let $G_t$ be the complete flow of $g$. The Lipschitz constants
of $G_t$ and $G_{-t}$ are at most $e^{\lambda t}$ for $t\ge0$.
Differentiating $G_{-t}(x(t))$ gives $DG_{-t}(x(t))h(t)$.
Consequently $p=\lim_{t\to\infty}G_{-t}(x(t))$ exists and
\begin{align*}
 |p-x(0)|&\le K|C(0)|/(2-\lambda),\\
 |x(t)-G_t(p)|&\le K|C(0)| e^{-(2-2\lambda)t}/(2-\lambda).
\end{align*}
For the second inequality apply $G_t$ to the tail estimate for
the limit. If the origin is LS for $f$, choose the initial data
so small that the orbit from $p$ stays within half the prescribed
tolerance and the error is below the other half, taking the
tolerance inside the ball of agreement. The cutoffs never act.
If the origin is LAS, choose $p$ also in the attracting neighborhood.
The error tends to zero, proving LAS for the lift. The coordinate
change fixes zero and is invertible there.

\paragraph{Bounds at infinity.}
Return to the original equation without cutoffs. There the perturbation
has norm at most
$K'|C(0)|e^{-2t}(1+|x|^{D-2})$. By \eqref{eq:infinity}, large
balls in $x$ trap solutions uniformly for bounded initial sets,
since the extra term in $x\cdot\dot x$ is of order at most
$|x|^{D-1}$ at infinity. This gives boundedness and forward
existence in all coordinates. If $f$ is GAS, each lifted orbit
has a nonempty compact forward limit set contained in $C=0$.
The forward trajectory of each point in this set tends to zero,
so the set contains zero. LS of the lift now gives convergence
from the original start.
\end{proof}

\begin{corollary}\label[corollary]{cor:exact}
For all sufficiently large fixed dimensions and every fixed
exact degree $d\ge2$, LAS and GAS for rational polynomial fields
are respectively $\Sigma^0_3$-complete and $\Pi^0_2$-complete.
These bounds hold even for LS fields with a unique equilibrium,
bounded forward orbits and no nonconstant periodic orbits.
\end{corollary}

\begin{proof}
The leading term in \cref{thm:poly-attract} gives
\eqref{eq:infinity} at the actual degree $D$. Since $N$ and $D$
are fixed, \cref{thm:lift} gives quadratic fields in a common
dimension. For $d>2$ adjoin a single
equation $\dot v=-v+x_1^d$ driven by the first original coordinate.
Variation of constants gives
$|v(t)|\le |v(0)|+\sup_{0\le s\le t}|x_1(s)|^d$ and
$v(t)\to0$ whenever $x_1(t)\to0$. A periodic solution must project
to the zero solution and hence be zero. These facts preserve the
promises and both answers. Further contracting linear coordinates
reach every larger dimension.
Use \eqref{eq:poly-both}, \eqref{eq:indices} and \cref{thm:upper}.
\end{proof}

\begin{corollary}\label[corollary]{cor:no-weak}
The completeness results and promises of \cref{cor:exact} still
hold if no input admits a local positive definite analytic function
$V$ with $V(0)=0$ and $\nabla V\cdot F\le0$ near zero.
\end{corollary}

\begin{proof}
Liu and Fitzsimmons \cite[Theorem~II.2]{LF2026} give the homogeneous
cubic
\[
 G(x,y)=(4x^3-x^2y-6xy^2-y^3,\ x^3+4x^2y+xy^2-6y^3).
\]
It is GAS and admits no such analytic function. We use its quadratic
lift as a fixed independent factor. The local assertion of
\cref{thm:lift} applies. To check the global assertion we need a
different estimate at infinity. For $z=(x,y)\ne0$ put
\[
 H(z)=|z|^2\exp(-10xy/|z|^2),\qquad H(0)=0 .
\]
This $C^1$ function is comparable to $|z|^2$ and satisfies
$\nabla H\cdot G=-2|z|^2 H$ by \cite[Theorem~II.2]{LF2026}.
Homogeneity gives $|\nabla H|\le K|z|$. In \eqref{eq:centered}
the perturbation for the cubic has norm at most
$K'|C(0)|e^{-2t}(1+|z|)$. Thus $\dot H<0$ for sufficiently
large $|z|$, uniformly for bounded initial sets. Large sublevel
sets give the required bound, and the limit set argument in
\cref{thm:lift} proves GAS.

The factor has nine coordinates and no other equilibrium or
periodic orbit. Taking its product with the fields in
\cref{cor:exact} preserves the answers and the degree. Restricting
a proposed analytic $V$ to the polynomial graph of $G$, with the
other coordinates zero, would give the excluded function for $G$.
\end{proof}

\subsection{Preserving a unique equilibrium at low degrees}

The quadratic and homogeneous cubic reductions both preserve
uniqueness of the equilibrium. For the cubic reduction the key
point is to exclude equilibria off the image of the monomial map.

\begin{corollary}\label[corollary]{cor:iso-degree}
In all sufficiently large fixed dimensions, with zero as the only
equilibrium, LS for rational polynomial fields is
$\Pi^0_3$-complete at every fixed exact degree $d\ge2$.
For rational homogeneous polynomial fields with the same
restriction, LS is $\Sigma^0_2$-complete at every fixed odd
degree $d\ge3$.
\end{corollary}

\begin{proof}
For general fields take the four-dimensional family of
\cref{thm:four-ls} at a single sufficiently high degree $D$,
with zero first jet and no other equilibrium. By
\cref{thm:lift} its quadratic lift preserves LS. At an equilibrium
\eqref{eq:centered} gives $C=0$ and $f(x)=0$, so the lifted
state is zero. For $d>2$ add $\dot v=-v+x_1^d$. At equilibrium
$v=0$, and on any interval from zero on which $|x_1|\le\delta$
we have $|v(t)|\le |v(0)|+\delta^d$. Thus LS passes to the
larger system, and projection gives the converse. Independent
linear sinks supply all larger dimensions.

For the homogeneous assertion start with the four-dimensional
family in \cref{thm:iso-hom} at a fixed odd degree $2k+1$.
Here one could also start with \cref{thm:hom-four}\textup{(i)}
and apply Korda's rotation \cite[Lemma~7.1]{Korda2026}, since
we now allow the dimension to increase.
Apply the cubic reduction of
\cite[Theorem~2.4]{SLL2026}, which preserves LS. We use the
notation of \cite[Sec.~5]{SLL2026} to check uniqueness.
Suppose its cubic field $H$ has a nonzero zero. By scaling,
take such a zero $y$ on the sphere $Q(y)=1$. Both the radial
rate $a_H(y)$ and the angular field $Y_H(y)$ vanish.
By \cite[Lemma~5.9]{SLL2026}, $a_H<-1$ outside the region
$W\le\eta$, and inside it $W$ decays exponentially along the
angular flow. The angular orbit of $y$ is constant, so $W(y)=0$.

By \cite[Lemma~5.3]{SLL2026} this gives $y=\pm\nu_k(u)$ for a
unit vector $u$, where $\nu_k$ lists all degree-$k$ monomials.
The gradient of the sum of squares $W$ vanishes at $y$. Thus
the correction to the cubic field vanishes there and
\cite[Eq.~(5.16)]{SLL2026} gives
\[
                 0=H(y)=\pm D\nu_k(u)F(u).
\]
The derivative is injective. Choose $i$ with $u_i\ne0$.
For a vector in its kernel, the derivative of $x_i^k$ forces
component $i$ to vanish. The derivatives of $x_i^{k-1}x_j$
then force every other component to vanish. Hence $F(u)=0$,
contrary to the choice of the source family.

Append independent cubic sinks $\dot z=-z^3$ to attain any
larger dimension. Multiplying the resulting cubic field by
$(|x|^2)^{(d-3)/2}$ in the full space preserves its zero set
and its angular field and radial rate on the unit sphere.
It therefore preserves LS. In both reductions the dimension
threshold is independent of the target degree. The upper bounds
are those of \cref{thm:upper}.
\end{proof}

Together with \cref{cor:exact}, this gives all three entries
in the general row of \cref{tab:poly} with a unique equilibrium.
The LS argument uses only the local and equilibrium assertions
of the quadratic lift. We impose no bound on forward orbits
in \cref{cor:iso-degree}.

\section{Analytic inputs and the endpoint of the growth bound}\label{sec:analytic}

Polynomial lists already attain the three upper bounds from
dimension four onward. We first show that excluding all
polynomials from the analytic inputs leaves the classifications
unchanged. We then prove the last two rows of \cref{tab:analytic}.

\subsection{Excluding polynomials}

\begin{corollary}\label[corollary]{cor:entire}
For every fixed $n\ge4$, LS, LAS and GAS for entire Taylor programs
on $\R^n$ are respectively $\Pi^0_3$-, $\Sigma^0_3$- and
$\Pi^0_2$-complete. The two local results hold for local Taylor
programs as well. In all cases hardness persists for nonpolynomial
fields with a prescribed number of vanishing derivatives at zero.
We can require zero to be the only equilibrium in all
three reductions.
The entire fields can be globally Lipschitz, with the boundedness
of \cref{thm:four-ls} for LS and all the promises of
\cref{thm:four-las} for the attraction problems.
\end{corollary}

\begin{proof}
Given any field $F$ in the two polynomial reductions, use
\[
                       \widetilde F(x)=e^{-|x|^2}F(x).
\]
The exponential series gives exact rational coefficients, and
the polynomial with absolute coefficients times $e^{nR^2}$
bounds the absolute series on a polydisk of radius $R$. A bound
at $2R$ gives an effective tail at $R$. The field is nonzero
and tends to zero at infinity, so it is nonpolynomial. Its first
derivatives are bounded. All the original forward orbits are
bounded, so the time multiplier on each has a positive lower
bound. Both parametrizations traverse the same forward orbit
and their times tend to infinity together.
The multiplier never vanishes, so the two fields also
have the same equilibria. This preserves the
three answers and the stated promises. Use \cref{thm:upper}
for the upper bounds.
\end{proof}

The direct analytic constructions in
\cref{sec:analytic-ls,sec:analytic-las} give additional information.
The first uses resonance to prove the LS lower bound from dimension
five onward independently of the single-fold theorem. The second
makes each missing integer furnish a periodic orbit. It proves that
even under \eqref{eq:four-growth} with $K>1$ and a unique equilibrium,
the existence of a neighborhood containing no nonconstant periodic
orbit is $\Sigma^0_3$-complete in every dimension at least five.

\subsection{When the norm never increases}

We have seen that every fixed $K>1$ permits the full complexity of
LAS and GAS in dimension four. At $K=1$ the estimate
\eqref{eq:four-growth} applies afresh at each point of the orbit,
so $V(x)=|x|^2$ is nonincreasing. In particular LS is automatic.
The two input models now give different answers even in high
dimensions.

Gerbet and R\"obenack \cite{GerbetRobenack2022} use successive
Lie derivatives to compute the largest invariant subset of
$\{\dot V=0\}$ in LaSalle's invariance principle for polynomial
systems. Here $V$ is the squared norm, so each nonzero point
of this set starts an orbit of constant positive radius.
The resulting tests for attraction are therefore necessary
as well as sufficient.

\begin{proposition}\label[proposition]{prop:poly-one}
In every dimension, LAS and GAS are decidable for rational polynomial
lists under \eqref{eq:four-growth} with $K=1$.
\end{proposition}

\begin{proof}
Put $P_0=V$ and $P_{i+1}=\nabla P_i\cdot F$. The ascending chain
of ideals $(P_1,\dots,P_k)$ in $\Q[x_1,\dots,x_n]$ stabilizes by
the Hilbert basis theorem. Find $k\ge1$ and polynomial multipliers
$A_i$ with
\[
                        P_{k+1}=\sum_{i=1}^k A_iP_i .
\]
For example, enumerate pairs of $k$ and a degree bound for the $A_i$
and solve the corresponding rational linear systems.

Let $Z$ be the common real zero set of $P_1,\dots,P_k$. Along a
solution their values solve a homogeneous linear system with
continuous coefficients. Hence $Z$ is invariant and the radius
is constant on every orbit in $Z$. Conversely, constant radius
forces every $P_i$, $i\ge1$, to vanish along the orbit.

Every orbit stays in a compact ball and its radius has a limit.
Each accumulation point at infinite time starts a trajectory
of that constant limiting radius by continuous dependence, and
thus belongs to $Z$. Consequently LAS is equivalent to zero being
isolated in $Z$, and GAS to $Z=\{0\}$. Real quantifier elimination
decides both conditions.
\end{proof}

For analytic fields the Lie derivatives need not be polynomials.
A finite certificate for LAS is still available on positive instances.

\begin{proposition}\label[proposition]{prop:alas-one}
Fix $n\ge2$. For entire Taylor programs on $\R^n$ with zero as the
unique equilibrium and all forward solutions satisfying
\eqref{eq:four-growth} for $K=1$, LAS is $\Sigma^0_1$-complete.
\end{proposition}

\begin{proof}
Write $f$ for the field and $V(x)=\|x\|^2$. Suppose LAS holds.
Analytic dependence on initial data over the compact time interval
$[0,1]$ gives an analytic germ
\[
 U(x)=\int_0^1 V(\Phi_t(x))\,dt,\qquad
 \nabla U(x)\cdot f(x)=V(\Phi_1(x))-V(x).
\]
Indeed the flow extends holomorphically in the initial point on
a common complex neighborhood of the stationary solution over this
interval. The derivative formula follows by translating the interval
of integration. Near zero, $U$ is positive off zero and its derivative
along the field is strictly negative there. Equality at a nonzero
point would imply constancy of $V$ on the first time interval by
monotonicity, hence for all forward time by real analyticity along
the trajectory. This contradicts attraction.

By the local \L{}ojasiewicz inequality at an isolated zero
\cite[Theorem~1.1]{Krasinski2007}, both $U$ and $-\nabla U\cdot f$
dominate $a\|x\|^{2m}$ near zero for some $a>0$ and integer $m\ge1$.
We can increase the two exponents to a common even integer on a ball
of radius less than one. For the Taylor truncations $P$ of $U$ and
$f_{2m}$ of $f$ through degree $2m$ we have
\[
 U-P=O(\|x\|^{2m+1}),\qquad
 \nabla U\cdot f-\nabla P\cdot f_{2m}=O(\|x\|^{2m+1}),
\]
since $f(x)=O(\|x\|)$. Thus both lower bounds hold for the
truncations on a smaller ball with $a/2$ in place of $a$.

Search over $m\ge1$ for a polynomial $P$ of degree at most $2m$,
with $P(0)=0$, and numbers $a,r>0$ such that for $\|x\|\le r$,
\[
 P(x)\ge a\|x\|^{2m},\qquad
 -\nabla P(x)\cdot f_{2m}(x)\ge a\|x\|^{2m}.
\]
For each $m$ real quantifier elimination decides this test, with
the real coefficients of $P$ quantified and the coefficients of
$f_{2m}$ supplied exactly. A successful test gives a strict Lyapunov
function for $f$ on a smaller ball, since replacing $f_{2m}$ by $f$
changes the derivative by $O(\|x\|^{2m+1})$. This semidecides LAS.

For hardness use $\dot z=iz$ on one complex coordinate and
$\dot u=-u$ on the remaining real coordinates. If the input machine
halts at stage $j\ge1$, add $-z|z|^{2j}/j!$ to the first equation.
Simulation through degree $m$ supplies all coefficients through
that degree, and the exponential series gives effective absolute
tails on every polydisk. Zero is always the unique equilibrium and
the norm never increases. The $z$ radius tends to zero precisely
in the halting case for each nonzero initial $z$. Thus LAS holds
exactly on halting.
\end{proof}

\begin{proposition}\label[proposition]{prop:analytic-one-gas}
In every fixed dimension $n\ge2$, GAS is $\Pi^0_2$-complete for
entire Taylor programs satisfying \eqref{eq:four-growth} with $K=1$
and having zero as the unique equilibrium. Hardness holds even
when the linearization is asymptotically stable.
\end{proposition}

\begin{proof}
We construct an entire function $H_e$ with $H_e(0)=1$,
nonnegative on the positive real axis, whose positive zeros
are exactly $m\ge1$ with $m-1\notin W_e$. Let $t_m\ge1$ be the
stage at which $m-1$ first appears in $W_e$, if it appears. Set
\[
 H_e(s)=\prod_{m\ge1}\left[\left(1-(s/m)^m\right)^2+E_m(s)\right],
 \qquad
 E_m(s)=
 \begin{cases}
 (s/(m+t_m))^{2(m+t_m)} & \text{if }t_m\text{ exists},\\
 0 & \text{otherwise}.
 \end{cases}
\]
Only the first $j$ factors and stages can affect coefficients through
degree $j$, so these coefficients are uniformly computable rationals.
In the absolute coefficient norm $\sum_k |a_k|R^k$, the difference
of the $m$th factor from one is bounded by $2^{1-m}+2^{1-2m}$
for $m\ge2R$. In the finitely many earlier factors the added term
has norm at most $e^{2R}$, since $(R/h)^h\le e^R$ for $h\ge1$.
Writing $a_m$ for the norm of the $m$th difference, we can
bound all partial products by $\exp(\sum_m a_m)$ and their tails
by telescoping. Thus the product converges in each norm with a
computable upper bound. The bound at $2R$ gives an effective
coefficient tail at $R$.
Absolute summability of the differences from one also shows that
the product can vanish only when a factor does. This gives the
claimed positive zeros.

For $z\in\C$ and $u\in\R^{n-2}$ put
\[
               \dot z=(i-H_e(|z|^2))z,\qquad \dot u=-u .
\]
Substitution of $|z|^2$ uses the absolute series bound for $H_e$
at $2R^2$ on a polydisk of radius $R$. The imaginary part of the
multiplier precludes a nonzero equilibrium, and $H_e(0)=1$ gives
the linearization. Since
\[
       \frac{d}{dt}|z|^2=-2|z|^2 H_e(|z|^2)\le0 ,
\]
all forward solutions exist and the norm never increases. A positive
zero of $H_e$ gives an invariant circle at $u=0$. If there is none,
every radius tends to zero. Thus GAS is equivalent to $W_e=\N$. Apply \cref{thm:upper} for membership.
\end{proof}

\section{Certificate searches and open questions}\label{sec:discussion}

Could a search that certifies only LAS succeed on every GAS input?
The answer follows from the fact that one family realizes both
reductions in \cref{thm:four-las}.

\begin{corollary}\label[corollary]{cor:las-certificates}
Fix $K>1$ and $k\in\N$. There is a degree $d_0$ such that the
following holds for every fixed $n\ge4$ and $d\ge d_0$.
Consider rational polynomial fields on $\R^n$ of exact degree $d$
with zero as their unique equilibrium, $DF(0)=0$ and vanishing
$k$-jet at zero. Require all forward solutions to exist and satisfy
\eqref{eq:four-growth}. On this class, every $\Sigma^0_2$ predicate
on polynomial list codes that implies LAS fails on some GAS input.
In particular, every sound, uniformly semidecidable search for LAS
certificates misses a GAS input in the class.
\end{corollary}

\begin{proof}
Whenever $j$ enters $W_e$, enumerate $0,\ldots,j$. This gives a
computable map $g$ such that
\[
 W_{g(e)}=\{i\in\N:\text{some }j\in W_e\text{ satisfies }i\le j\}.
\]
This set is finite if $W_e$ is finite and equals $\N$ otherwise.
Thus \eqref{eq:four-missing} gives
\[
 \LAS(F_{g(e)})\ \Longleftrightarrow\ W_e\text{ is infinite}
 \ \Longleftrightarrow\ \GAS(F_{g(e)}).
\]
If the predicate accepted every GAS input, applying it to the
computable list for $F_{g(e)}$ would define infinitude by a
$\Sigma^0_2$ formula. By \eqref{eq:indices}, infinitude is
$\Pi^0_2$-complete, contradicting strictness of the hierarchy
\cite[Corollary~16.9]{Marks2024}. For the last assertion, if
$V(i,s)$ is a c.e.\ relation verifying certificate $s$ for list $i$,
then $\exists s\,V(i,s)$ is c.e.\ and hence $\Sigma^0_2$.
\end{proof}

For example, the search may enumerate Lyapunov function templates
with real parameters if it can uniformly semidecide feasibility.
The missed field may depend on the search and may admit a Lyapunov
function outside the chosen family.

For homogeneous polynomial fields such a search can certify every
GAS input. By the converse theorem of Ahmadi and El Khadir
\cite[Theorem~3.1]{AhmadiElKhadir2020}, it suffices to try
$V(x)=p(x)/|x|^{2r}$ for $x\ne0$, with $r\in\N$ and $p$
homogeneous of degree $2r+2$. For each $r$, real quantifier
elimination decides whether some coefficients of $p$ make
$V>0$ and $\nabla V\cdot F<0$ on the unit sphere
\cite[Proposition~4.4]{SLL2026}.

One can also fix the field and ask which Lyapunov functions it
admits. Ahmadi and El Khadir \cite[Theorem~1]{AhmadiElKhadir2018}
gave a planar GAS polynomial field with no local analytic
Lyapunov function. The homogeneous cubic of Liu and Fitzsimmons
\cite[Theorem~II.2]{LF2026} excludes even a local analytic
positive definite function with nonpositive orbital derivative.
We use this cubic in \cref{cor:no-weak}.

\paragraph{What happens in three dimensions?}
Four variables suffice for both local problems, and two do not.
Does LS attain $\Pi^0_3$-completeness
in dimension three? Does LAS attain $\Sigma^0_3$-completeness there?
A positive answer for rational polynomial lists would also answer
the corresponding analytic question.

The roles of the four variables differ in the two proofs.
In \cref{sec:four-ls} one pair gives a clock and a fixed small
parameter. The second pair gives a radial response and a phase
for testing integer solutions. In \cref{sec:four-las} one variable
controls the radius and two transverse coordinates store the stacks.
The last coordinate records progress along an edge. Neither argument
decides whether three variables suffice. For polynomial GAS even
the planar problem remains open.

\paragraph{How do the degree and dimension bounds interact?}
For each exact degree $d\ge2$, what is the least dimension in which
a rational polynomial field can attain each of the complexities
in \cref{thm:main}? In particular, do the three thresholds coincide
for quadratic fields? The proofs for dimension four use high powers
in both reductions. The quadratic lift uses additional coordinates
for monomials, with a dimension that grows with the degree.

For homogeneous cubics in dimension four, do the classifications
in \cref{thm:hom-four} hold? In particular, is LS at an isolated
zero already $\Sigma^0_2$-complete there?
\Cref{thm:iso-hom} keeps four variables at the cost of a high
degree. The cubic reduction in \cref{cor:iso-degree} preserves
uniqueness but increases the dimension.

For homogeneous LS the remaining nonlinear degree in sufficiently
large dimension is two. The quartic construction in
\eqref{eq:pls-four-rot} and \eqref{eq:pls-four-rate} uses cubic
rotation frequencies to test quadratic equations and linear
observations in the equations for $u,w$. Neither step fits a
homogeneous quadratic field. Is LS for homogeneous quadratics
decidable in every fixed dimension?

\paragraph{Which promises admit finite certificates?}
In the proof of \cref{prop:alas-one}, we can replace the squared
norm by any local positive definite analytic function $V$ with
$V(0)=0$ and $\nabla V\cdot F\le0$. On LAS instances, stability
keeps all sufficiently small trajectories in the domain of $V$.
The time average then gives a strict analytic Lyapunov function
near zero. The search uses only the jets of $F$, so it semidecides
LAS under the promise that every positive instance admits such a
$V$, even when $V$ is not supplied. In \cref{cor:no-weak} every
field lacks such a function. Which other restrictions give finite
certificates on all positive instances?

\section*{Formal verification}

The Lean~4 formalization covers all the results in the
paper. For the two families in \cref{prop:iso-rotations}, it
verifies the computation of the rational coefficients, the
uniqueness of the equilibrium and the bounds on trajectories
for both positive and negative instances.

The repository at
\mbox{\url{https://github.com/j49liu/computational-complexity-of-stability}}
contains the proofs and instructions for reproducing the checks.
The axiom audit with Lean~4.34.1 found
only propositional extensionality, classical choice and soundness
of quotients.

Some proofs use different constructions. For example, the clock
in the Lean proof of \cref{lem:interpreter} uses a primitive
recursive upper bound on the time to print each machine table
in place of the running time in \eqref{eq:interpreter-time}.
The resulting clock still increases strictly with $n$ and gives
the polynomial bound on epoch length in part~(iii) of the lemma.
\Cref{sec:poly-ls} explains why the formal proof of \cref{thm:hom-ls}
uses a larger dimension for the cubic reduction.
For the even-degree obstruction in \cref{thm:iso-hom},
Lean proves the parity argument by subdividing a cross-polytope.
The homogeneous part of \cref{cor:iso-degree} uses a rotation
on a sphere followed by the tensor lift of \cref{sec:poly-ls}.
The theorem guide describes these differences and the choice
of phases in the proof of \cref{lem:iso-tests}.

\paragraph{Use of AI.}
OpenAI Codex assisted with literature review, mathematical
development, proof checking and drafting. Its contributions
included the four-dimensional reductions, the reversible
interpreter, the transport and approximation arguments, the
quadratic lift and the direct analytic constructions.
These contributions include the arithmetic tests and
the two rotations used in \cref{app:isolation}.
Codex also assisted with the Lean formalization.

\appendix
\section{A reversible interpreter with length-preserving transfers}
\label[appendix]{app:interpreter}

We prove \cref{lem:interpreter} of \cref{sec:four-las}. The main
difficulty is that the flow can enter the simulation at any state,
with arbitrary data on both stacks. We first obtain a machine for
which an infinite run from \emph{any} starting configuration certifies
that an integer is missing. We then make one step reversible and
implement it by an epoch of a fixed finite graph. The graph checks
its data anew in each epoch. It exposes two lengths to the flow
without passing either length through the finite control.

\subsection{A machine with an infinite run exactly for a missing integer}

Call a configuration \emph{immortal} if its forward computation never
halts. We need a uniform reduction to the existence of such a
configuration, with no restriction on the initial tape or state.
This is the form of the immortality problem of Hooper
\cite{Hooper1966}. We specify the reduction because undecidability
alone would not give the uniformity we need.

\begin{lemma}\label[lemma]{lem:interpreter-compiler}
There is an algorithm that, given $j,n\in\N$, writes the transition
table of a deterministic single-tape machine $M(j,n)$ with binary
alphabet and tape indexed by $\Z$. The machine has an immortal
configuration if and only if $n\notin W_j$.
\end{lemma}

\begin{proof}
Start with a Turing computation that halts exactly when $n\in W_j$.
By \cite[Lemmas~2.4 and~3.7]{Dudenhefner2023} we obtain a
one-counter program $P$ with this halting condition from $(0,1)$.
Use the two-stack machine in the mechanization
\cite{DudenhefnerCoq} of \cite[Lemma~4.16]{Dudenhefner2023}.
Its rules replace a pair of specified binary prefixes by a pair of
the same total length, change the state, and optionally exchange the
two resulting stacks. We keep only the states in the finite list
of rules, since every other state is terminal.

We use the following properties proved in \texttt{CM1\_to\_SMX.v}.
The theorem \texttt{deterministic\_M} gives determinism. The theorem
\texttt{length\_preserving\_M} gives the length condition.
If $P$ halts, the theorem
\texttt{uniform\_termination} gives one bound on the number of steps
to a terminal configuration from \emph{every} pair of finite stacks
and every state. Determinism makes this a bound on all runs.
This stronger property is essential because a bound on the number
of distinct reachable configurations would allow a cycle. If $P$
does not halt, \texttt{bounded\_M\_to\_terminating\_P} rules out
even a uniform bound on the number of reachable configurations.
In particular there are arbitrarily long finite runs.

Each finite run extends for the same number of steps after appending
arbitrary infinite tails. Conversely, a fixed finite segment on
infinite stacks reads only finitely many initial letters and so can
be executed on sufficiently long finite stacks. This also gives
determinism on infinite stacks, by testing two applicable rules on
arbitrarily long truncations. The sets of starts admitting at least
$k$ steps are closed in the compact product of the finite state set
and the two binary word spaces. Indeed each such test depends on
finite prefixes. Thus there is an infinite run on infinite stacks
exactly when $P$ does not halt.

Represent the stacks on the two sides of a tape cut, with the top
letters adjacent to the cut. A rule rewrites a bounded window and
moves the cut within it. One orientation bit identifies the side
of the first stack and is toggled on exchange. With the head at
the first cell to the right of the cut, a finite chain of tests,
writes and moves implements the rule and returns the head to the
corresponding position at the new cut. The window bound is fixed
for this table, so the intermediate control can be acyclic. If
several rules apply, choose the first in the list. They give the
same successor. If no rule applies, halt. Every start inside an
instruction halts or reaches an instruction boundary in a bounded
number of moves. At a boundary both orientations and all binary
tapes represent legitimate stack configurations. This gives the
claimed machine, including the assertion about arbitrary starts.
\end{proof}

Fix this compiler and let $c(j,i)$ be its running time, including
writing the whole table, with states and rules numbered consecutively.
Define
\begin{equation}\label{eq:interpreter-time}
             C(j,n)=j+n+11+\sum_{i=0}^n c(j,i).
\end{equation}
This function is strictly increasing in $n$ and exceeds $j+n+10$.
From unary $j,T$ we can check $T=C(j,n)$ and recover $n$ and
$M(j,n)$ in time polynomial in $j+T+1$. Run the compiler on
$i=0,\ldots,T$ in order, allowing at most $T$ steps on each
input. Stop at equality, or reject as soon as a cutoff is exceeded
or the partial value of \eqref{eq:interpreter-time} exceeds $T$.
On success $j<T$ and the explicit table has length at most $T$.
This padding puts no complexity assumption on the compiler.

\subsection{Reversing a step with three tape cells}

For the connection between reversibility and immortality see
\cite{KariOllinger2008}. We give the construction with the local
information needed to move the cut. Write a configuration of
$M(j,n)$ as $v=(q,x)$, with the scanned cell at zero and
$x\in\{0,1\}^{\Z}$. A rule $i=(q,a,q',a',d)$ reads $a$, writes
$a'$, changes state to $q'$ and moves the head by
$d\in\{-1,0,1\}$, recentering the tape.

Draw a directed edge from each nonterminal configuration to its
successor. Call the ends of each edge its \emph{ports}, keeping
them distinct even for a loop. Give every configuration a port $o$
for its outgoing edge, using a dummy port if it is terminal.
At $(q,x)$ the other ports are indexed by all rules with target
state $q$ whose written letter equals $x_{-d}$ for that rule's
displacement $d$. Each determines one predecessor by moving back
and restoring the old letter. Order the ports cyclically, with $o$
first and the rule numbers in increasing order. The state and
$(x_{-1},x_0,x_1)$ determine this list.

The reversible system stores a current port $p$ at $v$. Check its
presence, take the next port in the cyclic order and cross that
edge to its opposite port. Stop if the chosen exit is dummy.
To invert a step, cross back along the arrival port and take the
preceding port in the cyclic order there. No step arrives at a
dummy port. A step changes at most one of the three cells before
recentering. Define the \emph{arrival displacement} $\Delta(v,p)$
to be $d$ at the port of a predecessor rule with displacement $d$,
the negative of the current rule's displacement at a genuine
outgoing port, and zero at a dummy port. The displacement taken
in a step is exactly the arrival displacement at its end.

If $M(j,n)$ has an immortal configuration, all configurations in
its undirected component are immortal because the two ends of each
edge have the same halting behavior. There are no dummy ports on
this component. Both the cyclic turn and the crossing permute its
ports, so the reversible system has a bi-infinite run.

Conversely, if every configuration halts, the halting times have a
common bound by compactness, using the closed sets of configurations
admitting at least $k$ steps. Each undirected component has a unique
terminal vertex, since the two ends of any edge reach the same
terminal vertex. The component is finite by the depth bound and
the finite bound on the number of predecessors. It is a tree since
it has one fewer edge than vertices. Attach a leaf at the dummy
port of its root. On any finite tree with at least one edge the
turn followed by the crossing is a single cycle on the ports.
This holds for one edge, and adding a leaf replaces one transition
by three, inserting a visit to the leaf and a return to the new
port at its neighbor. Stopping at the dummy exit breaks this
cycle. Consequently no initial port gives an infinite forward run.

\subsection{Reversible operations on finite words}

We first allow a fixed finite number of \emph{logical} stacks.
Each holds a finite word above its own bottom symbol. A logical
step pushes one letter, pops a specified top letter, or is idle.
If a state has several outgoing steps, they must pop distinct
letters from one stack. If it has several incoming steps, they
must push distinct letters onto one stack. These two conditions
interchange on reversal, with pushes and pops interchanged.
Subroutines have private states, an entrance with no incoming step
and an exit with no outgoing step. A single idle step joins one
exit to the next entrance. A failed test has no continuation.

\begin{lemma}\label[lemma]{lem:interpreter-words}
Let $f$ be a partial injection on fixed-size tuples of finite words,
with algorithms for $f$ and its inverse on the image. Suppose the
forward algorithm checks its domain before reporting success.
There is a logical program satisfying the two local conditions
which replaces $X$ by $f(X)$ and restores all initially empty
work stacks. On successful inputs its time and space are polynomial
in the word lengths and the running times of the two algorithms.
\end{lemma}

\begin{proof}
First implement the forward algorithm deterministically. Two stacks
represent a work tape, with the head at the cut. Move letters
between them and supply blanks when a bottom symbol is reached.
One can test a symbol by popping and restoring it. Thus all choices
can be made by pops of distinct letters from one stack. Use one
success state. To make the computation reversible, send each
primitive step to its own intermediate state and enter the old
target by pushing the step number on a history stack. The incoming
condition now holds at every merge.

On success copy each result word to an empty stack. For clarity,
push a fresh marker on a scratch stack, then pop the result letters
onto it until the result bottom is popped. This loop is entered by
the marker push and reentered by distinct data pushes. Restore the
bottom to enter a second loop. Pop the scratch letters, pushing
each onto the copy stack and then onto the result stack. These
last pushes and the restored bottom are distinct entries to the
second loop. Exit by popping the scratch marker. All intermediate
states remembering a letter are private to that letter. The copy
has the original order.

Run the logged computation backwards, erasing its history and
restoring its inputs. With empty words denoted by $\varnothing$,
this implements $(X,\varnothing)\mapsto(X,f(X))$. Now run the
analogous clean computation for $f^{-1}$ backwards with the roles
interchanged. On this pair it leaves $(\varnothing,f(X))$.
Transfer the output to the designated stacks by two transfers
through scratch stacks to preserve order. The same marker and
bottom rules implement these transfers. The log costs a constant
number of steps per primitive step and each copy or transfer is
linear in the word length. This proves the bounds.
\end{proof}

\subsection{Implementing logical operations by transfers}

The two \emph{physical} stacks of \cref{lem:interpreter} are the
halves of a bi-infinite tape at a cut. A right transfer crosses
one cell to the right, reading its letter and writing a prescribed
letter. Thus it pops the right stack and pushes the left stack.
A left transfer acts in the opposite direction. At a branch all
transfers must read distinct letters in the same direction, and
at a merge all must write distinct letters in the same direction.
Reversing an edge interchanges its read and written letters and
its direction. Thus a fresh inverse copy of a subroutine satisfies
the same local conditions.

Store the logical stacks in a finite block
\[
                   \mathtt a\ C_1\cdots C_\ell\ \mathtt b .
\]
The endpoint markers and the columns belong to disjoint alphabets.
Each column is one physical letter with a track for each logical
stack. On each track the occupied slots, starting with the bottom
symbol, occur consecutively from the left, followed by blank slots.
The last occupied slot is the top. A bottom symbol may be temporarily
popped and restored. Between instructions the cut is just before
$\mathtt a$ and each track must have a spare blank. There is no
bound on $\ell$ in the control.

For a push on a given track, cross $\mathtt a$ to the right and
scan right over columns occupied on that track. Write each letter
unchanged. The marker and the occupied columns give distinct writes
into the scan state. On the first blank on that track, cross its
column to the right and insert the new letter, preserving all
other tracks. This is the exit from the scan loop.

For a pop, make the same access scan, but cross the first blank
column unchanged to the right and immediately back to the left.
The intermediate state can be shared since the possible columns
give distinct writes into it and distinct reads out of it. The
cut is now just after the last occupied slot. Cross that column
to the left, replacing the specified letter by a blank and
preserving the other tracks. No pop can cross $\mathtt a$.

After the central transfer of a push, run the pop access scan
backwards. This first checks the next blank by crossing it and
returning, then scans left over occupied columns and $\mathtt a$.
If the push filled the last free slot the blank check encounters
$\mathtt b$ and stops. After the central transfer of a pop, run
the push access scan backwards over the remaining occupied columns
and $\mathtt a$. At the start of this return scan the erased
column writes a blank on the selected track, distinct from all
occupied columns written by the loop.

For several possible pops, share the access scan and use private
return scans. The central transfers read distinct columns. For
several possible pushes into a state, use private access scans and
share the return scan. The central transfers write distinct columns,
since their inserted letters differ and the other tracks are
preserved. For a single pop the erased letter is fixed, so distinct
input columns still give distinct writes. A single push also
preserves this distinction. Logical idle steps remain idle. Thus
all local conditions hold, and each logical step costs $O(\ell+1)$
physical steps.

\subsection{Moving the block with the simulated head}

At the entry to an epoch the block lies between the nearest left
neighbor and the scanned cell of the simulated binary tape. Its
left marker is now $\mathtt a_\Delta$, with
$\Delta\in\{-1,0,1\}$. The cut lies just before this marker.
Column $C_1$ contains the bottom symbols. One track contains a
nonempty header $H(j,T,q,p)$ in a fixed unambiguous format, with
unary $j,T$ and the state and port numbers. All other tracks,
including a track reserved for a token, are blank above their
bottoms. At least one completely blank column precedes $\mathtt b$.

\paragraph{Checking the block.}
Scan right, requiring in order a direction marker, the bottom
column, a nonempty run of header columns, a nonempty run of blank
columns, and the right marker. Use disjoint physical alphabets for
the different markers, binary tape letters and columns. Tag the
first header column temporarily, preserving its data. Its write
enters the header loop, which reads and writes only untagged
header columns on subsequent iterations. Tag the first blank in
the same way on entering the blank loop. The two loops exit by
reading a blank and the right marker, respectively. The forward
scan accepts no preexisting tags. Its inverse in fresh states
removes the tags and restores the cut. This test excludes foreign
workspace letters, gaps in the header and occupied work tracks.
An unterminated scan cannot report success.

\paragraph{Packing three cells.}
We use two reversible packings, with different positions of the
block in the same window. Read the direction marker and take $h$
binary letters on the left and $3-h$ on the right, where
\[
           h=1\quad\text{for input packing},\qquad
           h=1+\Delta\quad\text{for output packing}.
\]
Let $P,Q$ be these words in order of proximity to the block.
Each packing replaces the window of length $\ell+5$ by
\[
             \mathtt a\ C_1\cdots C_\ell\ \mathtt b\
                       \mathtt J\mathtt J\mathtt J ,
\]
with the cut at its left end. The only column change inserts
$Z_{\Delta,P,Q}$ in the blank token track of $C_2$. This token
has finitely many possible values. The filler $\mathtt J$ is
distinct from the block letters.

\begin{enumerate}
\item Cross $\mathtt a_\Delta$ to the right, remember $\Delta$,
and cross back writing $\mathtt a$. Cross $h$ binary cells to
the left, writing fillers and remembering their letters. Return
right over the fillers, then scan across the block through
$\mathtt b$. The write of $\mathtt a$ enters the column loop.
Cross $3-h$ binary cells to the right, writing fillers and
remembering these letters too. Return left over the new fillers
to the cut just after $\mathtt b$. Keep distinct states for
different data throughout these steps.

\item Slide the block left once for each of the $h$ left fillers.
For one slide cross $\mathtt b$ to the left, writing a filler
and carrying $\mathtt b$ in the control. Continue left over
columns, writing the carried letter and carrying the one just
read. At a state carrying a given column, the incoming writes
distinguish all previous carries. The initial carry $\mathtt b$
cannot arise in the loop. On reading $\mathtt a$ write the old
carry and carry $\mathtt a$. Cross the left filler and write
$\mathtt a$. The cut is now just before the shifted block.
Scan right through the block again before a further slide.
For $h=0$ simply scan left across the unchanged block. Use
separate states for the bounded count and the data remembered.

\item From the common position before the block, cross $\mathtt a$
and $C_1$, then cross $C_2$ inserting $Z_{\Delta,P,Q}$ and
retaining all other tracks. The distinct writes merge the control
copies reversibly. Cross back over these three cells unchanged.
\end{enumerate}

Each packing costs $O(\ell+1)$ transfers. The inverse of the output
packing places the left marker $1+\Delta$ cells after the left
end of the window. The input marker was one cell after that end.
Thus unpacking with a new arrival displacement moves the entire
block by that displacement.

\paragraph{Updating the record.}
The packed record consists of the header and the token. Verify
the syntax, \eqref{eq:interpreter-time}, the state and the port.
With $\operatorname{rev}$ denoting reversal, the three letters in
their old left-to-right order are $\operatorname{rev}(P)Q$, with
$|P|=1$. Check that the recorded $\Delta$ is the arrival displacement
computed from these letters, the state and the port. Perform the
cyclic turn and crossing, rejecting a dummy exit. Write $d$ for
the displacement taken. Update the three letters at their old
absolute positions and split the resulting word as
$\operatorname{rev}(P')Q'$ with $|P'|=1+d$. Output the updated
header with the same $j,T$ and the token $Z_{d,P',Q'}$.

This transformation is injective. The output direction locates
the new scanned cell within the old window. At a predecessor port
undo the indexed rule. At an outgoing port use the actual forward
rule at the new scanned cell to return to the old configuration.
In each case this recovers the old exit port, state and three
letters. They determine the preceding port in the cyclic order
and the old $\Delta$, which was checked. The inverse can also
test all candidate states, ports, windows and direction letters
by forward evaluation. There are polynomially many candidates in
$T+1$ since the table length is at most $T$. Use
\cref{lem:interpreter-words} to perform the update inside the
block, then apply the inverse of the output packing. This restores
the exterior tape and the canonical block at the new cut, with
the prescribed change to the simulated tape.

\subsection{Inspecting the lengths and completing the simulation}

Before updating the packed record $X$, validate it by applying
\cref{lem:interpreter-words} to the identity restricted to valid
records. Then display a common word $U$ at $A$ and at $B$, in
that order, restoring $X$ after each display. Use distinct letters
$\mathtt E,\mathtt N$ and set
\[
                  U_A=\mathtt E^j,\qquad
                  U_B=\mathtt N^T\mathtt E^j .
\]
For either choice of $U$, map $X$ reversibly to one word on the
header track with every other track blank above its bottom. In
physical order from left to right, after the bottom column, put
\[
               S_L\ \operatorname{rev}(U)\ U\ S_R\ D(X).
\]
Here $D(X)$ is a uniquely decodable copy on a separate alphabet.
Tag the first letter of $U S_R$, tagging $S_R$ itself if $U$
is empty. This map and its inverse on the image take polynomial
time in $T+1$ by copying and checking the indicated format, so
\cref{lem:interpreter-words} applies. Assign digits $1,2$ to
the two untagged physical columns for $S_L,S_R$, respectively.

Scan right through the entire block, including $\mathtt b$, then
left across $\mathtt b$ and all untagged columns up to the tag.
The scan loops are entered by the endpoint markers, with distinct
column writes on subsequent iterations. Cross the tagged column
to the left and write its untagged version. Distinct possible tags
give distinct writes into a private exit state. Take one idle edge
to the inspection vertex and one idle edge out to a fresh inverse
copy of the whole display routine.

At the inspection the two stacks begin, top first, with $U S_L$
and $U S_R$. The rightward scan freshly pushed $S_L$ and the left
copy of $U$. All later pushes on the left have been undone by
matched pops in the leftward scan. That scan freshly pushed $S_R$
and the right copy of $U$. Thus \eqref{eq:display-scale} applies
even when the values before the pushes are arbitrary real codes
passing the graph tests.

\begin{proof}[Proof of \cref{lem:interpreter}]
Join the block check, input packing, validation, both displays
with their inverses, the record update, and inverse output packing.
Connect the exit to a private state by an idle edge. A single
distinguished idle edge from that state returns to the entry and
reports success. All subroutines use fixed finite alphabets and
private internal states. The local read and write conditions hold
even on arbitrary stacks. They persist under limits of executions
because each alternative branch or merge is distinguished by one
letter on the corresponding side of the cut.

Consider any execution with infinitely many successes. Discard
the prefix through its first success. Each subsequent complete
epoch checks the entire block before using its workspace.
A rejection, an endless scan, exhausted capacity or a blocked
inverse computation cannot give another success. Hence each epoch
performs the specified step, preserving $j,T$ and the slot count
$\ell$. The timing test gives one fixed $n$ with $T=C(j,n)$.
Every exterior cell touched by an epoch is checked to be binary
before its simulated value can be changed. Filling all initial
cells never touched with arbitrary binary letters therefore gives
a genuine tape for the entire forward run of the reversible
system. By its construction and \cref{lem:interpreter-compiler},
$n\notin W_j$. The inspection at $A$ in \cref{sec:four-las}
requires $j=e$, so this yields $n\notin W_e$ for the selected
input.

Conversely let $n\notin W_j$ and take the bi-infinite port
execution obtained from an immortal configuration of $M(j,n)$.
For this $T=C(j,n)$ the logical work per epoch and the maximum
stack heights are bounded by a fixed polynomial in $T+1$.
Indeed $j<T$, the table has length at most $T$, and the validation,
displays and update have polynomial costs in both directions,
including their histories. Choose $\ell$ polynomial in $T+1$
and larger than this height bound by at least three, uniformly
over all epochs. Each logical step costs $O(\ell+1)$ transfers,
and the remaining scans and slides cost $O(\ell+1)$ per routine.
This gives the required polynomial bound on the time between
successes. Place the canonical block with this same $\ell$ at
each successive cut of the bi-infinite execution. Each epoch
produces exactly the next such configuration, so the epochs
concatenate in both directions. The graph itself is independent
of $j,n,T$ and $\ell$.
\end{proof}

\subsection{A finite countdown for homogeneous stability}\label{app:countdown}

For the LS part of \cref{thm:hom-four} we need a finite computation
whose length in epochs records a member of $W_j$. Let $W_j[t]$
denote the elements enumerated by stage $t$.

\begin{lemma}\label[lemma]{lem:countdown}
There is a fixed graph as in \cref{cor:finite-chart} with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each complete epoch checks a header $(j,n,t,c)$ with
\[
                1\le c\le n,\qquad n-1\in W_j[t].
\]
It freshly displays the length $j$ at $A$ once, replaces $c$ by
$c-1$ and preserves $j,n,t$. Its transfer labels determine the
entire initial header.
\item If $n\ge1$ and $n-1\in W_j[t]$, there is a true execution of
$n$ consecutive complete epochs starting with $c=n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use a stationary block with the cut just before a single left
marker. Encode the header canonically, for instance by
$1^j\#1^n\#1^t\#1^c\#$ in a separate alphabet. Perform the full
block check above, through the right marker. It checks the bottom
column, the contiguous header, empty work tracks and at least
one blank column. Tag the first header column and the first blank
on the outward scan and erase both tags on the inverse scan.
A malformed block or an endless scan cannot pass. The outward
transfers read every header letter. Thus all symbolic realizations
of a path containing this epoch agree on its header.

Apply \cref{lem:interpreter-words} to the identity restricted to
valid headers, using bounded simulation through stage $t$.
Use the display routine above with $U=\mathtt E^j$, tagging $S_R$
itself when $j=0$. Both delimiters and both copies of $U$ are
freshly pushed. Restore the input by the inverse routine after
the private inspection at $A$.

Finally apply \cref{lem:interpreter-words} to the decrement on
the stated domain. The image satisfies $0\le c'<n$ with the same
membership test, and the inverse increments $c'$. Zero is a legal
output but fails the next validation. Join the routines in private
states by idle edges and return to entry along the single idle
success edge. The block stays in place and the work tracks are
restored. Insufficient space can only prevent completion. For
part \textup{(ii)}, choose one block long enough for all $n$ epochs,
including the histories, inverse displays and a spare blank.
\end{proof}

\section{An alternative analytic proof of LS by resonance}\label[appendix]{sec:analytic-ls}

This appendix gives a direct proof of the LS classification for
Taylor programs from dimension five onward. It needs no Diophantine
representation theorem. Its four-dimensional starting point has a
unique equilibrium and a complete flow.
The construction starts with two rotations. The initial radius of the first determines
which term of a power series resonates with the second. In four
dimensions this gives a test for finiteness of a c.e.\ set. A fifth
coordinate lets us prescribe the size of the excursion at each
resonance and test finiteness of every row of a c.e.\ array.

We use a complex coordinate for a pair of real coordinates. Conjugation,
real parts and squared moduli in the formulas below are operations on
these real coordinates. We complexify the resulting real components
when estimating Taylor tails.

\subsection{Two rotations}

Consider a slow rotation driving a linear oscillator of unit frequency.
An arbitrarily small nonzero coefficient in the forcing can cause an
unbounded response at the corresponding resonant radius.

\begin{proposition}\label[proposition]{prop:four-hard}
For entire Taylor programs on $\R^4$, LS is $\Sigma^0_2$-hard.
Hardness holds even for fields with complete flow and a unique
equilibrium.
\end{proposition}

\begin{proof}
We reduce the finiteness problem for $W_e$ to LS. Enumerate $W_e$
in stages $n\ge1$ with finitely many entries at each stage. Put
$a_n=2^{-n^2}$ if a new element enters at stage $n$ and $a_n=0$
otherwise. For $z,w\in\C$ consider
\begin{equation}\label{eq:four-rotations}
 \dot z=i|z|^2z,\qquad
 \dot w=iw+\sum_{n\ge1}a_nz^n .
\end{equation}
Finite simulation gives the exact rational coefficients. The majorant
$\sum_{n\ge1}2^{-n^2}(2R)^n$ gives effective absolute tails on every
polydisk of radius $R\ge1$ in the complexified real coordinates.

Put $r=|z(0)|$. Since $z(t)=z(0)e^{ir^2t}$, variation of constants
gives
\[
 e^{-it}w(t)=w(0)+\sum_{n\ge1} a_n z(0)^n
                  \int_0^t e^{i(nr^2-1)s}\,ds .
\]
The series converges uniformly on each bounded time interval, giving
existence in both time directions. At equilibrium the first equation
forces $z=0$ and the second then gives $w=0$.

If $W_e$ is finite, only finitely many $a_n$ are nonzero. For all
sufficiently small $r$ we have $nr^2\le1/2$ whenever $a_n\ne0$.
Then $|w(t)|\le |w(0)|+4\sum_n|a_n|r^n$ for all $t$, proving LS.

If $W_e$ is infinite, take arbitrarily large $N$ with $a_N\ne0$
and start at $z(0)=N^{-1/2}$, $w(0)=0$. The $N$th term is
$a_N r^N t$. All other terms together have modulus at most
$2N\sum_n|a_n|r^n$, since $|n/N-1|\ge1/N$ for $n\ne N$. Thus
unbounded solutions start arbitrarily close to zero, so LS fails.
\end{proof}

\subsection{Controlling the excursion at resonance}

In \eqref{eq:four-rotations} every resonance with a nonzero coefficient
violates any fixed bound on the response. To distinguish the rows of
an array we need excursions that become small as the row index increases.

\begin{theorem}\label{thm:analytic-ls}
Fix $n\ge5$. For entire Taylor programs on $\R^n$, LS is
$\Pi^0_3$-complete. For each prescribed $k\in\N$, hardness holds
for forward complete fields with rational Taylor coefficients
and a common $k$-jet at zero.
\end{theorem}

We prove the lower bound in dimension five. Fix the array $W_{e,j}$,
$j\ge1$, for the problem of finiteness of every row. Write each
positive integer uniquely as
\[
 n=2^{j-1}(2s+1),\qquad j=j(n)\ge1,\quad s\in\N.
\]
Call $n$ active if a new element enters $W_{e,j}$ at stage $s$.
Set $b_n=2^{-n^2}$ for active $n$ and zero otherwise. Thus a row is
infinite precisely when it has infinitely many active indices.

For $z,w\in\C$ and $y\in\R$ take
\begin{equation}\label{eq:five-rotations}
 \dot z=i|z|^2z,\qquad
 \dot w=(i-|w|^2)w,\qquad
 \dot y=\sum_{n\ge1} b_n\operatorname{Re}(z^n\bar w^2)\cos(j(n)y).
\end{equation}
The factor $\cos(jy)$ changes sign at intervals of length $\pi/j$.
We will show that the terms away from resonance cannot carry $y$
across a whole interval on which the resonant term opposes the motion.

Only indices $n\le d-2$ enter the last equation through degree $d$,
so finite simulation gives each coefficient exactly. On a polydisk
of radius $R\ge1$ the absolute coefficient sum of the $n$th term,
weighted by $R$ to the degree of each monomial, is at most
$2^{-n^2}(2R)^{n+2}e^{nR}$. Indeed $j(n)\le n$. The resulting
summable majorant at $2R$ gives effective absolute Taylor tails at $R$.

Write $r=|z(0)|$ and $u=|w(0)|^2$. Then $|z(t)|=r$ and
\[
 |w(t)|^2=g(t)=\frac{u}{1+2ut}.
\]
The output speed is bounded on the positive time axis by
$u\sum_n b_n r^n$, giving forward completeness. For $ru=0$ the
output is constant. Otherwise put
\[
 c_n=b_n r^n,\qquad \omega_n=nr^2-2,\qquad
 \phi_n=n\arg z(0)-2\arg w(0).
\]
The equation for $y$ becomes
\begin{equation}\label{eq:five-output}
 \dot y=g(t)\sum_{n\ge1}c_n\cos(\omega_nt+\phi_n)\cos(j(n)y).
\end{equation}
The damping in the second rotation makes $g^2$ integrable while
$\int_0^\infty g(t)\,dt=\infty$. The first property controls
oscillatory terms on arbitrary time intervals. The second allows
even a small coefficient to produce a fixed excursion at exact
resonance.

\subsection{An estimate uniform in the initial phases}

The nearest frequency to zero can be arbitrarily small. We retain its
initial phase up to the time at which the phase has changed by one
radian. The following estimate applies along the actual solution on
every interval, including intervals starting after that time.

\begin{lemma}\label[lemma]{lem:five-interval}
Suppose $0<r,u\le1/2$. Let $N$ be a nearest integer to $2/r^2$ and
$j=j(N)$. Put $T=1/|\omega_N|$ if $\omega_N\ne0$, and $T=\infty$
otherwise. For $0\le a<b<\infty$ we have
\begin{equation}\label{eq:five-interval}
\begin{aligned}
 y(b)-y(a)&=c_N\cos\phi_N\int_{[a,b]\cap[0,T]}g(t)\cos(jy(t))\,dt
                 +E_{a,b},\\
 |E_{a,b}|&\le C\big(ur+(1+j)c_N\big)
\end{aligned}
\end{equation}
with an absolute constant $C$.
\end{lemma}

\begin{proof}
Set $C_0=\sum_{n\ge1}2^{-n^2}$. By \eqref{eq:five-output},
$|\dot y|\le C_0g$. Since $g'=-2g^2$, the derivative of
$g\cos(j(n)y)$ has modulus at most $(2+j(n)C_0)g^2$.
For $\omega_n\ne0$, integration by parts and
$\int_a^b g^2\le g(a)/2$ give
\[
 \left|\int_a^b g(t)\cos(\omega_nt+\phi_n)\cos(j(n)y(t))\,dt\right|
 \le \left(3+\frac{j(n)C_0}{2}\right)\frac{g(a)}{|\omega_n|}.
\]
For $n\ne N$ we have $|\omega_n|\ge r^2/2$, including a tie for
the nearest integer. For $n=1,2$ we have $|\omega_n|\ge1$.
Thus the sum of these bounds weighted by $c_n$ over $n\ne N$ is
at most
\[
 2ur\sum_{n\ge1}(3+nC_0/2)2^{-n^2},
\]
where we used $r^{n-2}\le r$ for $n\ge3$.

At exact resonance the retained term gives the full contribution of
index $N$. Otherwise, replacing $\cos(\omega_Nt+\phi_N)$ by
$\cos\phi_N$ up to time $T$ costs at most
$c_N|\omega_N|\int_0^T tg(t)\,dt\le c_N/2$ since $tg(t)\le1/2$.
On the part of the interval after $T$ apply the integration by parts
bound with $g(T)\le|\omega_N|/2$. This costs at most
$(3+jC_0/2)c_N/2$ and proves \eqref{eq:five-interval}.
\end{proof}

\begin{proof}[Proof of \cref{thm:analytic-ls}]
Suppose first that every row is finite. As $r\downarrow0$ we have
$N\to\infty$ and $j\le1+\log_2 N$. Hence
\[
 j C\big(ur+(1+j)c_N\big)\longrightarrow0
\]
uniformly for $0<u\le1/2$, since $N\le2/r^2+1$ and
$c_N\le2^{-N^2}$. When $N$ is inactive,
\cref{lem:five-interval} gives $|y(t)-y(0)|\le Cur$ for all $t\ge0$.

For active $N$ and sufficiently small $r$, the error on every interval
is less than $\pi/j$. Within $[y(0),y(0)+3\pi/j]$ choose a closed
interval of length $\pi/j$ on which $\cos\phi_N\cos(jy)\le0$.
If the solution crossed it upwards, take the first time it reached
the upper endpoint and the last time before that at which it met
the lower endpoint. On this time interval the integral term in
\eqref{eq:five-interval}, including its prefactor, is nonpositive.
A displacement of $\pi/j$ contradicts the error bound. An interval
with the opposite sign below $y(0)$ excludes a downward crossing.
Thus $|y(t)-y(0)|\le3\pi/j$ for all $t\ge0$. Each finite collection
of rows contains only finitely many active indices, so $j(N)\to\infty$
along active $N\to\infty$. Both displacement bounds tend to zero.
Together with the nonincreasing radii and the case $ru=0$ this gives LS.

Conversely, let row $j$ be infinite. For arbitrarily large active $N$
in that row start at
\[
 z(0)=\sqrt{2/N},\qquad w(0)=1/N,\qquad y(0)=0 .
\]
Then $\omega_N=0$ and $\phi_N=0$. If $|y(t)|<\pi/(3j)$ for all
$t\ge0$, the retained cosine in \eqref{eq:five-interval} is at least
$1/2$. Applying the estimate on $[0,b]$ gives
\[
 y(b)\ge \frac{c_N}{2}\int_0^b g(t)\,dt-C\big(ur+(1+j)c_N\big).
\]
For this fixed $N$ the right side tends to infinity since $c_N>0$.
Thus the solution reaches distance at least $\pi/(3j)$ from the
origin. The initial norms tend to zero, proving instability.

To obtain a common $k$-jet, set $b_n=0$ for $n\le k$. Deleting
these finitely many indices preserves which rows have infinitely many
active indices. Adjoining independent equations $\dot v=-v$ preserves
LS in both directions. The upper bound follows from \cref{thm:upper}.
\end{proof}

Both \eqref{eq:four-rotations} and \eqref{eq:five-rotations} conserve
$|z|$. Thus neither family has a locally attractive origin.

\section{Periodic orbits accumulating at the equilibrium}\label[appendix]{sec:analytic-las}

In \cref{sec:poly-las} we ruled out periodic orbits on both answers.
Here we realize the opposite behavior for entire Taylor programs.
Every negative LAS instance has periodic orbits arbitrarily close
to the equilibrium. This gives a separate classification for the
existence of a neighborhood free of nonconstant periodic orbits
in \cref{cor:alas-periodic}.

\begin{theorem}\label{thm:analytic-las}
Fix $n\ge5$ and $K>1$. For entire Taylor programs on $\R^n$, LAS is
$\Sigma^0_3$-complete even under the promise that zero is the unique
equilibrium, all forward solutions exist, and
\begin{equation}\label{eq:alas-bound}
 \|\Phi_t(x)\|\le K\|x\|\qquad (x\in\R^n,\ t\ge0).
\end{equation}
For each prescribed $k\in\N$, there is a computable family of such
fields $G_e$ with rational Taylor coefficients and a common $k$-jet
at zero for which
\[
 \begin{aligned}
  G_e\text{ has LAS at zero}
    &\quad\Longleftrightarrow\quad W_e\text{ is cofinite},\\
  G_e\text{ has GAS at zero}
    &\quad\Longleftrightarrow\quad W_e=\N.
 \end{aligned}
\]
Whenever LAS fails in this family, there are nonconstant periodic
orbits in every neighborhood of zero.
\end{theorem}

The same LAS classification follows for Taylor programs on a
neighborhood of zero, without the global promises. Under the stated
promises the complexity drops to $\Sigma^0_1$ at $K=1$, as shown
in \cref{prop:alas-one}.

The construction assigns a conserved real number $p$ to each
trajectory off a coordinate subspace. A complex variable $\zeta$
winds around zero, and a second complex variable $W$ satisfies a
linear inhomogeneous equation in $\zeta$. For $p=n$ a positive integer,
a Laurent coefficient measures the change in $W$ after division by a
homogeneous solution and continuation around zero. We prescribe which
coefficients vanish so that each missing integer gives a periodic
orbit. For noninteger $p$, the homogeneous solution changes phase
after each turn. We use this change to prove convergence to zero.

\subsection{Prescribing the Laurent coefficients}

Choose a rational $0<\delta\le10^{-3}$ so small that
$C=2+\delta<K+1/K$. Put $h=\lceil5/\delta\rceil$ and define a set
of positive integers by
\[
 E_e=\{1,\ldots,h\}\cup\{h+1+j:j\in W_e\}.
\]
The shift preserves cofiniteness and fullness and makes every
missing integer larger than $5/\delta$. Enumerate $E_e$ uniformly
without repetition, with at most one entry at each stage
$\ell=1,2,\ldots$. For $n\ge1$ put
\[
 q_n=\frac{1}{1+n},\qquad c_n=(q_n(1-q_n))^2,\qquad
 \mathcal L_n(F)=[\zeta^n]\exp(c_n/\zeta)F(\zeta),
\]
where the brackets denote a Laurent coefficient at zero. The
numbers $c_n$ are strictly decreasing and $c_n=O(n^{-2})$.

\begin{lemma}\label[lemma]{lem:alas-interpolation}
Uniformly in $e$ and $k$, one can construct an entire function $F$
with exact rational Taylor coefficients, effective absolute tails,
and zero $k$-jet, such that $|F|\le1$ on the closed unit disk and
\[
 \mathcal L_n(F)=0
 \quad\Longleftrightarrow\quad
 n=2m\text{ for some positive integer }m\notin E_e .
\]
\end{lemma}

\begin{proof}
We first construct a polynomial that changes one prescribed
coefficient and leaves all other even indices and finitely many odd
indices unchanged. Let $I$ consist of the positive even integers and
a finite set of positive odd integers. Fix $n\in I$ and an integer
$t>n$ larger than all the odd indices in $I$. We seek a rational
polynomial $B$ supported in degrees $t$ through $M$ such that
$\mathcal L_j(B)=\mathbf 1_{j=n}$ for every $j\in I$.

Rows $j>M$ vanish automatically. For $j\in I$, $j\le M$, and
$t\le m\le M$, the matrix of the remaining equations has entries
\[
 a_{jm}=[x^{m-j}]\exp(c_jx),
\]
with zero for negative exponents. We claim that for some $M\ge t$
these rows are linearly independent. Suppose otherwise. For each
$M$ take the space of left null vectors $(\lambda_j)_{j\in I,j\le M}$.
The entries with $j<t$ determine all later entries, since each even
column $m\ge t$ gives an equation with $a_{mm}=1$ and $a_{jm}=0$
for $j>m$. The projections onto the initial entries thus form nested
nonzero subspaces of a fixed finite-dimensional space. They stabilize.
A nonzero vector in their intersection has consistent extensions to
all $M$, giving the formal identity
\begin{equation}\label{eq:alas-formal}
 \sum_{j\in I}\lambda_jx^j\exp(c_jx)=Q(x),\qquad \deg Q<t .
\end{equation}
The even-column recurrence gives $|\lambda_j|\le D_1^j$ for some
$D_1>1$. Indeed $|a_{jm}|\le1$, so the sum of absolute values of the
entries at most doubles with each new even index.

We justify evaluation of \cref{eq:alas-formal} at large positive
and negative arguments. For $R>1$ put $N=\lceil R^{3/4}\rceil$ and
write $\|f\|_R=\sum_j|f_j|R^j$ for the coefficient norm of
$f(x)=\sum_j f_jx^j$. For $j\ge N$,
\[
 \|\exp(c_jx)-1\|_R\le\eta_R:=\exp(c_NR)-1=O(R^{-1/2}).
\]
In \cref{eq:alas-formal} separate $\sum_{j\ge N}\lambda_j x^j$
from the exponential remainders and truncate at degree $a\ge N$.
The triangle inequality gives
\[
 (1-\eta_R)\sum_{N\le j\le a}|\lambda_j|R^j
 \le \|Q\|_R+\sum_{j<N}|\lambda_j|R^j\exp(c_jR),
\]
where the sums run over $I$. Let $j_0$ be the first nonzero index
of $\lambda$, $c_*=c_{j_0}$, and $c'=c_{j_0+1}<c_*$. The terms
with $j_0<j<N$ contribute at most
$\exp(c'R+O(N\log R))=o(R^{j_0}\exp(c_*R))$.
Letting $a\to\infty$ gives
\[
 \sum_{j\ge N}|\lambda_j|R^j=O(R^{j_0}\exp(c_*R)).
\]
Since $\exp(c_jR)\le1+\eta_R$ in this tail, the series in
\cref{eq:alas-formal} converges absolutely at $\pm R$.

Now take the odd part of \cref{eq:alas-formal} at $R$. The first
nonzero term contributes
\[
 \tfrac12\lambda_{j_0}R^{j_0}
 \big(\exp(c_*R)-(-1)^{j_0}\exp(-c_*R)\big).
\]
The other terms with $j<N$ are of smaller order. For large $R$
all indices in the tail are even, so only the exponential
remainders contribute to its odd part. Their total contribution
is bounded by $\eta_R\sum_{j\ge N}|\lambda_j|R^j$, also of smaller
order. This contradicts polynomial growth of the odd part of $Q$.
Thus a search over $M$ using rational elimination finds the
required polynomial $B$.

Start with the zero polynomial. At stage $\ell$ include in $I$
the odd indices $1,3,\ldots,2\ell-1$ and all positive even indices.
If $m$ enters $E_e$ at this stage, add a polynomial for $n=2m$.
Then, if the current value of $\mathcal L_{2\ell-1}$ is zero, add
one for $n=2\ell-1$. This test uses a rational polynomial and is
exact. For each addition take $t>\max\{n,2\ell-1,\ell,k\}$ and
add the scaled polynomial
\[
 \frac{2^{-\ell-1}B}{1+\|B\|_\ell}.
\]
An even index changes only on the prescribed entry. Each odd index
is nonzero from its own stage onward.

A Taylor coefficient of degree $j$ requires only the first $j$
stages. On a disk of radius $R$, the additions at each stage
$\ell\ge\max\{1,R\}$ have total coefficient norm at most $2^{-\ell}$.
This gives the unit disk bound and effective absolute tails on every
disk. Indeed one can sum the geometric bound after a sufficiently
late stage and take the largest degree computed through that stage.
Uniform convergence on a fixed circle about zero passes every
$\mathcal L_n$ to the limit.
\end{proof}

\subsection{A field in five real coordinates}

Write $z\in\C$ and $V=(Y,T)\in\C\times\R$. The two squared radii
$L$ and $A$ determine the conserved quantity, while the direction of
$V$ will provide the quotient $W=Y/T$. Off the origin put
\[
 \begin{aligned}
 \zeta&=z^2, & L&=|z|^2=|\zeta|, & A&=\|V\|^2,
    & s&=L+A,\\
 D&=A+sL, & q&=sL/D, & b&=A/D=1-q,
    & \omega&=L/s .
 \end{aligned}
\]
Here $D>0$. We choose the logarithmic rate $P$ of the norm so
that growth is possible only when $s$ is close to $q^4$ and
$T^2/D$ is close to one. The latter condition requires $W$ to be
small. Define $c=(qb)^2$ and
\[
 P=-q^8-s^2+Cq^4s\frac{T^2}{D},\qquad g=2P+i .
\]
With primes denoting derivatives in an auxiliary time $\tau$, use
the system
\begin{equation}\label{eq:alas-system}
 z'=\tfrac12\omega g z,\qquad
 V'=P(1+\omega)V+A M V-\langle V,MV\rangle V .
\end{equation}
The inner product is real. At the current state the real linear map
$M$ acts on $(y,u)\in\C\times\R$ by
\begin{equation}\label{eq:alas-matrix}
 M(y,u)=\left(
 g\left(\frac{1}{s^2}
     +\frac{\omega s^2 A\overline\zeta}{D^4}\right)y
   +\frac{\omega g}{D}(1-iF(\zeta))u,\ 0\right),
\end{equation}
where $F$ is given by \cref{lem:alas-interpolation}.

\paragraph{The analytic input.}
Multiply the right side of \cref{eq:alas-system} by $s^3D^{12}$ to
obtain $G_e$. The denominator of $P$ divides $D^8$, so $s^2D^{12}$
already clears all denominators. The extra factor $s$ ensures
$G_e(0)=0$. In real coordinates the resulting expressions
are rational polynomials in the coordinates and the real and
imaginary parts of $F(z^2)$. For $z=x+iy$ these parts complexify
using $F((x+iy)^2)$ and $F((x-iy)^2)$, since the coefficients of
$F$ are real. Each substitution has coefficient norm on a polydisk
of radius $R$ bounded by $\|F\|_{4R^2}$. Finite sums and products
preserve effective absolute tails, as a norm bound at radius $2R$
bounds the tail above degree $j$ at radius $R$ by $2^{-j}$ times
that bound. Thus $G_e$ has an entire Taylor program with exact
rational coefficients. Its $k$-jet agrees with that obtained by
setting $F=0$.

\paragraph{The first integral.}
The last two terms of the $V$ equation in \cref{eq:alas-system}
are tangent to the sphere of radius $\|V\|$. It follows that
\begin{equation}\label{eq:alas-radii}
 L'=2P\omega L,\qquad A'=2P(1+\omega)A,\qquad s'=2Ps .
\end{equation}
The sets $L=0$ and $A=0$ are invariant. So is $T=0$, since the
last component of $MV$ vanishes. For $L>0$, both $1/L$ and
$1/s$ have derivative $-2P/s$. Hence
\begin{equation}\label{eq:alas-label}
 p=\frac1L-\frac1s=\frac{A}{sL},\qquad
 q=\frac{1}{1+p}
\end{equation}
are constant. On $L=0$ we have $q=0$. Where $L>0$ a continuous
argument $\theta$ of $\zeta$ satisfies
\begin{equation}\label{eq:alas-angle}
 \theta'=\omega,\qquad
 \frac{\zeta'}{\zeta}=\omega g,\qquad
 L=\frac{s}{1+ps}.
\end{equation}

\paragraph{Global bounds and the change of time.}
Since $0\le T^2/D\le1$,
\[
 P\le -q^8-s^2+Cq^4s=-(s-\rho q^4)(s-q^4/\rho),
 \qquad \rho=\frac{C+\sqrt{C^2-4}}{2}.
\]
Here $1<\rho<K$ by the choice of $C$. If $s(0)\le q^4/\rho$,
scalar comparison gives $s(\tau)\le s(0)$. Otherwise
$s(\tau)\le\max\{s(0),\rho q^4\}$. In both cases
\begin{equation}\label{eq:alas-excursion}
 s(\tau)\le\rho^2s(0).
\end{equation}
On bounded sets $P$ remains bounded as $s\downarrow0$. Thus
\cref{eq:alas-radii} prevents arrival at zero in finite auxiliary
time from a nonzero point. Continuation gives existence for all
$\tau\ge0$. Along each such orbit the multiplier $s^3D^{12}$ is
positive and bounded above. Physical time is the integral of its
reciprocal in auxiliary time and therefore tends to infinity.
This proves forward existence and \cref{eq:alas-bound} for $G_e$.
When $L>0$ the angle advances, and when $L=0$ we have $P=-s^2$.
Thus zero is the unique equilibrium.

\paragraph{The complex equation.}
Suppose $L,A>0$ and $T\ne0$. These conditions persist for finite
times. In $W=Y/T$ the common scalar terms in the equation for $V$
cancel. Using $c/\zeta=s^2A^2\overline\zeta/D^4$ and
$\omega p=A/s^2$ in \cref{eq:alas-system,eq:alas-matrix} gives
\begin{equation}\label{eq:alas-affine}
 dW=\big((p+c/\zeta)W+b(1-iF(\zeta))\big)\frac{d\zeta}{\zeta},
 \qquad \frac{T^2}{D}=\frac{b}{1+|W|^2}.
\end{equation}
On the logarithmic cover of the punctured plane the homogeneous
solution $H(\zeta)=\zeta^p\exp(-c/\zeta)$ gives
\begin{equation}\label{eq:alas-integral}
 d(W/H)=b\zeta^{-p}\exp(c/\zeta)(1-iF(\zeta))\frac{d\zeta}{\zeta}.
\end{equation}
The negative powers and exponential in this formula enter only
the analysis of the trajectories.

\paragraph{Where convergence can fail.}
If $L=0$, $A=0$, or $T=0$, then $P\le-s^2$ and $s\to0$.
For $q\ge10^{-3}$, we have $T^2/D\le b$ and
$Cb\le(2+10^{-3})(1-10^{-3})<2$. Consequently
$P\le-(2-Cb)q^4s$ and again $s\to0$. For any $q>0$, once
$s\le q^4/(2C)$ we have $P\le-q^8/2-s^2$ and $s\to0$.
Above $s=4q^4$ the inequality $P\le-(1-C/4)s^2$ forces entry
below this boundary in finite time and prevents crossing back.

Thus a trajectory that fails to tend to zero has $L,A>0$, $T\ne0$,
$0<q<10^{-3}$, and $s(0)>q^4/(2C)$. By \cref{eq:alas-angle}, it
eventually satisfies
\begin{equation}\label{eq:alas-annulus}
 \frac{q^4}{2C}<s\le4q^4,\qquad
 \frac1{1+4q^3}\le\omega\le1,\qquad
 \frac{q^4}{5}<|\zeta|\le4q^4 .
\end{equation}
Here $p<1/q$ and $2C(1+4q^3)<5$. In particular $\theta\to\infty$
and $\zeta$ stays in a compact annulus depending on $p$.

\subsection{One turn and the integer values of the first integral}

We need a particular solution of \cref{eq:alas-affine} that stays
small for one turn. The estimate must hold even as the annulus in
\cref{eq:alas-annulus} shrinks to zero.

\begin{lemma}\label[lemma]{lem:alas-turn}
Let $p>0$ with $q=1/(1+p)<10^{-3}$. On the slit disk
$0<|\zeta|\le4q^4$, $0<\arg\zeta<2\pi$, there is a particular
solution $W_0$ of \cref{eq:alas-affine} with $|W_0|\le10q$,
including both one-sided limits at the cut.
\end{lemma}

\begin{proof}
For $r=|\zeta|$ integrate \cref{eq:alas-integral} from zero to $-r$
along the negative real ray with argument $\pi$, then along the
circle of radius $r$ to $\zeta$, and multiply by $H(\zeta)$.
The factor $\exp(-c/r)$ in the integrand on the ray gives
convergence at zero. Holomorphy on the slit disk makes the
continuation independent of the path there.

For $0<t\le r$,
\[
 \left|\frac{H(-r)}{H(-t)}\right|
 =(r/t)^p\exp(c/r-c/t)\le(t/r)^{c/r-p},
\]
by $r/t-1\ge\log(r/t)$. Since $c/r\ge b^2/(4q^2)>1/(5q^2)$
and $p<1/q$, we have $c/r-p>1/(6q^2)$. Using $|1-iF|\le2$,
the ray integral after multiplication by $H(-r)$ has modulus at
most $2/(c/r-p)<12q^2$.

Put $\alpha=|\arg\zeta-\pi|$. At angular distance $v\in[0,\alpha]$
from the negative ray along the arc, the modulus of the final
homogeneous factor divided by the intermediate one is
\[
 \exp\big(-(c/r)(\cos v-\cos\alpha)\big)
 \le\exp\left(-\frac{2c}{\pi^2r}(\alpha-v)^2\right).
\]
Indeed $\cos v-\cos\alpha=
2\sin((\alpha+v)/2)\sin((\alpha-v)/2)$, and the first sine is at
least the second, which is at least $(\alpha-v)/\pi$.
Thus the ray contribution can only decrease in modulus. Integrating
the Gaussian with the factor two for $|1-iF|$ bounds the arc
contribution by $\sqrt{\pi^3r/(2c)}<9q$. The sum is less than $10q$.
\end{proof}

Suppose $p=n$ is a positive integer. Then $c=c_n$ and the residue
in \cref{eq:alas-integral} is $-ib\mathcal L_n(F)$, since
$\exp(c/\zeta)$ has no positive powers. If the residue vanishes,
$W_0$ continues to a single-valued solution around zero. If it is
nonzero, every trajectory satisfying \cref{eq:alas-annulus} would
have $|W|\to\infty$. Indeed $W/H$ is the sum of a constant, the
residue times $\log\zeta$, and a single-valued primitive obtained by
integrating the other Laurent terms. The primitive is bounded on
the fixed annulus, $|H|$ is bounded below there, and
$\operatorname{Im}\log\zeta=\theta\to\infty$. It follows from
\cref{eq:alas-affine} that $T^2/D\to0$. Then $P\le-q^8/2$
eventually, contradicting the lower bound on $s$ in
\cref{eq:alas-annulus}.

\subsection{Noninteger values of the first integral}

For noninteger $p$, we compare a single-valued solution with the
small solution on one turn. The comparison shows that $|W|$ must
be large on a positive fraction of the turns. This forces radial
decay on average.

\begin{lemma}\label[lemma]{lem:alas-noninteger}
Every trajectory with $L>0$ and $p\notin\Z$ tends to zero.
\end{lemma}

\begin{proof}
Suppose otherwise. We may assume \cref{eq:alas-annulus} and
$0<q<10^{-3}$, with $A>0$ and $T\ne0$. Write
\[
 e^{c/\zeta}(1-iF(\zeta))=\sum_{j\in\Z}a_j\zeta^j,\qquad
 W_*(\zeta)=b e^{-c/\zeta}
              \sum_{j\in\Z}\frac{a_j}{j-p}\zeta^j .
\]
For this fixed $p$ the divisors stay away from zero, so the series
converges locally normally on the punctured plane. Substitution in
\cref{eq:alas-integral} shows that $W_*$ is a single-valued solution.

\paragraph{Separation on the negative ray.}
On the slit disk $W_*-W_0$ is a constant multiple of $H$.
In particular
\[
 D_0=\frac{W_*(-r)-W_0(-r)}{r^p e^{c/r}}
\]
is independent of $r$. The coefficients of $F$ are real, so only
the term $1$ in $1-iF$ contributes to the real part of $W_*(-r)$.
Expanding the exponential and integrating termwise gives
\[
 \frac{\operatorname{Re} W_*(-r)}{r^p e^{c/r}}
 =-b r^{-p}\sum_{j\ge0}\frac{(-c/r)^j}{j!(p+j)}
 =-b\int_0^{1/r}v^{p-1}e^{-cv}\,dv .
\]
By \cref{lem:alas-turn}, $W_0(-r)/(r^pe^{c/r})\to0$ as $r\downarrow0$.
Since $p>1$, restricting the limiting integral to $[1,2]$ yields
$|\operatorname{Re}D_0|\ge b e^{-2c}>1/4$. Thus the real constant
in the forcing separates the two solutions while leaving every
positive integer residue unchanged.

\paragraph{Counting turns.}
On the logarithmic cover every solution is $W_*+\kappa H$ for
some $\kappa\in\C$. Write $\theta=2\pi j+\phi$ with
$0<\phi<2\pi$. On turn $j$ we then have
\begin{equation}\label{eq:alas-turns}
 W=W_0(\zeta)+(D_0+\kappa_0 e^{2\pi i pj})
          r^p e^{ip(\phi-\pi)}e^{-c/\zeta},
 \quad \kappa_0=\kappa e^{i\pi p},\quad r=|\zeta|.
\end{equation}
Call a turn large if $|D_0+\kappa_0 e^{2\pi i pj}|\ge|D_0|/2$.
The lower asymptotic frequency of large turns is at least $1/3$.
If $\kappa_0=0$ all turns are large. Otherwise on every remaining
turn the cosine of the angle between $D_0$ and
$\kappa_0e^{2\pi i pj}$ is at most $-1/2$. Indeed, for a larger
cosine, minimizing the squared norm of the sum over the second
length gives a lower bound $3|D_0|^2/4$. The cosine has mean zero
by the geometric sum formula, since $e^{2\pi i p}\ne1$. Its upper
bound of one on large turns now gives the claimed frequency,
including for rational nonintegers.

On each large turn consider the sector $|\phi-\pi|\le\pi/3$.
By \cref{eq:alas-annulus},
\[
 r^p|e^{-c/\zeta}|\ge r^pe^{c/(2r)}>\exp(1/(20q^2)).
\]
Indeed $c/(2r)>1/(10q^2)$ and
$q^2p|\log r|\le q\log(5/q^4)<1/20$ for $q<10^{-3}$.
By \cref{eq:alas-turns,lem:alas-turn},
$|W|\ge\exp(1/(20q^2))/8-10q>2$, so $T^2/D\le1/4$ there.

\paragraph{The radial estimate.}
Each such sector occupies one third of a large turn. Since
$1\le d\tau/d\theta\le1+4q^3$, the lower fraction of auxiliary
time spent in these sectors is at least $1/(9(1+4q^3))$. The two
incomplete end turns have bounded duration. Using $T^2/D\le1$
elsewhere gives
\[
 \limsup_{\tau\to\infty}\frac1\tau\int_0^\tau
          \frac{T^2}{D}\,d\sigma
 \le 1-\frac{1}{12(1+4q^3)}<\frac2C .
\]
On the other hand, \cref{eq:alas-radii} gives
\[
 (1/s)'=2(q^8/s+s-Cq^4 T^2/D)\ge 2q^4(2-C T^2/D).
\]
Integration forces $1/s$ to grow without bound, contradicting
\cref{eq:alas-annulus}. The time average is taken at fixed $p$,
so the argument requires no uniform separation of $p$ from the
integers.
\end{proof}

\subsection{Periodic orbits and the reduction}

We have shown that a trajectory can fail to converge to zero only
when $p=n$ is a positive integer with $\mathcal L_n(F)=0$.
We now prove that every such value produces a periodic orbit.

\begin{proof}[Proof of \cref{thm:analytic-las}]
By \cref{lem:alas-interpolation}, each such $n$ equals $2m$ with
$m\notin E_e$. Thus $q=q_n<\delta/10$. The solution $W_0$ of
\cref{lem:alas-turn} is single-valued, and $|W_0|\le10q<\delta$.
For each initial $s\in[q^4,Cq^4]$ take
\[
 L=\frac{s}{1+ns},\quad A=s-L,\quad z=i\sqrt L,\quad
 T=\sqrt{\frac{A}{1+|W_0(-L)|^2}},\quad Y=T W_0(-L).
\]
These choices give $p=n$ and $T>0$. By uniqueness in
\cref{eq:alas-affine}, $W=W_0(\zeta)$ as long as $s$ stays in
this interval, where $|\zeta|\le Cq^4<4q^4$. At $s=Cq^4$,
$P\le-q^8$. At $s=q^4$ we have
\[
 P=q^8\left(-2+\frac{Cb}{1+|W_0|^2}\right)>0,
\]
since $C(1-q)>(2+\delta)(1-\delta/10)>2(1+\delta^2)$.
The interval is therefore invariant on this graph.

After $\theta$ increases by $2\pi$, the value of $s$ defines a
continuous map of the interval into itself, since $\theta'=\omega$
is bounded below by a positive constant there. At a fixed point
of this map, $\zeta$, $s$, and $W$ return to their initial values.
The values of $A$ and $W$ determine $T>0$ and $Y$, while $z$
changes sign. The equations for $\zeta,s,W$ are independent of this
sign, so a second turn closes the orbit. The change of time preserves
periodicity on this compact orbit away from zero.

If $E_e$ has infinitely many missing integers, the resulting
periodic orbits lie in closed balls of radii $\sqrt C\,q_n^2\to0$.
Hence LAS fails. If $E_e$ is cofinite,
only finitely many values of $q$ can occur on trajectories that
fail to converge to zero. They are bounded below by some $q_*>0$,
and every such trajectory requires $s(0)>q_*^4/(2C)$. This proves
local attraction. If $E_e$ contains all positive integers, all
trajectories converge. Conversely, even one missing integer
precludes global attraction by the periodic orbit just constructed.

The bound \cref{eq:alas-bound} gives LS in every case. The two
equivalences now follow from the definition of $E_e$. Adjoining
independent real coordinates $\dot u=-u$ preserves both equivalences,
the bound, the unique equilibrium, and the common $k$-jet property.
The upper bound follows from \cref{thm:upper}.
\end{proof}

Although the fields share an arbitrarily long initial Taylor segment,
replacing $F$ by a finite sum of the polynomials in
\cref{lem:alas-interpolation} would force $\mathcal L_n(F)=0$ for
all sufficiently large $n$. The same periodic orbit argument would
then rule out LAS for every instance.

The periodic orbits yield a second classification under the same
promises. For the lower bound, we can again prescribe the length of
the common initial Taylor segment.

\begin{corollary}\label[corollary]{cor:alas-periodic}
Fix $n\ge5$ and $K>1$. Under the promises of \cref{thm:analytic-las},
the existence of a neighborhood of zero containing no nonconstant
periodic orbit is $\Sigma^0_3$-complete.
\end{corollary}

\begin{proof}
On the constructed family the property is equivalent to LAS.
For the upper bound use the test
\[
 \exists j\ge1\ \forall m\ge j\qquad
 \min_{\substack{1/m\le\|x\|\le1/j\\1/m\le t\le m}}
       \|\Phi_t(x)-x\|>0 .
\]
Strict positivity on each indicated compact set is semidecidable
by finite-time flow computation. Since zero is the only equilibrium,
a return in this set lies on a nonconstant periodic orbit. The test
excludes such orbits meeting a sufficiently small closed ball.
This is equivalent to excluding orbits contained in a neighborhood
of zero, since \cref{eq:alas-bound} keeps the entire forward orbit
in that neighborhood for all sufficiently small initial conditions.
\end{proof}

\section{Lyapunov stability with no other equilibrium}
\label[appendix]{app:isolation}

The field in \cref{sec:four-ls} stops on two coordinate planes.
We now use two angles so that when the clock stops, the second
angle keeps moving. The same construction treats general and
homogeneous fields. In the general case the arithmetic test
controls how far a trajectory can move from zero. In the
homogeneous case it controls the time available for amplification.

\begin{proposition}\label[proposition]{prop:iso-rotations}
In four dimensions the following families of rational polynomial
fields $F_e$ are computable from $e$. In each family zero is the
only equilibrium and every forward solution exists and is bounded.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each fixed $k\ge0$ and every sufficiently large fixed
exact degree there is a family with zero $k$-jet such that
\[
 \LS(F_e)\quad\Longleftrightarrow\quad
               W_{e,j}\text{ is finite for every }j\ge1.
\]
The forward images of each bounded set have bounded union.
\item At every sufficiently large fixed odd degree there is a
homogeneous family of that degree such that
\[
 \LS(F_e)\quad\Longleftrightarrow\quad W_e\text{ is finite}.
\]
For every $e$, almost every initial point gives a solution
converging to zero. Nonconstant periodic orbits accumulate at zero.
\end{enumerate}
Both constructions extend to every fixed dimension $n\ge4$
with the same degree thresholds.
\end{proposition}

We first construct two scalar tests. We then realize them by
rotations, clear denominators and estimate the changes of phase
and radius over one turn. The last two subsections prove the
equivalences and the bounds on trajectories.

\subsection{Two finiteness tests using powers of one parameter}

The test in \cref{sec:four-ls} uses a phase that depends on the value
of a sine. For the two rotations below we need all phases to be
integer combinations of powers of a single real parameter $T$,
measured in turns. Two consecutive powers will suffice to encode
each integer in a Diophantine equation.

\begin{lemma}\label[lemma]{lem:iso-tests}
Let $W_e$ and $W_{e,j}$ be as in \eqref{eq:indices} and \eqref{eq:rows}.
There are real-valued functions $B_e,G_e$ on $T>0$, each of the form
\begin{equation}\label{eq:iso-fourier}
    \sum_{(a,P)\in\Lambda} c_{e,a,P}\,T^a\exp(2\pi\mathrm i P(T)),
\end{equation}
where $\Lambda\subset\Z\times T\Z[T]$ is finite and independent of
$e$, and the coefficients in $\Q[\mathrm i]$ are computable from $e$.
They satisfy the following bounds.
\begin{enumerate}
\item $B_e\ge0$. If $W_e$ is finite then $B_e(T)\ge1$ for all
sufficiently large $T$. If $W_e$ is infinite then $B_e(T)=O(T^{-2})$
along a sequence tending to infinity.
\item $G_e\le1/4$. If every row $W_{e,j}$ is finite then
$\limsup_{T\to\infty}G_e(T)\le0$. If some row $W_{e,j}$ is infinite
then $G_e(T)\ge2\gamma_j$ for arbitrarily large $T$, where
$\gamma_j=1/(25(1+49j^2))$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first encode the two predicates by a common system of polynomial
equations. We then show that small errors in the phases recover
integer solutions and that every sufficiently large solution can
be realized to the required accuracy.

\paragraph{The integer equations.}
Apply the single-fold representation theorem
\cite[Theorem~1.1]{SingleFold2026} to the fixed c.e.\ relation
\[
 \{(0,e,1,\ell):\ell\in W_e\}
 \ \cup\
 \{(1,e,j,\ell):j\ge1,\ \ell\in W_{e,j}\}.
\]
For each of $j,\ell$ and the natural witness variables add an equation
expressing it as a sum of four squares of fresh integer variables.
Each natural number has a nonempty finite set of such representations.
Thus for fixed first two inputs $\sigma,e$ we have integer polynomials
$P_\nu(k)$ in $k=(k_1,\ldots,k_m)$ whose common integer zeros project
onto exactly the indicated pairs $(j,\ell)$ under $(k_1,k_2)$, with
finite fibers. For $\sigma=0$ only row $1$ can occur. We fix the
representation once for both tests, so the polynomial coefficients
are computable from $\sigma,e$ and the degrees have a common bound
$d\ge1$.

The phases will recover integers in units of $C=2\pi$. We use an
extra variable $h_0$ to represent the unit. For
$P_\nu(k)=\sum_\alpha p_{\nu,\alpha} k^\alpha$ put
\[
 Q_\nu(h)=\sum_\alpha p_{\nu,\alpha}
           h_0^{d-|\alpha|}\prod_{i=1}^m h_i^{\alpha_i}.
\]
Then $Q_\nu(C,Ck)=C^d P_\nu(k)$ and $Q_\nu$ has integer coefficients.

\paragraph{The phases and the two tests.}
Choose
\[
 D=4d+40,\quad N=4D,\quad H=D+d+20,\quad
 b=(m+4)H,\quad a_i=b+(i+1)H\quad(0\le i\le m).
\]
Let $L$ be the Taylor polynomial of $\arcsin$ at zero through degree
$2N+1$. Define
\begin{align*}
 F_i^0&=T^{a_i+1},\qquad F_i^+=T^{a_i+2},\qquad
 h_i=(a_i+2)T L(\sin(C F_i^0)),\qquad
 u=\frac{1+\sum_{i=0}^m h_i^2}{T},\\
 E&=\sum_\nu Q_\nu(h)^2+T^{2b}(1-\cos(CT))\\
  &\qquad+\sum_{i=0}^m\big[(1-\cos(C F_i^0))^N
                    +1-\cos(C(a_i+1)F_i^+)\big].
\end{align*}
Write $E_{\sigma,e}$ to indicate the choice of the integer equations
in $E$. With $L_*=a_m+H+3$, set
\begin{equation}\label{eq:iso-two-tests}
 \begin{aligned}
 B_e(T)&=4\big[(u-1)^2+(h_0-6-\sin(C T^{L_*}))^2+T^D E_{0,e}\big],\\
 G_e(T)&=\big(1-(h_0-6)^2\big)u-(1+h_1^2)u^2-T^D E_{1,e}.
 \end{aligned}
\end{equation}
The Taylor coefficients of $L$ are rational. Expanding the sines
and cosines into exponentials gives \eqref{eq:iso-fourier} with
fixed finite support, allowing zero coefficients. We have $B_e\ge0$
and $G_e\le u-u^2\le1/4$.

\paragraph{Recovering integer solutions.}
Suppose $T\to\infty$ along a sequence with $E=O(T^{-D})$ for one of
the two choices of $\sigma$ and with $9/2\le h_0\le15/2$. Write
$T=n+\delta$ and $F_i^0=\ell_i+z_i$ using nearest integers $n,\ell_i$.
Since $1-\cos(Ct)\ge8\operatorname{dist}(t,\Z)^2$, we have
\[
 |\delta|=O(T^{-b-D/2}),\qquad
 |z_i|=O(T^{-D/(2N)}),\qquad
 \operatorname{dist}((a_i+1)F_i^+,\Z)=O(T^{-D/2}).
\]
The purpose of the second phase is to test whether $(a_i+2)n z_i$
is close to an integer. Indeed, whenever $|\delta|\le T^{-b}$,
the linear terms in the binomial expansions cancel, giving
\begin{equation}\label{eq:iso-phase-cancel}
 (a_i+1)F_i^+-(a_i+2)n F_i^0
   =-n^{a_i+2}+O(T^{a_i}\delta^2)
   =-n^{a_i+2}+O(T^{-3H}),
\end{equation}
since $2b-a_m=3H$. Thus for integers $k_i$ we have
$(a_i+2)n z_i=k_i+O(T^{-D/2})$. For small $z$,
$L(\sin(Cz))=Cz+O(|z|^{2N+3})$. As
$T|z_i|^{2N+3}=O(T^{1-D})$, replacing $n$ by $T$ in the preceding
estimate gives
\[
                 h_i=C k_i+O(T^{-D/2})\qquad(0\le i\le m).
\]
Only the multiple $C$ of $2\pi$ lies in $[9/2,15/2]$, so $k_0=1$
eventually. Since $h_i=O(T)$, the mean value estimate gives
\[
 C^d P_\nu(k)=Q_\nu(h)+O_e(T^{d-1-D/2})=o(1).
\]
Thus $P_\nu(k)=0$ for every $\nu$ eventually, by integrality.

If $W_e$ is finite and $B_e(T)<1$ along an unbounded sequence,
then $u>1/2$, $9/2<h_0<15/2$ and $E_{0,e}<T^{-D}/4$.
There are only finitely many possible integer solutions by the
finite fibers over row $1$. The estimates for $h_i$ give $u\to0$,
a contradiction.

If $G_e(T)>\eta>0$ along an unbounded sequence, then $u>\eta$,
$5<h_0<7$ and $E_{1,e}\le T^{-D}/4$. Moreover
\[
 \eta<u-(1+h_1^2)u^2\le\frac{1}{4(1+h_1^2)}.
\]
Hence $h_1$ is bounded, so only finitely many row indices $k_1$
can occur. If every row is finite, the finite fibers again give
$u\to0$, a contradiction.

\paragraph{Realizing large integer solutions.}
Conversely, take a sequence of common integer zeros $k$ for the
chosen $\sigma$, put $k_0=1$ and suppose
$R=1+\sum_{i=0}^m k_i^2\to\infty$. Choose positive integers $n$
with $n/R$ bounded above and away from zero. Starting at $T=n$,
increase $T$ successively for $i=0,\ldots,m$ until
\[
                 F_i^0\equiv\frac{k_i}{(a_i+2)n}\pmod 1.
\]
The derivative of $F_i^0$ is at least $n^{a_i}$, so each step takes
an increment of at most $n^{-a_i}$. For $\sigma=0$ make one final
increase of at most $n^{1-L_*}$ to achieve
$\sin(C T^{L_*})=C-6$. This is possible since $0<C-6<1$ and
$T^{L_*}$ increases by at least one over that interval.

We have $T-n=O(n^{-b-H})$. For $i<m$ the subsequent congruence
steps change $F_i^0$ by $O(T^{a_i}n^{-a_{i+1}})=O(T^{-H})$.
The final sine adjustment changes each $F_i^0$ by at most
$O(T^{a_i+1-L_*})=O(T^{-H-2})$. Thus the final residuals satisfy
\[
 z_i=\frac{k_i}{(a_i+2)n}+O(T^{-H})=O(T^{-1/2}).
\]
By \eqref{eq:iso-phase-cancel} the distance of $(a_i+1)F_i^+$ to
$\Z$ is $O(T^{1-H})$. Since $N\ge H$, the Taylor error in $h_i$
is $O(T^{1-(2N+3)/2})=O(T^{1-H})$. Hence
$h_i=Ck_i+O(T^{1-H})$ and $Q_\nu(h)=O_e(T^{d-H})$.
Using $1-\cos v\le v^2/2$ in the phase terms gives
\[
 T^D E=O_e\big(T^{D+2d-2H}+T^{D-2H}+T^{D-N}
                         +T^{D+2-2H}\big)=O_e(T^{-2}).
\]
Also $1+\sum_i h_i^2=C^2R+O(1)$.

If $W_e$ is infinite, choose these zeros with $\sigma=0$ and take
$n$ nearest to $C^2 R$. Then $u=1+O(T^{-1})$ and
$h_0-6-\sin(C T^{L_*})=h_0-C=O(T^{1-H})$. This proves the
claimed estimate for $B_e$.

If row $j$ is infinite, choose the zeros with $\sigma=1$ and
$k_1=j$. Put $A_j=1+49j^2$ and $n=100 A_j R$. Then
$u\to u_*=C^2/(100 A_j)$, $h_0\to C$ and $h_1\to Cj$.
Since $6<C<6.5$, the limit of $G_e(T)$ along this sequence satisfies
\[
 u_*\big[1-(C-6)^2-(1+C^2j^2)u_*\big]
 >\frac{0.36}{A_j}(0.75-0.4225)>2\gamma_j.
\]
This proves the second assertion.
\end{proof}

\subsection{Two angles and an invariant parameter}

Write the state as $(z,w)\in\C^2$. Away from zero put
\begin{equation}\label{eq:iso-geometry}
 x=|z|^2+|w|^2,\qquad
 a=\frac{|z|^2}{x},\qquad s=c_e(2a-1)^2,\qquad y=\log x ,
\end{equation}
where $c_e$ is a positive rational number less than one to be
chosen below. On $zw\ne0$ let $t=2\arg z$ and $p=2\arg w$,
both in radians. We use $t$ as a clock and reserve dots for
derivatives in physical time. The two complex coordinates will
have equal real logarithmic derivatives. Thus $a$ and $s$ will
be constant along a trajectory. At any positive radius we can
choose $s>0$ arbitrarily small by taking $|z|$ close to $|w|$.
This lets us use $T=1/s$ in \cref{lem:iso-tests}.

For a turn of the clock, we will arrange that the first harmonic
of $p$ governs the change of phase and the second governs the
change of $y$. The respective coefficients are
\begin{equation}\label{eq:iso-pair}
 \begin{array}{c|cc}
 &H_1(s)&H_2(s)\\ \hline
 \text{general}&1&G_e(1/s)\\
 \text{homogeneous}&s+B_e(1/s)&-1 .
 \end{array}
\end{equation}
In particular $H_1\ge s$ for $0<s\le1$. The letters used for
exponents and constants in the proof of \cref{lem:iso-tests}
are local to that proof.

\subsection{Prescribing the first two harmonics}

We want the first harmonic of $p$ to test $H_1$ and the second
to test $H_2$ over the same turn of $t$. We first prescribe a list
of phase offsets whose two harmonic sums have the required values
to leading order. We then realize the offsets by a rational angular
velocity with zero integral over a turn.

By \cref{lem:iso-tests}, we can write each $H_k$ as a sum of terms
$q(s)\exp(2\pi\mathrm i\Phi(s))$ with $q,\Phi\in\Q[s,s^{-1}]$. Indeed,
we split each coefficient into real and imaginary parts and absorb
the factor $\mathrm i$ by adding $1/4$ to $\Phi$. The supports are fixed.
Choose an integer $L\ge1$ so that on $0<s\le1$ all the amplitudes
$q$ and both sums $H_k$ are bounded in absolute value by $C_e s^{-L}$.
We can take $L$ independent of $e$ and compute $C_e$ by summing
absolute coefficients. Set
\[
 M=2L+8,\qquad b=M+8,\qquad h=s^{b+M}.
\]
We construct offsets $A_1,\ldots,A_m\in\Q[s,s^{-1}]$ in turns
such that
\begin{equation}\label{eq:iso-blocks}
 \sum_{\ell=1}^m \exp(2\pi\mathrm i k A_\ell)
    =8\pi s^M H_k+O_e(s^{M+4})\qquad(k=1,2).
\end{equation}

For one term $q\exp(2\pi\mathrm i\Phi)$ put $\delta=2\pi s^M q$.
We give the angles in radians, dividing each by $2\pi$ to obtain
the corresponding offset.

For a term of $H_1$, put $\theta=2\pi\Phi-\pi/2$. Take the angles
\[
 \theta+\delta,\qquad \theta+\delta+\pi/2,\qquad
 \theta-\delta+\pi,\qquad \theta-\delta+3\pi/2
\]
and a second copy shifted by $-\pi/2$. In each copy the second
harmonic cancels in pairs. The first four angles contribute
$2\mathrm i(1+\mathrm i)e^{\mathrm i\theta}\sin\delta$ to the first
harmonic. Including the shifted copy multiplies this by $1-\mathrm i$,
giving $4\exp(2\pi\mathrm i\Phi)\sin\delta$.

For a term of $H_2$, put $\theta=\pi\Phi-\pi/4$. Take the angles
\[
 \theta+\delta/2,\qquad \theta+\delta/2+\pi,\qquad
 \theta-\delta/2+\pi/2,\qquad \theta-\delta/2+3\pi/2.
\]
The first harmonic cancels in pairs. The second harmonic sums to
$4\mathrm i e^{2\mathrm i\theta}\sin\delta
=4\exp(2\pi\mathrm i\Phi)\sin\delta$.
In either case $|\sin\delta-\delta|\le|\delta|^3/6$ and
$3(M-L)\ge M+4$, proving \cref{eq:iso-blocks}. We keep all the
angles even when a coefficient vanishes, so $m$ is fixed and
divisible by four.

We next separate successive offsets by large rotations of
alternating signs. Choose an even integer $K$ above all possible
pole orders of the $A_\ell$ at zero, with $K/2\ge M+5$.
Divide the clock circle into $m$ positive arcs alternating with
$m$ negative arcs, whose endpoints we specify below. On the positive
arcs use the offsets $A_\ell$. On the negative arcs use
\begin{equation}\label{eq:iso-negative}
 D_\ell=s^{-K}+\ell/4\qquad(1\le\ell\le m).
\end{equation}
The sum of $\exp(2\pi\mathrm i kD_\ell)$ vanishes for both $k=1,2$
by summing over each group of four.

At endpoint $t_j$ let $J_j$ be the offset on the following arc
minus the offset on the preceding arc, in cyclic order. Thus
$\sum_j J_j=0$ and $R_j=s^KJ_j$ is a rational polynomial.
Its constant term is $-1$ on entering a positive arc and $1$ on
entering a negative arc. If $B$ bounds the absolute coefficient
sums of the $R_j-R_j(0)$, then $|R_j(s)-R_j(0)|\le Bs$ on
$[0,1]$. Choose a positive dyadic $c_e<1$ with $Bc_e\le1/2$.
On $0<s\le c_e$ each $R_j$ retains its initial sign and
$1/2\le |R_j|\le2$. We may decrease $c_e$ further.

\subsection{A rational angular velocity with a periodic primitive}

The arc endpoints will be the zeros and poles of a function $f$
that traverses the same half-line on all arcs of a given sign.
This gives equal integrals on those arcs after a change of variable.
Choose positive rational numbers
$\alpha_1<\beta_1<\cdots<\alpha_m<\beta_m$. With $v=\tan(t/2)$ put
\[
 f(t)=\prod_{\ell=1}^m\frac{v-\beta_\ell}{v-\alpha_\ell},
 \qquad g(t)=f(t)+1/f(t).
\]
By interlacing, every residue of $f$ in the variable $v$ is
negative. Thus $f=1-\sum_\ell a_\ell/(v-\alpha_\ell)$ for
$a_\ell>0$, and $f'(t)>0$ between poles. At $t=\pi$ the extension
has value $1$ and derivative $\sum_\ell a_\ell/2$. In increasing
clock time $f$ runs from zero to $+\infty$ on each positive arc
and from $-\infty$ to zero on each negative arc.

Write $v_j=\tan(t_j/2)$ at the $2m$ endpoints. Both $\sin t_j$
and $\cos t_j$ are rational. Since
$\cot((t-t_j)/2)=(1+v v_j)/(v-v_j)$, partial fractions give
\begin{equation}\label{eq:iso-fractions}
 g(t)=g_0+\sum_{j=1}^{2m}b_j\cot((t-t_j)/2)
\end{equation}
with $g_0,b_j\in\Q$. At a zero of $f$ the residue of $1/f$ is
positive, so $b_j>0$. At a pole of $f$ we have $b_j<0$.
Consequently $b_j$ and $J_j$ have opposite signs at every endpoint.

We use the positive weight
\[
 W(t)=\frac{f'(t)}{1+N^2(f(t)-1)^2},\qquad N=10^6.
\]
To see that $W$ has a positive denominator on the whole circle,
write $f=U_*/V_*$, where $U_*$ and $V_*$ are the products of
$\sin(t/2)-\beta_\ell\cos(t/2)$ and
$\sin(t/2)-\alpha_\ell\cos(t/2)$, respectively. Then
\[
 W=\frac{U_*'V_*-U_*V_*'}{V_*^2+N^2(U_*-V_*)^2}.
\]
The two products never vanish together. The numerator is positive
also at the simple poles of $f$ by the negative residues there.
Both numerator and denominator are homogeneous of even degree in
the half-angle functions, hence polynomials in $\sin t,\cos t$
over $\Q$.

For $k=1,2$, substitution of $u=f(t)$ on each positive arc gives
\[
 \int_{\mathrm{arc}}W(t)e^{\mathrm i kg(t)}\,dt
    =C_k:=\int_0^\infty\frac{\exp(\mathrm i k(u+1/u))}{1+N^2(u-1)^2}\,du .
\]
The negative arcs likewise have a common integral over the negative
half-line. We will use $|NC_k-\pi e^{2\mathrm i k}|<1/100$. Indeed, with
$v=N(u-1)$, compare $NC_k$ with the integral of
$e^{2\mathrm i k}/(1+v^2)$ over $\R$. The two tails outside $|v|\le1000$
contribute at most $4/1000$ in total. Inside this interval $u>1/2$,
so $k|u+1/u-2|=k(u-1)^2/u\le4(1000/N)^2$. The remaining error
is at most $4\pi(1000/N)^2$.

To implement the jumps, put $\epsilon_j=-b_j/(2J_j)>0$.
The unperturbed velocity of $p$ in clock time is
\begin{equation}\label{eq:iso-P}
 P(t,s)=\sum_{j=1}^{2m}
 \frac{-b_j/2}{\sin^2((t-t_j)/2)+\epsilon_j^2\cos^2((t-t_j)/2)} .
\end{equation}
For fixed $0<s\le c_e$ this function is smooth. It is rational
in $s,\sin t,\cos t$ since $\epsilon_j=-b_j s^K/(2R_j)$.
On an arc of offset $A$, either $A_\ell$ or $D_\ell$, define
\begin{equation}\label{eq:iso-primitive}
 P_0(t,s)=g_0+2\pi A+\sum_{j=1}^{2m}\frac{b_j}{\epsilon_j}
       \arctan\!\big(\epsilon_j\cot((t-t_j)/2)\big).
\end{equation}
The principal arctangent in the $j$th term jumps from $-\pi/2$
to $\pi/2$ at $t_j$. The jump of the term is therefore
$\pi b_j/\epsilon_j=-2\pi J_j$, exactly canceling the change in
$2\pi A$. Differentiation on each open arc gives \cref{eq:iso-P}.
Continuity at the endpoints and the cyclic assignment of the
offsets give a real periodic primitive on the entire circle.

We claim that
\begin{equation}\label{eq:iso-integral}
 \int_0^{2\pi} W(t)e^{\mathrm i k P_0(t,s)}\,dt
    =8\pi s^M C_k H_k+O_e(s^{M+4})\qquad(k=1,2).
\end{equation}
Replace $P_0$ by $g+2\pi A$ on each arc. Within circular distance
$s^{K/2}$ of the endpoints the integrated error is at most
$8m s^{K/2}\max W$. Elsewhere
$|\cot((t-t_j)/2)|\le\pi s^{-K/2}$ and $\epsilon_j\le|b_j|s^K$.
By \cref{eq:iso-fractions,eq:iso-primitive} and
$|\arctan u-u|\le |u|^3/3$,
\[
 |P_0-g-2\pi A|
 \le \frac{\pi^3}{3}\sum_j |b_j|^3 s^{K/2}.
\]
The exponential has Lipschitz constant $k$ as a function of the
phase, so the total error is $O(s^{K/2})$. The negative arcs
cancel by \cref{eq:iso-negative}. Summing over the positive arcs
now proves \cref{eq:iso-integral} by \cref{eq:iso-blocks}.
All error constants admit computable rational upper bounds.
In particular, real quantifier elimination on the unit circle
gives an upper bound for $\max W$, and $|C_k|\le\pi/N$.
The constants $C_k$ and the primitive occur only in the estimates.

\subsection{A polynomial field with a unique equilibrium}

For $0<s<c_e$ start with the following equations in clock time.
Put $r=L+2$ and use $h=s^{b+M}$ as above. We want
\begin{equation}\label{eq:iso-target}
 \frac{dp}{dt}=P+s^b W\sin p,\qquad
 \frac{dy}{dt}=U,\qquad
 U=
 \begin{cases}
 s^r\big[s^b W x\cos(2p)-h(x^2+s)\big] &\text{general},\\
 s^b W\cos(2p)&\text{homogeneous}.
 \end{cases}
\end{equation}
In the general case $s^r$ limits the radial change during a
passage through angles where $G_e(1/s)$ could contribute as
much as $C_e s^{-L}$ in absolute value. We will also add a small
inward term, and for even degrees a small angular term.

\paragraph{Clearing the denominators.}
Work first on the unit sphere in the normalized coordinates
$(z,w)/\sqrt x$. The real and imaginary parts of $z^2/|z|^2$
give $\cos t,\sin t$, with denominator $a$ in these coordinates.
The corresponding denominator for $\cos p,\sin p$ is $1-a$.
Put
\[
 d_j=R_j^2\sin^2((t-t_j)/2)
       +(b_j^2/4)s^{2K}\cos^2((t-t_j)/2).
\]
The $j$th summand in \eqref{eq:iso-P} is
$(-b_j/2)R_j^2/d_j$. The squared half-angle functions in $d_j$
are polynomials in $\sin t,\cos t$ with rational coefficients.
For a common multiplier $D$ take the product of the $d_j$, the
positive denominator $V_*^2+N^2(U_*-V_*)^2$ of $W$, and
$[a(1-a)]^\lambda$. Choose the integer $\lambda$ large enough
to clear the angle denominators in all four products
\[
                 D,\qquad DP,\qquad DW\sin p,\qquad DW\cos(2p)
\]
and leave a factor $a(1-a)$ in each. The four products are
polynomials of even degrees only in the normalized real
coordinates. They vanish on both coordinate axes.

For $0<s<c_e$ every factor of $D$ is positive. At $s=0$,
$a=1/2$ and the only zeros of $D$ occur at $t=t_j$.
There $DP\ne0$. Indeed, only the $j$th summand survives
cancellation, its numerator is nonzero since $R_j(0)=\pm1$,
and all remaining factors are positive. For each fixed $c_e$
there is a constant $c>0$ such that, for all sufficiently small
$s>0$,
\begin{equation}\label{eq:iso-denominator}
                              D\ge c s^{2K}.
\end{equation}
To see this, $a\to1/2$ as $s\to0$, and the positive denominator
of $W$ has a positive minimum. Distinct endpoints have positive
separation. Thus at most one $d_j$ can be small, and each is
bounded below by $\min(1,b_j^2)s^{2K}/4$.

\paragraph{The equations in physical time.}
Choose an integer $q>2K+b+M+r+5$. For an integer $\ell$
sufficiently large set
\begin{equation}\label{eq:iso-field}
\begin{aligned}
 2\dot z &= x^\ell\big(DU-s^q+\mathrm i D\big)z,\\
 2\dot w &= x^\ell\big(DU-s^q+
               \mathrm i(DP+s^b DW\sin p)\big)w .
\end{aligned}
\end{equation}
The products in these formulas denote the polynomials obtained
after cancellation. A term of degree $2j$ in the normalized
coordinates has denominator $x^j$, which $x^\ell$ clears for
$\ell\ge j$. All the required exponents are bounded independently
of $e$ since the supports in \eqref{eq:iso-fourier} are fixed.
The resulting fields have rational coefficients. The homogeneous
field has degree exactly $2\ell+1$ since $D>0$ in the interior.
The general field has degree exactly $2\ell+5$ by the term
$-s^r D h x^2$ in $DU$.

For general fields of even degree add to the right side of the
second equation in \eqref{eq:iso-field} the term
\begin{equation}\label{eq:iso-even}
                 \mathrm i x^{\ell+2}s^q(\operatorname{Re}z)w .
\end{equation}
It is a nonzero homogeneous polynomial of degree $2\ell+6$
when $\ell\ge2q$. It changes only the angular velocity of $w$.
All terms have degree at least $2\ell+1$, so we can prescribe
a vanishing $k$-jet by taking $2\ell+1>k$.

The real logarithmic derivatives agree, as required in
\eqref{eq:iso-geometry}. In particular $\dot y=x^\ell(DU-s^q)$.
Off the axes, if $D>0$ then $\dot t=x^\ell D>0$. If $D=0$
there, then $s=0$ and $\dot p=x^\ell DP\ne0$. On either
axis $s=c_e$ and $\dot y=-x^\ell c_e^q<0$. This proves uniqueness
of the equilibrium. The axes are invariant and their radii tend
to zero. On $s=0$ the radius is constant. At $s=0$, $t=t_j$,
the coordinate $z$ is fixed and $w$ rotates uniformly since $DP$
is independent of $p$. This gives nonconstant periodic orbits at
every positive radius.

For $0<s<c_e$ division by $\dot t$ now gives the exact equations
\begin{equation}\label{eq:iso-clock}
 \frac{dy}{dt}=U-\frac{s^q}{D},\qquad
 \frac{dp}{dt}=P+s^bW\sin p+\rho,\qquad
 \rho=
 \begin{cases}
 x^2s^q(\operatorname{Re}z)/D&\text{with \eqref{eq:iso-even}},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
By \eqref{eq:iso-denominator}, $s^q/D=O_e(hs^{r+5})$ for
small $s>0$, and so is $|\rho|$ on $x\le1$. This estimate
holds for every lift of the doubled angles. At fixed interior
$s$, a finite clock interval with $x$ in a compact subinterval
of $(0,\infty)$ takes finite physical time since $x^\ell D$
has a positive minimum there.

\subsection{The phase and radius after a turn}

Subtract the large periodic motion and let
\[
 \xi=p-P_0(t,s)+\arg C_1,\quad
 c_1=8\pi|C_1|,\quad
 V(\xi)=8\pi\operatorname{Re}\big(C_2
             e^{2\mathrm i(\xi-\arg C_1)}\big).
\]
We regard $\xi$ as an angle and compute displacements in a
continuous lift. For an angle $\alpha$ write $I_\alpha$ for the
closed arc of radius $\pi/8$ about $\alpha$. The estimates on
$NC_k$ give $70/N<c_1<80/N$ and
$|\arg C_2-2\arg C_1|<1/20$ modulo $2\pi$. Indeed, each of
$NC_k e^{-2\mathrm i k}$ lies within $1/100$ of $\pi$.
Thus, with $v_0=32/N$ and $v_1=80/N$,
\begin{equation}\label{eq:iso-signs}
 |V|\le v_1,\qquad V\ge v_0\ \text{on } I_0\cup I_\pi,\qquad
 V\le-v_0\ \text{on } I_{\pi/2}\cup I_{3\pi/2}.
\end{equation}
Here we used $\cos(\pi/4+1/20)>1/2$.

Take the section $t=0\bmod 2\pi$. In the following formulas
$\xi,x$ are the starting values and $\Delta$ denotes the change
over a full turn. For sufficiently small $s>0$ we have
\begin{equation}\label{eq:iso-turn}
\begin{aligned}
 \Delta\xi &=h\big[c_1H_1\sin\xi+O_e(s^4)\big],\\
 \Delta y &=h\big[-V(\xi)+O_e(s^4)\big]
                   &&\text{homogeneous},\\
 \Delta y &=h s^r\big[xG_e(1/s)V(\xi)-2\pi(x^2+s)+O_e(s^4)\big]
                   &&\text{general}.
\end{aligned}
\end{equation}
For general fields we take turns contained in $x\le1$.
The same estimates hold on $x\le A$ for any fixed $A>0$
with constants also depending on $A$.

To prove these formulas, use $dP_0/dt=P$ in \eqref{eq:iso-clock}.
Even on a partial turn the change in $\xi$ is $O_e(s^b)$.
In the general case the changes in $y$ and $x$ are $O_e(s^{b+r})$,
since $dx/dt=x\,dy/dt$. Freeze $\xi$ at its starting value in
the sine and cosine, and in the general case freeze $x$ as well.
The resulting errors in the integrals are $O_e(s^{2b})$ for
the phase and homogeneous radial equations and $O_e(s^{2b+r})$
for the general radial equation. For example, the change in
$-s^rh x^2$ is $O_e(s^rh s^{b+r})$. Since $s^{2b}=hs^8$,
these errors suffice. Now \eqref{eq:iso-integral} gives the
first line by taking the imaginary part for $k=1$ and the other
two by taking the real part for $k=2$ and using \eqref{eq:iso-pair}.

\paragraph{Choosing the parameter range.}
For the homogeneous field we need an upper bound on radial gain
throughout $0<s<c_e$. Drop the loss $-s^q/D$ in
\eqref{eq:iso-clock}. The phase equation is independent of $x$
and of that loss. Hence the first line of \eqref{eq:iso-turn}
and the upper bound in the second line hold with computable
error constants independent of any further decrease of $c_e$.
Indeed, the change in $\xi$ is at most $2\pi s^b\max W$ and we
have computable bounds for the error in \eqref{eq:iso-integral}.
The increase of $y$ on any partial turn is at most
$2\pi s^b\max W$ as well.

Let $C$ bound both errors inside the homogeneous brackets by
$Cs^4$. Decrease the dyadic $c_e$ so that
$C c_e^3\le4/N$ and $c_e^b\max W<1/64$.
On a turn starting in $I_0\cup I_\pi$ this gives
$\Delta y\le-v_0 h/2$. Since $H_1\ge s$ and $\sin(\pi/16)\ge1/8$,
we also have
\begin{equation}\label{eq:iso-step}
 |\Delta\xi|<\pi/32,\qquad
 \operatorname{sign}\Delta\xi=\operatorname{sign}\sin\xi,\qquad
 |\Delta\xi|\ge c_2 h H_1,\qquad c_2=4/N ,
\end{equation}
where the last two conclusions require distance at least $\pi/16$
from both $0$ and $\pi$. The choice of $c_e$ uses neither
\eqref{eq:iso-denominator} nor a decision about $W_e$.
After fixing $c_e$ we use \eqref{eq:iso-denominator} for the
lower bound on gain as $s\to0$. For general fields we need
\eqref{eq:iso-step} only for sufficiently small $s$ on each
fixed bounded range of $x$, where it follows directly from
\eqref{eq:iso-turn} with $H_1=1$.

\paragraph{Counting turns.}
Under \eqref{eq:iso-step}, $I_\pi$ is forward invariant at
section times and no point outside $I_0$ can enter it. Near the
boundary of $I_\pi$ the steps point inward, and near the boundary
of $I_0$ they point outward. A step from the inner half of an
arc cannot cross its boundary. An orbit can therefore traverse at
most one of the two intervening intervals, moving monotonically
toward $I_\pi$ as in \cref{fig:iso-phase}.
Since $hH_1$ is fixed along a trajectory, at most
\begin{equation}\label{eq:iso-count}
                         1+\frac{2\pi}{c_2 hH_1}
\end{equation}
full turns start outside $I_0\cup I_\pi$ on any consecutive
list of turns satisfying \eqref{eq:iso-step}. This remains true
if the list ends when the trajectory leaves a prescribed radial
interval.

\begin{figure}[htbp]
\centering
\colorlet{phaseink}{.}
\begin{tikzpicture}[x=0.74cm,y=1cm,>=stealth,font=\small,color=phaseink]
 \foreach \a/\b in {1/3,5/7,9/11,13/15}
   \draw[thin] (\a,0)--(\b,0);
 \foreach \x/\lab in {0/0,4/{\pi/2},8/\pi,12/{3\pi/2},16/{2\pi}}{
   \draw (\x,0.07)--(\x,-0.09) node[below] {$\lab$};
 }
 \foreach \a/\b in {0/1,7/9,15/16}
   \draw[line width=1.9pt] (\a,0)--(\b,0);
 \foreach \a/\b in {3/5,11/13}
   \draw[line width=1.9pt,dash pattern=on 5pt off 2.4pt] (\a,0)--(\b,0);
 \draw[->,thick] (1,0.34)--(7,0.34);
 \draw[->,thick] (15,0.34)--(9,0.34);
 \node at (0.4,0.38) {$I_0$};
 \node at (8,0.38) {$I_\pi$};
 \node at (15.6,0.38) {$I_0$};
 \node at (16.65,0) {$\xi$};
\end{tikzpicture}
\caption{The phase at successive sections, with $0$ and $2\pi$
identified. The arrows give the direction of motion between
$I_0$ and $I_\pi$. In the homogeneous family for small $s$,
a turn starting on a thick solid interval decreases $y$ and
one starting on a dashed interval increases it. Slow passage
through a dashed interval can give arbitrarily large gain.}
\label{fig:iso-phase}
\end{figure}

\subsection{Homogeneous fields and finiteness of a single set}

\begin{proof}[Proof of \cref{prop:iso-rotations}\textup{(ii)}]
First fix $0<s<c_e$. The right sides of \eqref{eq:iso-clock}
are bounded for this $s$ and independent of $y$. Thus any finite
number of turns can be completed in finite physical time. On turns
starting in $I_0\cup I_\pi$ the loss in $y$ is at least $v_0h/2$,
and every other complete turn gains at most $(v_1+4/N)h$.
By \eqref{eq:iso-count} and the two partial turns at the ends of
a segment, the total increase on any segment is at most
\begin{equation}\label{eq:iso-gain}
 4\pi s^b\max W+(v_1+4/N)\left(h+\frac{2\pi}{c_2H_1}\right).
\end{equation}
This is finite for the chosen $s$ since $H_1\ge s$. Hence the
solution is bounded and extends for all forward time. The clock
speed is bounded on this bounded orbit, so infinitely many turns
require infinite physical time. By \eqref{eq:iso-count} all but
finitely many turns lose at least $v_0h/2$ each. Together with the
partial-turn bound this gives $y\to-\infty$. The axes contract
and the exceptional cone $|z|=|w|$ has Lebesgue measure zero.
The periodic orbits on it were described after \eqref{eq:iso-even}.

If $W_e$ is finite, \cref{lem:iso-tests} gives $H_1\ge1$ for
all sufficiently small $s$. On the remaining interval $H_1\ge s$
is bounded away from zero. Thus \eqref{eq:iso-gain} gives a
uniform bound on the increase of $y$ over all interior directions.
The norm never increases on the axes or on $s=0$. Exponentiating
the bound on $y=\log x$ gives a uniform bound on the ratio of
the final to the initial norm, proving LS.

If $W_e$ is infinite, take $s\downarrow0$ along a sequence for
which $B_e(1/s)=O(s^2)$. Then $H_1\le2s$ eventually. Start on
the section with $\xi=\pi/2$. The first line of
\eqref{eq:iso-turn} gives $|\Delta\xi|\le C'hs$ for a fixed
$C'>0$. For the first
\[
                    \left\lfloor\frac{\pi}{16C'hs}\right\rfloor
\]
turns the starting angles stay in $I_{\pi/2}$. By
\cref{eq:iso-signs,eq:iso-turn}, each turn increases $y$ by
at least $v_0h/2$ for sufficiently small $s$, including the
inward term in \eqref{eq:iso-clock}. The total gain $A_s$ tends
to infinity at least as fast as a positive constant times $1/s$.
It is independent of the initial radius. Choose the initial
squared norm $e^{-A_s}$ to reach norm one from initial states
tending to zero. Thus LS fails.

For every higher dimension append independent equations
$\dot u=-u^d$, with $d$ the chosen odd degree. These preserve
homogeneity, uniqueness and the two implications for LS by
restriction and monotone decay of $|u|$. The exceptional set
remains null by taking its product with the added coordinate
space. The periodic orbits persist with the extra coordinates
zero.
\end{proof}

\subsection{General fields and finiteness of every row}

\begin{proof}[Proof of \cref{prop:iso-rotations}\textup{(i)}]
We first prove stability in the finite-row case and then give
excursions when a row is infinite. Finally we give the uniform
bound on forward images for both cases.

\paragraph{All rows finite.}
Fix $0<\eta<1/2$. Suppose that $x$ crosses from $\eta$ to
$2\eta$. Between the last hit of $\eta$ and the first subsequent
hit of $2\eta$ we have $\eta\le x\le2\eta$. The clock has bounded
speed on this compact annulus, so a crossing in finite time has
only finitely many turns. For small $s>0$, each turn starting
in $I_0\cup I_\pi$ satisfies
\[
 xG_e(1/s)V(\xi)-2\pi(x^2+s)
 \le v_1\max\{G_e(1/s),0\}-2\pi\eta^2.
\]
The positive part of $G_e(1/s)$ tends to zero by
\cref{lem:iso-tests}. Hence each such full turn decreases $y$
by \eqref{eq:iso-turn}. Each remaining turn increases $y$ by at
most $C_e' h s^{r-L}$ by the bound on $|G_e|$. Since $H_1=1$
and $r=L+2$, their total contribution is bounded above by
\begin{equation}\label{eq:iso-crossing}
 C_e' h s^{r-L}\left(1+\frac{2\pi}{c_2 h}\right)=O_e(s^2)
\end{equation}
by \eqref{eq:iso-count}. The two partial turns contribute
$O_e(s^{b+r})$. The required increase $\log 2$ is impossible
for $0<s<s_0$ with $s_0$ sufficiently small.

For $s_0\le s<c_e$, \eqref{eq:iso-clock} gives
\[
 \frac{dy}{dt}\le
 s^{r+b}\big[(\max W)x-s^M(x^2+s)\big].
\]
This is negative whenever $0<x<s_0^{M+1}/(2\max W)$.
On the axes $x$ decreases and at $s=0$ it is constant.
Thus all sufficiently small starts satisfy $x<2\eta$ at all
forward times, with existence by continuation. This proves LS.

\paragraph{An infinite row.}
Take $s\downarrow0$ such that $G_e(1/s)\ge2\gamma$ for a fixed
$\gamma>0$ from \cref{lem:iso-tests}. Fix $0<\eta<1/4$ with
$2\pi\eta\le\gamma v_0/2$. Start at a section with
$\xi=\pi$ and $x=\sqrt{s}$. These initial data exist because
the moduli in \eqref{eq:iso-geometry} and the two angles can
be chosen independently. Until $x$ reaches $\eta$, the section
angles remain in $I_\pi$ by \eqref{eq:iso-step}. On a complete
turn starting with $\sqrt{s}\le x\le\eta$ and staying below
$\eta$, the bracket in the last line of \eqref{eq:iso-turn}
is bounded below by
\[
               2\gamma v_0 x-2\pi x^2-2\pi s-C_e''s^4
                    \ \ge\ \gamma v_0 x
\]
for all sufficiently small $s$, since $s/x\le\sqrt{s}$.
Each such turn gains at least $hs^r\gamma v_0\sqrt{s}$ in $y$.
In particular $x\ge\sqrt{s}$ at all successive sections until
the hit. The partial-turn bound on $y$ keeps $x$ bounded away
from zero within each of these turns for fixed $s$, so the
clock can complete the next turn in finite physical time unless
the hit occurs first. The gain per turn is positive and fixed
for that $s$. Thus $x$ reaches $\eta$ in finite time. This
contradicts LS since the initial norms $s^{1/4}$ tend to zero.

\paragraph{Bounds for every input.}
Let $B\ge\max(1,v_1)$ bound the squared norms of the initial
states. On a crossing from $B$ to $2B$ we may use
\eqref{eq:iso-turn} with constants depending on $B$. On
$I_0\cup I_\pi$ the uniform bound $G_e\le1/4$ gives
\[
                 xG_e(1/s)V(\xi)-2\pi x^2
                    \le x v_1/4-2\pi x^2<0.
\]
As in \eqref{eq:iso-crossing}, the other turns and the two
partial turns together cannot increase $y$ by $\log 2$ for
sufficiently small $s$. For the remaining $s\ge s_0>0$ off
the axes, the preceding differential inequality for $y$ is
negative when $x>(\max W)s_0^{-M}$. This gives a common bound
on the whole forward image of the initial set. Continuation
gives forward existence for every start.

Finally choose $\ell$ in \eqref{eq:iso-field} to attain the
desired sufficiently high odd degree $2\ell+5$ or even degree
$2\ell+6$ using \eqref{eq:iso-even} in the latter case. In
higher dimensions append $\dot u=-u^{d'}$ in each new coordinate,
where $d'$ is the largest odd integer at most the target degree.
Taking $d'>k$ preserves the vanishing jet. As before, these
additional coordinates preserve uniqueness, the orbit bounds
and the LS equivalence.
\end{proof}

\clearpage
\bibliographystyle{abbrv}
\bibliography{refs}
\end{document}